\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb}
\usepackage[hmargin=24mm,vmargin=25mm]{geometry}
\usepackage{booktabs,tabularx,capt-of}
\usepackage{microtype,xcolor,mathtools}
\usepackage{enumitem}
\setlist[enumerate]{leftmargin=2em,itemsep=0.15em,topsep=0.3em}
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{9pt plus 2pt minus 4pt}%
  \setlength{\belowdisplayskip}{9pt plus 2pt minus 4pt}%
  \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}}
\definecolor{paperlink}{RGB}{0,0,114}
\usepackage[unicode,linktoc=all,bookmarksopen,bookmarksdepth=3,pdfstartview=Fit]{hyperref}
\hypersetup{colorlinks=true,linkcolor=paperlink,citecolor=paperlink,urlcolor=paperlink,pdftitle={Sharp directional rates in Peng's central limit theorem}}
\IfFileExists{accsupp.sty}{\usepackage{accsupp}}{}
\ifdefined\BeginAccSupp
  \newcommand{\CopyMath}[2]{%
    \BeginAccSupp{method=pdfstringdef,unicode,ActualText={#1}}#2\EndAccSupp{}}
\else
  \newcommand{\CopyMath}[2]{#2}
\fi
\newcommand{\txtTheta}{\unichar{920}}
\newcommand{\txtphi}{\unichar{981}}
\newcommand{\txtSup}{sup(\txtphi\space\unichar{8712}\space\unichar{8497})}
\newcommand{\txtPow}{\textasciicircum}
\usepackage{fancyhdr}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\DeclareMathOperator{\Lip}{Lip}

\DeclareMathOperator{\osc}{osc}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\dist}{dist}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\title{Sharp directional rates in Peng's central limit theorem}
\author{Yinuo Shi}\date{\today}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    {\LARGE\@title\par}%
    \ifx\@author\@empty\else\medskip{\large\@author\par}\fi
    \ifx\@date\@empty\else\smallskip\@date\par\fi
  \end{center}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
We study how far a controlled random walk can overvalue or undervalue a bounded Lipschitz payoff relative to its $G$-normal limit. Fix variance endpoints $0<\alpha<\beta$ and assume uniformly bounded third absolute moments. The worst excess attains the known absolute error rate $n^{-1/2}(\log n)^p$, where $p=\max\{1/2,1-3/\nu\}$ and $\nu$ is the small-ball exponent for the infimum over continuous controls. The worst shortfall has order $\sqrt{(\log n)/n}$ at every variance ratio.

If all third moments vanish, a uniform bound on $E[|Y|^3\log^\eta(2+|Y|)]$ guarantees $O(n^{-1/2})$ absolute error exactly for $\eta>p$. At equality the sharp loss is $(\log\log n)^p$, even for symmetric laws. We determine the threshold for finite families and prescribe shortfall rates while keeping the endpoint third moments fixed.
\end{abstract}

\section{Introduction and main results}\label{sec:questions}

A controller can slow convergence in Peng's central limit theorem by choosing how far a rare jump travels, even when a fair coin decides its sign. Zhang~\cite[Theorem~1.1]{zhang2026} showed that symmetric laws can attain the worst absolute error under a third absolute moment bound. We show how this effect persists up to a critical logarithmic moment. At the threshold, a fixed family of symmetric laws has error of order~$n^{-1/2}(\log\log n)^p$, although every finite subfamily retaining both variance endpoints has an~$O(n^{-1/2})$ error.

At each step the controller observes the past and chooses a centered law. Peng's theorem~\cite[Theorem~5.1]{peng2008} identifies the limiting optimal expected payoff of the normalized sum. Only the extreme variances enter this limit. A rate quantifies the error of this approximation uniformly over payoffs. It also controls the accuracy of numerical schemes such as the backward trinomial tree of Pei, Peng, Yue and Zheng~\cite[(12)]{pei2026} (Section~\ref{sec:five}).

For independent copies of one centered law, a finite third absolute moment gives the classical~$O(n^{-1/2})$ bound for Lipschitz tests~\cite[(10)]{chen2021}. In a smooth one-step comparison a vanishing third moment cancels the cubic term. Symmetry does so at every truncation radius. Yet a jump on the scale of variation of the continuation value still matters. For one law, contributions to the third absolute moment from disjoint size ranges are summable. Taking the supremum over laws separately in each range can destroy this summability.

Earlier bounds use Stein's method~\cite[Theorem~4.5]{song2020}, stochastic control~\cite[Theorem~1.1]{krylov2020} and monotone approximation~\cite[Section~7.2]{huang2024}. With zero third moments and bounded fourth moments, Krylov~\cite[Theorem~4.1]{krylov2020} obtained~$O(n^{-1/4})$ even for zero lower variance. See also~\cite[Theorem~4.7]{blessing2025}. We cite the arXiv numbering where available.

For positive lower variance and uniformly bounded third absolute moments, Song~\cite[Theorem~1.1]{song2026} proved an absolute error bound of order~$(1+\log n)/\sqrt n$. Zhang~\cite[Theorems~1.1--1.2]{zhang2026} found the sharp power of the logarithm and the improvement under a uniform~$(3+\varepsilon)$-moment bound. How much of the error can occur in each direction? The \emph{excess} measures how far the discrete value can exceed the limit, the \emph{shortfall} how far it can fall below. Negating the payoff replaces each supremum by the negative of an infimum. Even on five points the excess can be larger than the shortfall by a factor of order~$\sqrt{\log n}$.

For martingale differences bounded by~$\varepsilon$ with total predictable variance one, Shevtsov~\cite[Theorem~1 and (4)]{shevtsov2026} proved the sharp Gaussian~$W_1$ rate~$\varepsilon\sqrt{\log(1/\varepsilon)}$, improving to~$O(\varepsilon)$ under zero conditional third moments. Sun~\cite[Theorems~1.1 and~7.1]{sun2026} obtained sharp constants and a bound using conditional third absolute moments relative to conditional variances. Here the total predictable variance can be random and both values involve optimization.

Theorems~\ref{thm:pulses}, \ref{thm:zero} and~\ref{thm:minus} describe the variance threshold for the excess, the critical moment under cubic cancellation and the range of shortfalls when endpoint moments fail to bracket zero. Theorem~\ref{thm:C} treats finite families. Theorem~\ref{thm:profiles} prescribes the shortfall rate with the endpoint third moments held fixed.

\paragraph{The two values.} Let~$\Theta$ be a nonempty weakly compact family of centered laws on~$\R$. For~$s(\mu)=\int y^2\,\mu(dy)$ assume
\begin{equation}\label{eq:standing}
 \CopyMath{0 < alpha = min(s(mu), mu in \txtTheta) < beta = max(s(mu), mu in \txtTheta), m\_3 = sup(E\_mu |Y|\txtPow 3, mu in \txtTheta) < infinity.}{%
 0<\alpha=\min_{\mu\in\Theta}s(\mu)<\beta=\max_{\mu\in\Theta}s(\mu),\qquad
 m_3=\sup_{\mu\in\Theta}\int |y|^3\,\mu(dy)<\infty\,.}
\end{equation}
The bound~$\int_{|y|>R}y^2\,\mu(dy)\le m_3/R$ makes~$s$ continuous on~$\Theta$. For~$h=1/n$ and bounded Lipschitz~$\phi$, set
\begin{equation*}
 Q_h\phi(x)=\sup_{\mu\in\Theta}\int\phi(x+\sqrt h\,y)\,\mu(dy),\qquad
 P_t\phi(x)=\sup_{\sigma} E\phi\left(x+\int_0^t\sigma_s\,dB_s\right).
\end{equation*}
Here~$\sigma$ ranges over~$[\sqrt\alpha,\sqrt\beta]$-valued processes progressive for the augmented natural filtration of a Brownian motion~$B$. By~\cite[Propositions~45, 48 and Theorem~47]{denishuPeng2011}, $u(t,x)=P_t\phi(x)$ solves
\begin{equation*}
 u_t=G(u_{xx}),\qquad G(r)=\max_{\alpha\le s\le\beta} sr/2,\qquad u(0,x)=\phi(x)\,.
\end{equation*}
Take~$\mathcal F=\{\phi:\|\phi\|_\infty\le1,\ \Lip(\phi)\le1\}$ and put
\begin{equation}\label{eq:errors}
 \CopyMath{d\_n(\txtphi) = (Q\_(1/n)\txtPow n \txtphi)(0) - (P\_1 \txtphi)(0), e\_n\txtPow\textpm(\txtTheta) = \txtSup\space (\textpm d\_n(\txtphi)).}{%
 d_n(\phi)=(Q_h^n\phi)(0)-P_1\phi(0),\qquad
 e_n^\pm(\Theta)=\sup_{\phi\in\mathcal F}(\pm d_n(\phi))\,.}
\end{equation}
The excess~$e_n^+$ and shortfall~$e_n^-$ are nonnegative. We write~$d_n(\phi;\Theta)$ to specify the family. Every lower bound uses a fixed family. Tests may depend on~$n$ unless a single test is specified.

\paragraph{The variance ratio.}
Use natural logarithms and put~$\ell(x)=1+\log x$ for~$x\ge1$, $r_n=\sqrt{(\log n)/n}$ for~$n\ge2$. Define~$\nu>1$ by~$\mathfrak R(\nu)=\beta/\alpha$, using the increasing function in~\eqref{eq:ratio}. Section~\ref{sec:intervals} gives the probabilistic interpretation
\begin{equation*}
 \inf_\sigma\Pr\left(\left|\int_0^1\sigma_s\,dB_s\right|\le\delta\right)
        \asymp\delta^\nu\quad(\delta\downarrow0),\qquad
 p=\max\{1/2,1-3/\nu\}.
\end{equation*}
For~$\eta\ge0$ consider the moment condition
\begin{equation}\label{eq:logm}
 \CopyMath{M\_eta = sup(mu in \txtTheta) E\_mu[|Y|\txtPow 3 (log(2+|Y|))\txtPow eta] < infinity.}{%
 M_\eta=\sup_{\mu\in\Theta}\int |y|^3(\log(2+|y|))^\eta\,\mu(dy)<\infty.}
\end{equation}
Here~$M_0=m_3$. Write~$\kappa_3(\mu)=\int y^3\,\mu(dy)$. The cancellation condition is
\begin{equation*}\label{eq:zero}\tag{Z}
 \CopyMath{For every mu in \txtTheta, E\_mu Y\txtPow 3 = 0.}{%
 \kappa_3(\mu)=0\qquad(\mu\in\Theta)\,.}
\end{equation*}

\par\medskip
\noindent\begin{minipage}{\linewidth}
\setlength{\abovecaptionskip}{0pt}
\setlength{\belowcaptionskip}{6pt}
\captionof{table}{Directional rates at fixed variance endpoints, with $L=\log n$.}\label{tab:rates}
\small
\setlength{\tabcolsep}{5.5pt}\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}Xccc@{}}
\toprule
Assumptions & Excess $\sqrt n\,e_n^+$ & Shortfall $\sqrt n\,e_n^-$ & Result\\
\midrule
$M_0<\infty$ & $L^p$ & $L^{1/2}$ & Thms.~\ref{thm:pulses}, \ref{thm:minus}\\
$M_\eta<\infty$, $\eta>0$ & $L^{\max\{1/2,p-\eta\}}$ & $L^{1/2}$ & Thms.~\ref{thm:pulses}, \ref{thm:minus}\\
\midrule
\eqref{eq:zero}, $M_\eta<\infty$, $0\le\eta<1/2$ & $L^{p-\eta}$ & $o(L^{1/2-\eta})$ & Thm.~\ref{thm:zero}, Prop.~\ref{prop:two}\\
\eqref{eq:zero}, $M_\eta<\infty$, $1/2\le\eta<p$ & $L^{p-\eta}$ & $1$ & Thm.~\ref{thm:zero}, \eqref{eq:zero-minus}\\
\eqref{eq:zero}, $M_p<\infty$ & $(\log L)^p$ & $1$ & Thm.~\ref{thm:zero}, \eqref{eq:zero-minus}\\
\eqref{eq:zero}, $M_\eta<\infty$, $\eta>p$ & $1$ & $1$ & Thm.~\ref{thm:zero}, \eqref{eq:zero-minus}\\
All laws symmetric, $M_\eta<\infty$ & as under~\eqref{eq:zero} & $1$ & Thm.~\ref{thm:zero}, Cor.~\ref{cor:sym}\\
\midrule
Finitely many symmetric laws & $1$ & $1$ & Cor.~\ref{cor:sym}\\
Finite family, endpoint condition~\eqref{eq:half} & $1$ & $1$ & Thm.~\ref{thm:C}\\
\bottomrule
\end{tabularx}
\par\smallskip
The $o(\cdot)$ bound holds for each fixed family and its exponent cannot be reduced. All other orders are attained by fixed families, possibly different for each sign. Upper constants may depend on the moment parameters and, in the last two rows, on~$\Theta$. See~\eqref{eq:zero-minus} for a uniform bound and Section~\ref{sec:visits} for lattice tests.
\end{minipage}
\par\medskip

\subsection{The excess at a fixed variance ratio}\label{sec:plus-rates}
As the variance ratio increases, the least probability of ending in a narrow interval decays faster with its width. A discrete policy can still direct a jump into that interval.

The critical ratio in Table~\ref{tab:rates} is due to Zhang~\cite[Theorem~1.1]{zhang2026}. His~$p$ is our~$\nu$. Theorem~\ref{thm:pulses} follows by weighting his estimates. Retaining each tail weight in~\cite[Sections~3.4--3.5]{zhang2026} also gives the upper rate in Theorem~\ref{thm:zero}. Taking~$\omega(R)=(\log(2+R))^{-\eta}$ in~\cite[(4.1), Sections~4--5]{zhang2026} gives the positive lower bound for~$\eta<p$. At~$\eta=p$ this yields only a bounded factor. We redistribute the weights to recover the double logarithm (Section~\ref{sec:proof-guide}).

\begin{theorem}[Optimal excess at a fixed variance ratio]\label{thm:pulses}
\addcontentsline{toc}{subsubsection}{Theorem 1. Optimal excess at a fixed variance ratio}
Assume~\eqref{eq:logm} for some~$\eta\ge0$ and put~$\Lambda(\eta)=\max\{1/2,p-\eta\}$. Then for all~$n\ge1$,
\begin{equation}\label{eq:uniform-log}
 \CopyMath{e\_n\txtPow+(\txtTheta) \textleq\space C(alpha,beta,eta,M\_eta) (1 + log n)\txtPow Lambda(eta)/sqrt(n).}{%
 e_n^+(\Theta)\le C_{\alpha,\beta,\eta,M_\eta}
                       n^{-1/2}(1+\log n)^{\Lambda(\eta)}.}
\end{equation}
For every~$0<\alpha<\beta$ and~$\eta\ge0$ one can fix a family~$\Theta$ with these endpoints satisfying~\eqref{eq:standing} and~\eqref{eq:logm} and a constant~$c>0$ such that for all sufficiently large~$n$,
\begin{equation}\label{eq:power-lb}
 \CopyMath{e\_n\txtPow+(\txtTheta) \textgeq\space c (log n)\txtPow Lambda(eta)/sqrt(n).}{%
 e_n^+(\Theta)\ge c n^{-1/2}(\log n)^{\Lambda(\eta)}.}
\end{equation}
\end{theorem}

Thus~$m_3<\infty$ guarantees~$e_n^+=O(r_n)$ for all families at given endpoints exactly when
\begin{equation}\label{eq:threshold}
 \CopyMath{beta/alpha \textleq\space R(6), 42.69355 < R(6) < 42.69356.}{%
 \beta/\alpha\le\mathfrak R(6),\qquad
             42.69355<\mathfrak R(6)<42.69356 .}
\end{equation}
The least~$\eta$ guaranteeing~$e_n^+=O(r_n)$ is~$p-1/2$ at fixed endpoints and~$1/2$ over all ratios. Constants may depend on~$\alpha,\beta$.

\subsection{Vanishing third moments}\label{sec:cancel-rates}
With~\eqref{eq:zero} imposed on all laws, including those of intermediate variance, put
\begin{equation}\label{eq:p}
 B_\eta(n)=\left(\sum_{i=1}^{\lfloor\ell(n)\rfloor}i^{-\eta/p}\right)^p.
\end{equation}

\begin{theorem}[Excess under cancellation]\label{thm:zero}
\addcontentsline{toc}{subsubsection}{Theorem 2. Excess under cancellation}
Assume~\eqref{eq:zero} and~\eqref{eq:logm} for some~$\eta\ge0$. For~$n\ge2$,
\begin{equation}\label{eq:zero-upper}
 \CopyMath{e\_n\txtPow+(\txtTheta) \textleq\space C(alpha,beta,eta,M\_eta) B\_eta(n)/sqrt(n)}{%
 e_n^+(\Theta)\le C_{\alpha,\beta,\eta,M_\eta}\,\frac{B_\eta(n)}{\sqrt n}}\,,\qquad
 B_\eta(n)\asymp
 \begin{cases}
   \ell(n)^{p-\eta},&0\le\eta<p,\\
   (1+\log\ell(n))^p,&\eta=p,\\
   1,&\eta>p.
 \end{cases}
\end{equation}
For every~$0<\alpha<\beta$ and~$\eta\ge0$, one fixed weakly compact family~$\Theta_\eta^{\mathrm{sym}}$ with these endpoints satisfies~\eqref{eq:logm} and
\begin{equation}\label{eq:zero-lower}
 \CopyMath{e\_n\txtPow+(\txtTheta\_eta\txtPow sym) has order B\_eta(n)/sqrt(n).}{%
 e_n^+(\Theta_\eta^{\mathrm{sym}})\asymp B_\eta(n)/\sqrt n\,.}
\end{equation}
Each law in~$\Theta_\eta^{\mathrm{sym}}$ is symmetric and supported on at most four points.

For~$0\le\eta\le p$, uniform integrability of~$|Y|^3(\log(2+|Y|))^\eta$ under~\eqref{eq:zero} gives~$e_n^+=o(B_\eta(n)/\sqrt n)$.
\end{theorem}

By~\eqref{eq:zero-minus}, under~\eqref{eq:zero} the bound~\eqref{eq:logm} guarantees~$O(n^{-1/2})$ absolute error exactly for~$\eta>p$. Since~$p\uparrow1$ as~$\beta/\alpha\to\infty$, the smallest power valid for all ratios is one.

Write~$\check\mu$ for the reflection of~$\mu$ and~$\rho_a=(\delta_a+\delta_{-a})/2$.

\begin{corollary}[Symmetry]\label{cor:sym}
If~$\Theta$ contains a law and its reflection at each variance endpoint, then
\begin{equation}\label{eq:sym-minus}
 \CopyMath{e\_n\txtPow-(\txtTheta) \textleq\space C(alpha,beta,m\_3)/sqrt(n).}{%
 e_n^-(\Theta)\le C_{\alpha,\beta,m_3}/\sqrt n\,.}
\end{equation}
Finite families of symmetric laws satisfy~$e_n^\pm=O_\Theta(n^{-1/2})$. The infinite family~$\Theta_\eta^{\mathrm{sym}}$ satisfies both~\eqref{eq:sym-minus} and~\eqref{eq:zero-lower}.
\end{corollary}

\newpage
\paragraph{Refinement for finite families.}
The critical power is now~$1/2$, with equality allowed.

\begin{theorem}[Finite families]\label{thm:C}
\addcontentsline{toc}{subsubsection}{Theorem 3. Finite families}
Suppose~$\Theta$ is finite. If every law at either variance endpoint satisfies
\begin{equation}\label{eq:half}
 \kappa_3(\mu)=0,\qquad
 \int |y|^3\big(\log(2+|y|)\big)^{1/2}\,\mu(dy)<\infty\,,
\end{equation}
then~$e_n^\pm(\Theta)=O_\Theta(n^{-1/2})$.

For each~$0<\alpha<\beta$ and~$0<\rho<1/2$ there is a fixed family~$\mathcal A_\rho$ of three laws with these endpoints, closed under reflection, whose union of supports is countably infinite. It satisfies~\eqref{eq:zero} and~$M_\eta<\infty$ for all~$0\le\eta<\rho$, and
\begin{equation}\label{eq:intermediate}
 \CopyMath{e\_n\txtPow+(A\_rho) has order (log n)\txtPow(1/2-rho)/sqrt(n), e\_n\txtPow-(A\_rho) has order 1/sqrt(n).}{%
 e_n^+(\mathcal A_\rho)\asymp\frac{(\log n)^{1/2-\rho}}{\sqrt n},\qquad
 e_n^-(\mathcal A_\rho)\asymp\frac1{\sqrt n}\,.}
\end{equation}
The comparison constants depend only on~$\alpha,\beta,\rho$.
\end{theorem}

Taking~$\eta<\rho<1/2$ shows sharpness. With two laws the same intermediate rate can occur in \emph{both} directions (Proposition~\ref{prop:two}). Sections~\ref{sec:character}--\ref{sec:five} treat nonzero endpoint moments.

\subsection{The shortfall}\label{sec:shortfall-rates}
For~$s=\alpha,\beta$ put~$K_s=\{\kappa_3(\mu):\mu\in\Theta,\ s(\mu)=s\}$. The bracketing condition uses~$K_s$ itself, even when it is not closed. At either endpoint, zero alone suffices.
\begin{equation*}\label{eq:E}
 \CopyMath{For each s in \{alpha,beta\} there exist a,b in K\_s with a \textleq\space 0 \textleq\space b.}{%
 K_s\cap(-\infty,0]\ne\varnothing,\qquad
 K_s\cap[0,\infty)\ne\varnothing
       \qquad(s=\alpha,\beta).}
 \tag{E}
\end{equation*}

\begin{theorem}[Shortfall without bracketing]\label{thm:minus}
\addcontentsline{toc}{subsubsection}{Theorem 4. Shortfall without bracketing}
For every family satisfying~\eqref{eq:standing},
\begin{equation}\label{eq:universal}
 \CopyMath{e\_n\txtPow-(\txtTheta) \textleq\space C(alpha,beta,m\_3) sqrt((1 + log n)/n).}{%
 e_n^-(\Theta)\le C_{\alpha,\beta,m_3}\sqrt{(1+\log n)/n}\,.}
\end{equation}
If~\eqref{eq:E} fails, then~$e_n^->0$ for every~$n$. If, in addition, the third absolute powers are uniformly integrable, one can fix~$\psi\in\mathcal F$ and~$c_\Theta>0$ such that~$-d_n(\psi)\ge c_\Theta n^{-1/2}$ for all sufficiently large~$n$.

For each~$0<\alpha<\beta$ there are finite families~$\Theta_0\subset\Theta_1$ with these endpoints, all laws having the same four-point support and strictly positive third moments, such that
\begin{equation}\label{eq:short-rates}
 \CopyMath{e\_n\txtPow-(\txtTheta\_0) has order sqrt((log n)/n), e\_n\txtPow-(\txtTheta\_1) has order 1/sqrt(n).}{%
 e_n^-(\Theta_0)\asymp\sqrt{(\log n)/n},\qquad
 e_n^-(\Theta_1)\asymp n^{-1/2}.}
\end{equation}
They have the same minimum third moment at each endpoint, and~$e_n^+\asymp r_n$ for both.
\end{theorem}

Thus failure of~\eqref{eq:E} does not determine the rate. The extra laws in~$\Theta_1$ allow larger third moments at fixed variance (Section~\ref{sec:criteria}).

\paragraph{Prescribing the shortfall.}
We can fix both sets~$K_s$ as well. Call~$F:[1,\infty)\to[1,\infty)$ doubling if~$F(2x)\le C_F F(x)$ for~$x\ge1$.

\begin{theorem}[Identical endpoint sets]\label{thm:profiles}
\addcontentsline{toc}{subsubsection}{Theorem 5. Identical endpoint sets}
Fix~$0<\alpha<\beta$. For every nondecreasing doubling~$F$ with~$F(x)\le C_F\sqrt x$, there is a fixed countable weakly compact family~$\Theta_F$ satisfying~\eqref{eq:standing} with these endpoints such that
\begin{equation}\label{eq:profiles}
 \CopyMath{e\_n\txtPow-(\txtTheta\_F) has order F(1 + log n)/sqrt(n).}{%
 e_n^-(\Theta_F)\asymp_{\alpha,\beta,F} \frac{F(1+\log n)}{\sqrt n}.}
\end{equation}
Each law has at most six support points. Across these families the value of~$m_3$, the union of the supports and the two sets~$K_s=\{\theta s\sqrt\beta\}$, $s=\alpha,\beta$, are independent of~$F$, with the same~$\theta>0$.
\end{theorem}

This includes~$F(x)=x^a$, $0\le a\le1/2$, and~$F(x)=1+\log x$. Uniform integrability of~$|Y|^3$ fails here. With these singleton sets it would force~$e_n^-\asymp r_n$ by Proposition~\ref{prop:criteria}(ii).

\newpage
\subsection{Overview of the proof}\label{sec:proof-guide}

Let~$S_k$ be the position after~$k$ steps and~$t_k=1-kh$. Telescope~$u(t_k,S_k)$ along a policy. For the shortfall we may choose two fixed laws, one at each variance endpoint, and use the sign of~$u_{xx}(t_{k+1},S_k)$ before the last step to match the quadratic term to~$u_t$. For the excess we must follow a nearly optimal discrete policy. Its choice of law can change with the position and the time remaining.

\paragraph{Curvature along a policy.}
Applying Song's bound~$\Lip(u_{xx}(t,\cdot))\le C/t$~\cite[Theorem~2.4]{song2026} separately at each step gives a harmonic sum. To use the dependence between steps, stop with time~$t_*$ remaining and project the slope there onto the earlier histories. This gives a bounded martingale. Translating the payoff while keeping the future decisions fixed bounds the discrepancy between this martingale and the current slope. On short blocks the random part of the slope increment is approximately the curvature times the displacement. The lower variance bound and martingale orthogonality then give
\[
 h\sum_{k:\,t_k\ge t_*} E\,u_{xx}(t_k,S_k)^2\le C
 \qquad\text{for both policies}\quad\text{(Lemma~\ref{lem:energy}).}
\]
Cauchy--Schwarz over the time scales now saves a square root of the logarithm for local jumps. For the shortfall, the contributions of long jumps can be summed separately for each of the two laws. For the excess the law itself may depend on the scale.

\paragraph{What can a distant jump gain?}
The curvature along a path gives no immediate bound at the far end of a jump. Consider a region of width~$\sqrt t$ at distance~$R\sqrt t$. On the time scale~$R^2t$ its relative width is~$1/R$, so the lower probability estimate in Section~\ref{sec:intervals} is of order~$R^{-\nu}$. Transferring a squared curvature bound to that region costs a factor~$R^{\nu/2}$ in amplitude. Dividing by the cubed jump length gives the bound
\[
 R^{-3}\min\{1,R^{\nu/2}D\}\le D^\xi,\qquad
 R\ge1,\quad D\ge0,\quad \xi=\min\{1,6/\nu\}.
\]
For~$s=2^jt_*\in[t_*,1]$, let~$D=D_s(x)$ where~$D_s=\mathcal M_s+\mathcal M_{s/2}$ and~$\mathcal M_s$ is the weighted maximum in~\eqref{eq:maximal}. A weak~$L^2$ bound makes the \emph{expectations}~$\bar D_s=E D_s(S_n)$ square summable (Lemma~\ref{lem:maximal}). Hence
\[
 \sum_{s}\ell(s/h)^{-\eta}\bar D_s^\xi
 \le \left(\sum_s\bar D_s^2\right)^{\xi/2}
      \left(\sum_s\ell(s/h)^{-\eta/p}\right)^p,\qquad p=1-\xi/2.
\]
This is where distant jumps become more expensive for~$\nu>6$. Under~\eqref{eq:zero} the cubic term cancels, so the moment weight enters the full sum. At~$\eta=p$ the last sum is harmonic in the scale index, which produces the double logarithm.

\paragraph{Tests that attain the bounds.}
Zhang~\cite[Sections~4--5]{zhang2026} uses periodic waves and separated peaks. At criticality we go to finer scales and choose the unequal weights in~\eqref{eq:allocate} by the equality case of H\"older's inequality. For~$\nu\le6$, we keep the total slope bounded while a symmetric jump by one period recovers the quadratic loss at negative curvature. For~$\nu>6$, narrow positive peaks surrounded by negative values make terminal visits costly. A single comparison across all scales controls the probability of such visits under a matching policy. The walk can still land one of its remote atoms on a peak just before maturity. Both constructions use~\eqref{eq:fixed-family} (Sections~\ref{sec:sym}--\ref{sec:excess}). Section~\ref{sec:five} supplies the remaining lower bound for Theorem~\ref{thm:pulses}.

Sections~\ref{sec:expansion}--\ref{sec:endpoints} track truncated third moments for each jump size. To obtain a large shortfall we construct a periodic test for which~$u_{tx}$ has negative mean along matching paths on many scales (Sections~\ref{sec:period}--\ref{sec:criteria}). In Theorem~\ref{thm:profiles} two remote atoms have opposite cubic contributions. Varying their separation controls how long truncation retains only one of them.

\newpage
\section{Comparisons for discrete policies}\label{sec:tools}

Let~$t_k=1-kh$, $S_0=0$, $S_{k+1}=S_k+\sqrt h\,Y_{k+1}$ and~$\mathcal F_k=\sigma(Y_1,\ldots,Y_k)$. A policy assigns to each history in~$\R^k$ a conditional law~$\mu_k\in\Theta$ for~$Y_{k+1}$ by a Borel map, with~$s_k=s(\mu_k)$. Evaluation on Borel sets is Borel for the weak topology, so these maps give probability kernels. Their iterates define~$E_k$ on bounded Borel functions of future increments and, by truncation, on nonnegative or conditionally integrable ones. At every history, even a null history, the same kernel works for all translates of a payoff. Kernel integration preserves joint measurability in the history and the translation.

Backward induction integrates the last coordinate first, as in Peng's definition of independence, and gives~$E\phi(S_n)\le Q_h^n\phi(0)$. Conversely, each continuation value retains the Lipschitz bound, so the one-step integral is jointly continuous in state and law. For any~$\varepsilon>0$ choose the first law in a countable dense subset of~$\Theta$ with value strictly above the supremum minus~$\varepsilon$. Its index is Borel. This gives a policy within~$n\varepsilon$ of the value, for every starting point and horizon of at most~$n$ steps.

\subsection{Regularity and the preliminary error}\label{sec:regularity}

For~$u=P_t\phi$ put~$v=u_x$, $q=u_{xx}$, $w=u_t=G(q)$ and~$z=w_x$ at positive times. Unless indicated otherwise, bounds assume~$\phi$ bounded with~$\Lip(\phi)\le1$ and constants may depend on~$\alpha,\beta,m_3$. For~$t>0$, $x,b\in\R$, $0\le a\le t$, we have, for some~$0<\gamma\le1/2$,
\begin{align}
 \|q(t)\|_\infty+\|w(t)\|_\infty&\le C/\sqrt t,\qquad
 \Lip(q(t))+\|z(t)\|_\infty\le C/t,\label{eq:reg}\\
 |w(t,x+b)-w(t,x)-bz(t,x)|&\le C t^{-1-\gamma/2}|b|^{1+\gamma},\label{eq:wr}\\
 |w(t+a,x)-w(t,x)|&\le C t^{-1-\gamma/2} a^{(1+\gamma)/2}.\label{eq:wt}
\end{align}
Song~\cite[Proposition~2.3 and Theorem~2.4]{song2026} bounds the curvature and the spatial Lipschitz constants of~$q,w$ in~\eqref{eq:reg}. To identify~$z$ we must allow~$u_{xxx}$ to be discontinuous where~$q$ changes sign.

Use the smooth approximations of that theorem, with~$G_\epsilon(0)=0$ and~$\alpha/2\le G_\epsilon'\le\beta/2$. Their derivatives~$w^\epsilon=u_t^\epsilon$ and~$z^\epsilon=w_x^\epsilon$ satisfy
\begin{equation*}
 w^\epsilon_t=c_\epsilon w^\epsilon_{xx},\qquad
 z^\epsilon_t=(c_\epsilon z^\epsilon_x)_x,\qquad
 c_\epsilon=G_\epsilon'(u^\epsilon_{xx})\,.
\end{equation*}
The second equation has a uniform interior H\"older estimate by the parabolic Harnack inequality~\cite[Theorem~1.1]{niebelzacher2025}. Indeed, on a backward cylinder of radius~$R$ let~$M,m$ be the supremum and infimum of~$z^\epsilon$. Apply the inequality to~$M-z^\epsilon$ and~$z^\epsilon-m$. At a point of the earlier subcylinder one of these functions is at least~$(M-m)/2$. With~$\delta=1/2$, $\tau=2/5$ and~$t_0$ equal to the top time minus~$4R^2/5$ in that theorem, the later subcylinder contains the backward cylinder of radius~$R/3$ up to its top face. Thus the oscillation contracts by a fixed factor, including the top face by continuity. Iteration from a sufficiently small multiple of~$\sqrt t$, using~$\|z^\epsilon\|_\infty\le C/t$ there, gives a uniform exponent~$\gamma$, decreased if necessary. The locally uniform convergence of~$w^\epsilon$ in positive time and integration in~$x$ identify every locally uniform subsequential limit of~$z^\epsilon$ with~$w_x$. In particular,
\begin{equation*}
 |z(t,x+b)-z(t,x)|\le (C/t)\min\{1,(|b|/\sqrt t)^\gamma\}\,.
\end{equation*}
Integration gives~\eqref{eq:wr}. For~\eqref{eq:wt} apply the semigroup identity to time difference quotients at~$t+a$ and~$t$. The difference of two suprema lies between the infimum and supremum of the differences. Passing to the limit gives
\begin{equation*}
 \inf_{\sigma}E w(t,x+Z_a)\le w(t+a,x)\le\sup_\sigma E w(t,x+Z_a),
 \qquad Z_a=\int_0^a\sigma_s\,dB_s\,.
\end{equation*}
The quotients converge uniformly in space by Song's time modulus for~$q$. Now use~\eqref{eq:wr}, $E Z_a=0$ and~$E Z_a^2\le\beta a$. This proves~\eqref{eq:wt}.

For~$k\le n-2$ write
\begin{equation*}
 m=n-k-1,\qquad (q_k,w_k,z_k)=(q,w,z)(mh,S_k)\,.
\end{equation*}
Call a policy matching if~$s_k q_k/2=w_k$ before the last step. In particular we can use variance~$\beta$ if~$q_k\ge0$ and~$\alpha$ otherwise. Taylor's formula and~\eqref{eq:reg}--\eqref{eq:wt} imply
\begin{align}
 \Delta_k&:=E_k u(t_{k+1},S_{k+1})-u(t_k,S_k)
      =h(s_kq_k/2-w_k)+O(\sqrt h/m), \qquad k\le n-2,\label{eq:rough}\\
 |\Delta_{n-1}|&\le2\sqrt{\beta h}\,.\notag
\end{align}
The spatial Taylor error is bounded by~$C h^{3/2}m_3/(mh)$ after conditioning. The integrated time error is bounded by~$C\sqrt h\,m^{-1-\gamma/2}$. At the last step compare both values to~$\phi(S_{n-1})$.

Consequently for any policy, any bounded Lipschitz~$F$ and~$i\le l\le n$,
\begin{equation}\label{eq:future}
 E_i F(S_l)\le P_{(l-i)h}F(S_i)+\Lip(F)D_n,\qquad
 D_n=C\sqrt h(1+\log n)\,.
\end{equation}
Indeed, apply~\eqref{eq:rough} with terminal test~$F$ at~$l$ and sum the nonpositive quadratic terms and the errors. For a matching policy for~$\phi$ we also have
\begin{equation}\label{eq:matched}
 \big|E_i u(t_l,S_l)-u(t_i,S_i)\big|\le D_n
\end{equation}
by summing the original differences. Both comparisons hold at every history.

\subsection{Retaining the exact value of an exceptional jump}\label{sec:retained}

For~$k\le n-2$ and~$b\in\R$ put
\begin{equation*}
 \mathcal R_k(b)=u(mh,S_k+b)-u(mh,S_k)-v(mh,S_k)b-\tfrac12 q_k b^2.
\end{equation*}

\begin{lemma}\label{lem:exception}
Decompose each~$\mu_k=\xi_k+\zeta_k$ into nonnegative Borel kernels with~$\xi_k$ supported in a fixed interval~$[-H,H]$. Use the convention~$\sgn(0)=0$, and put
\begin{equation*}
 A_0=\alpha^{-1}+\beta^{-1},\qquad B_0=\alpha^{-1}-\beta^{-1},
 \qquad d_0(w)=A_0-B_0\sgn(w).
\end{equation*}
For every policy,
\begin{align}
 E\phi(S_n)-u(1,0)
 &=\sum_{k=0}^{n-2}E\left[h(s_kq_k/2-w_k)
    +\frac{h^{3/2}}6 d_0(w_k)z_k\int y^3\,\xi_k(dy)\right]\notag\\
 &\quad+\sum_{k=0}^{n-2} E\int\mathcal R_k(\sqrt h\,y)\,\zeta_k(dy)
             +O_H(\sqrt h).\label{eq:exception}
\end{align}
In particular, for a matching policy with symmetric~$\xi_k$ only the second sum and the remainder survive.
\end{lemma}

\begin{proof}
Use the full law for the terms through order two. The exact spatial remainder is
\begin{equation*}
 b^2\int_0^1(1-\theta)\big(q(mh,S_k+\theta b)-q_k\big)\,d\theta.
\end{equation*}
For~$\xi_k$ use~$q=G^{-1}(w)=A_0w-B_0|w|$ and~\eqref{eq:wr}. With
\begin{equation*}
 D(w,r)=|w+r|-|w|-\sgn(w)r
\end{equation*}
the integrand in parentheses equals
\begin{equation*}
 d_0(w_k)\theta b z_k-B_0D(w_k,\theta b z_k)
             +O\big((mh)^{-1-\gamma/2}|b|^{1+\gamma}\big).
\end{equation*}
The linear term here gives the factor~$1/6$. After multiplication by~$b^2$ and integration against~$\xi_k$, the last error costs at most~$C_H\sqrt h\,m^{-1-\gamma/2}$.

By convexity~$0\le D(w,\theta r)\le\theta D(w,r)$ on~$0\le\theta\le1$. Hence the absolute contribution of the middle term is at most
\begin{equation*}
 \frac{B_0hH^2}{6}E_kD(w_k,\sqrt h\,z_kY_{k+1}).
\end{equation*}
Nonnegativity permits replacement of~$\xi_k$ by the full law, under which the linear term of~$D$ has zero conditional mean. Writing~$W_i=w(t_i,S_i)$ and using~\eqref{eq:wr}--\eqref{eq:wt} gives
\begin{equation*}
 E_kD(w_k,\sqrt h\,z_kY_{k+1})
 \le E_k|W_{k+1}|-|W_k|+C h^{-1/2}m^{-1-\gamma/2}.
\end{equation*}
Only~$E_k|Y_{k+1}|^{1+\gamma}\le\beta^{(1+\gamma)/2}$ is needed here. After taking expectations the differences telescope and~$|W_{n-1}|\le C/\sqrt h$. The sum after weighting is therefore~$O_H(\sqrt h)$. Include the time errors and the last step of~\eqref{eq:rough} to obtain~\eqref{eq:exception}.
\end{proof}

We also need a one-sided estimate when the truncation grows with~$m$. Since~$G^{-1}$ is concave, $d_0(w)$ is a supergradient even at~$w=0$. Dropping the nonpositive term involving~$D$ in the preceding pointwise calculation gives, for every~$y\in\R$,
\begin{equation}\label{eq:super}
 \mathcal R_k(\sqrt h\,y)
 \le \frac{h^{3/2}}6d_0(w_k)z_k y^3
       +C\sqrt h\,m^{-1-\gamma/2}|y|^{3+\gamma}\,.
\end{equation}
This bound has no dependence on a cutoff radius.

\section{Small intervals and the variance ratio}\label{sec:intervals}

Let~$\underline P_t F=-P_t(-F)$ and~$\underline G(q)=\min_{\alpha\le s\le\beta}sq/2$. The chance of reaching a small interval under the least favorable control will enter both bounds on the excess. We use the spatial decay exponent~$\nu$ for this problem. The corresponding time exponent is~$\nu/2$. It is the positive self-similarity exponent for~$F=-\underline G$ in Armstrong and Trokhimtchouk~\cite[Theorem~1.1]{armstrong2009}. For related control problems see Armstrong and Zeitouni~\cite{az2016} for walks with bounded steps and Hu and Sun~\cite{husun2019} for the upper $G$-capacity. We give the construction and comparisons we need.

\subsection{Computing the exponent}\label{sec:ratio}

For~$d\ge1$ let~$C_d$ solve
\begin{equation}\label{eq:ode}
 F''+yF'+dF=0,\qquad C_d(0)=1,\quad C_d'(0)=0 .
\end{equation}
Write~$D_d$ for the solution decaying as~$y^{d-1}\exp(-y^2/2)$ at positive infinity. Put
\begin{equation}\label{eq:ratio}
 x_d=\text{first positive zero of } C_{d+2},\quad
 y_d=\text{last positive zero of } D_{d+2},\quad
 \mathfrak R(d)=(y_d/x_d)^2 .
\end{equation}

\begin{lemma}\label{lem:exponent}
The function~$\mathfrak R$ is a continuous strictly increasing bijection from~$[1,\infty)$ onto itself. For~$\mathfrak R(\nu)=\beta/\alpha$ there is a positive even~$C^2$ function~$\Psi$ such that
\begin{equation}\label{eq:kernel}
 \Pi(t,x)=t^{-\nu/2}\Psi(x/\sqrt t),\qquad
 \Pi_t=\underline G(\Pi_{xx}).
\end{equation}
For some~$a_*>0$, $\Psi''$ is negative on~$(-a_*,a_*)$ and positive outside its closure. Also
\begin{equation}\label{eq:gaussian}
 c e^{-C y^2}\le\Psi(y),\qquad
 |\Psi(y)|+|\Psi'(y)|+|\Psi''(y)|\le C e^{-c y^2}.
\end{equation}
\end{lemma}

\begin{proof}
For~$r<1$ set
\begin{equation*}
 D_r(y)=\frac1{\Gamma(1-r)}
         \int_0^\infty t^{-r}\exp(-(y+t)^2/2)\,dt .
\end{equation*}
Integration by parts gives the equation with parameter~$r$ and~$-D_r'=D_{r+1}$ when~$r+1<1$. Extend the definition by this derivative relation. Differentiation increases the parameter by one. The definitions agree on overlaps, and the functions and their derivatives depend continuously on the parameter. Substitution~$t=v/y$ and dominated convergence give~$D_d(y)\sim y^{d-1}e^{-y^2/2}$ at positive infinity, locally uniformly in~$d$. Indeed on each compact parameter range take a fixed number of derivatives of the integral with~$r=d-j<1$. The leading polynomial factor is~$(y+t)^j$ and the rescaled integrands are dominated by powers of~$v$ times~$e^{-v}$. This also gives~$D_1=e^{-y^2/2}$ directly from~$D_0$. The specified asymptotic fixes the solution, since a second solution on a positive tail is obtained by multiplying~$D_d(y)$ by a primitive of~$e^{-y^2/2}/D_d(y)^2$, which diverges there.

For either solution at parameter~$d+2$, multiplication by~$e^{y^2/4}$ changes the equation to
\begin{equation*}
 H''+(d+3/2-y^2/4)H=0 .
\end{equation*}
At~$d=1$ both zeros in~\eqref{eq:ratio} equal one, since~$C_3=-D_3=(1-y^2)e^{-y^2/2}$. Increasing~$d$ moves the first zero of the even solution strictly to the left and the last zero of the decaying solution strictly to the right. In fact for solutions~$U,V$ of the transformed equations at~$d<d'$ we have~$(U'V-UV')'=(d'-d)UV$. For the even solutions the expression vanishes at zero and would be nonpositive at the first zero of~$U$ if~$V$ stayed positive up to that point. For the decaying solutions it vanishes at infinity and would be nonnegative at the last zero of~$U$ if~$V$ stayed positive to its right. Both alternatives contradict the identity, including coincident zeros. This proves existence and strict ordering. The zeros are simple, hence continuous in the parameter by local convergence and, for the last zero, uniform positivity sufficiently far out on compact parameter ranges. Comparison with the cosine of frequency~$\sqrt{d+1}$ on~$[0,1]$ by the same identity gives~$x_d\to0$.

We have~$C_d''=-d C_{d+2}$. Thus~$C_d$ decreases up to~$x_d$, where~$d C_d(x_d)=-x_d C_d'(x_d)>0$. On~$(y_d,\infty)$, $D_d''=D_{d+2}>0$ and~$D_d,D_d'$ tend to zero, so~$D_d>0$ and~$D_d'<0$ up to~$y_d$ from the right. Define~$\Psi$ on the positive half-line by~$C_\nu(y/\sqrt\beta)$ up to~$a_*=\sqrt\beta\,x_\nu=\sqrt\alpha\,y_\nu$, followed by a positive multiple of~$D_\nu(y/\sqrt\alpha)$ chosen for continuity. Both logarithmic derivatives equal~$-\nu/a_*$ at the join, and both second derivatives vanish there. Even extension gives the stated function. The equation follows by scaling~\eqref{eq:ode} on each interval, and the tail asymptotic gives~\eqref{eq:gaussian}.
\end{proof}

We include a calculation of~$\mathfrak R(6)$. Zhang~\cite[Section~3.1]{zhang2026} gives a tighter enclosure. In the variable~$X=y^2$, $C_{d+2}(y)=\sum_{j\ge0} c_j X^j$ with
\begin{equation}\label{eq:series}
 c_0=1,\qquad c_j=-\frac{2j+d}{2j(2j-1)}c_{j-1}.
\end{equation}
For~$d=6$, $y_6^2$ is the largest root of~$X^3-21X^2+105X-105$, by differentiation of~$D_1$. The bounds
\begin{equation}\label{eq:critical}
 \begin{aligned}
 0.3294595526&<x_6^2<0.3294595527,\\
 14.0657980762&<y_6^2<14.0657980763
 \end{aligned}
 \qquad\Longrightarrow\qquad
 42.69355<\mathfrak R(6)<42.69356
\end{equation}
follow by substitution. For the first interval use the consecutive partial sums through~$j=12,13$. On~$[0,0.34]$ the derivative series is alternating with decreasing term sizes and negative sum. The cubic is increasing above~$14$. Similarly~$x_8^2>1/4$ by~\eqref{eq:series}, and~$y_8^2<21$ since~$X^4-36X^3+378X^2-1260X+945$ and its first four derivatives are positive at~$21$. In particular~$\mathfrak R(8)<84$.

\subsection{Hitting intervals}\label{sec:reach}

For~$Z_T=\int_0^T\sigma_s\,dB_s$ we have
\begin{equation}\label{eq:subgaussian}
 \sup_\sigma\Pr(|Z_T|\ge l)\le2e^{-l^2/(2\beta T)}\quad(l>0),\qquad
 \inf_\sigma\Pr(|x+Z_1|\le b)\ge c_b e^{-C_b x^2}\quad(b>0).
\end{equation}
The first inequality follows from the exponential martingale. For the second, write~$Z_1$ as a Brownian motion at a random time in~$[\alpha,\beta]$. Require the Brownian motion at time~$\alpha$ to be within~$b/2$ of~$-x$, and its subsequent increments from that time to stay within~$b/2$ until~$\beta$. This works for every possible time change. The Gaussian density and the Brownian small-ball probability give the bound. The time change follows by inverting the quadratic variation and applying optional sampling to the exponential martingale with imaginary parameter at two inverse times. The resulting increments have conditional characteristic functions of independent centered Gaussians, and continuity gives the Brownian motion. One may extend the martingale by independent Brownian increments past the original horizon.

We use classical comparison for both semigroups in positive time. On the line the compared functions will be bounded on finite time intervals. To exclude contact at infinity add~$\epsilon e^{Ct}(1+x^2)$ to a supersolution with~$C>\beta+1$, apply the first contact test and let~$\epsilon\downarrow0$. This also permits successive comparisons at a finite number of times when the majorant jumps upwards.

Let~$F$ take values in~$[0,1]$ and equal one on~$[-b,b]$, with~$F$ Lipschitz. Then for~$T\ge1$,
\begin{equation}\label{eq:reach}
 \underline P_T F(x)\ge c_b T^{-\nu/2}\exp(-C_b x^2/T).
\end{equation}
In fact~$\underline P_1 F$ dominates~$c\Pi(t_0,\cdot)$ for a small fixed~$t_0>0$ by~\eqref{eq:subgaussian} and~\eqref{eq:gaussian}. Apply the lower semigroup for time~$T-1$ and use~\eqref{eq:kernel}.

Together with~\eqref{eq:kernel}, this proves the interpretation of~$\nu$ in Section~\ref{sec:questions}. Bound the indicator of~$[-1,1]$ below by a tent equal to one on~$[-1/2,1/2]$ and above by~$C\Pi(1,\cdot)$. At time~$T=\delta^{-2}$ the two lower values at zero both have order~$T^{-\nu/2}$ by~\eqref{eq:reach} and~\eqref{eq:kernel}. Scale space by~$\delta$.

For an upper estimate let~$\omega=\alpha/\beta$ and~$H(t,x)=t^{-\omega/2}\exp(-x^2/(2\beta t))$. For every~$\alpha\le a\le\beta$,
\begin{equation*}
 H_t-\tfrac a2 H_{xx}
   =\frac H{2t}\left(\frac a\beta-\omega+
                   \left(1-\frac a\beta\right)\frac{x^2}{\beta t}\right)\ge0 .
\end{equation*}
Consequently if~$0<d\le b$, $0\le F\le\ind_{\{\dist(\cdot,b\Z)\le 2d\}}$ and~$F$ is Lipschitz, then
\begin{equation}\label{eq:lattice}
 \|P_T F\|_\infty\le C(d/b)^\omega\qquad(T\ge b^2/2).
\end{equation}
Compare up to~$b^2/2$ with~$C d^\omega\sum_{c\in b\Z}H(t+d^2,x-c)$. It dominates the initial value for fixed large~$C$, and the Gaussian series at~$b^2/2$ has the indicated bound. Use contraction for later times.

\subsection{From a terminal position to an earlier visit}\label{sec:transfer}

We give a comparison for arbitrary discrete policies. It will be important that the set of targets may have arbitrarily many components. For~$\mathcal D\subseteq\R$ write~$d_{\mathcal D}(x)=\dist(x,\mathcal D)$, taking~$d_\varnothing=\infty$. Recall~$\ell(v)=1+\log v$ for~$v\ge1$.

\begin{lemma}\label{lem:transfer}
There is an exponent~$a>2$ depending only on~$\alpha,\beta$ with the following property. Fix~$b>0$. Let~$s=mh$ for a positive integer~$m$ and~$L\ge1$. If~$s/2\le t_i\le 2s$, then for every~$\mathcal D\subseteq\R$,
\begin{align}
 E\!\left[\left(1+\frac{d_{\mathcal D}(S_n)}{L\sqrt s}\right)^{-a}\right]
 \le C_b L^\nu\left(
   \Pr\{d_{\mathcal D}(S_i)<b\sqrt s\}
     +\frac{\ell(L^2m)}{\sqrt m}+s^{\nu/2}\right).\label{eq:transfer}
\end{align}
The coefficient~$C_b$ may also depend on~$\alpha,\beta,m_3$. In front of the probability alone it may be taken independent of~$m_3$.
\end{lemma}

\begin{proof}
The conclusion holds for~$8\lceil L^2m\rceil>n$ by the last term, since then~$L^2s>1/16$. Otherwise set~$M=\lceil L^2m\rceil$ and write
\begin{equation*}
 r_j=2^j\sqrt{Mh},\qquad k_j=n-8\cdot4^j M,\qquad
 N=\max\{j\ge0:k_j\ge0\},
\end{equation*}
where the indices are integers. For~$W_j(x)=(1+d_{\mathcal D}(x)/r_j)^{-a}$ put~$Y_j=E W_j(S_{k_j})$. The empty set is harmless, so take~$\mathcal D$ nonempty. In~\eqref{eq:future} on a horizon of~$l$ steps the harmonic sum in~\eqref{eq:rough} allows~$C\sqrt h\,\ell(l)$ in place of~$D_n$. Since~$\Lip(W_j)\le a/r_j$ and
\begin{equation*}
 W_j(x+y)\le(1+|y|/r_j)^a W_j(x),
\end{equation*}
comparison from~$k_0$ to~$n$ and the continuous tail bound~\eqref{eq:subgaussian} bound the left side of~\eqref{eq:transfer} by~$C_a(Y_0+\ell(M)/\sqrt M)$.

Choose~$0<\rho<2^{-\nu-1}$. Take~$a$ large and then~$D\ge4$ large enough that for~$0\le j<N$,
\begin{equation}\label{eq:rec}
 Y_j\le\Pr\{d_{\mathcal D}(S_{k_j})\le 2D r_j\}
           +\rho Y_{j+1}+C\frac{\ell(4^j M)}{2^j\sqrt M}.
\end{equation}
To see this, split off the function~$W_j(x)\min\{1,(d_{\mathcal D}(x)/r_j-D)^+\}$, which is Lipschitz with seminorm at most~$(a+1)/r_j$. For its conditional expectation from~$k_{j+1}$ use~\eqref{eq:future} over duration~$24r_j^2$. For the continuous displacement~$Y$ from~$x$ write~$u=d_{\mathcal D}(x+Y)/r_j$, $v=d_{\mathcal D}(x)/r_j$. If~$u>D$ and~$|Y|/r_j\le u/4$ then
\begin{equation*}
 \frac{W_j(x+Y)}{W_{j+1}(x)}
  =\left(\frac{1+v/2}{1+u}\right)^a\le (3/4)^a\le\rho/2.
\end{equation*}
On the rest of~$\{u>D\}$ the quotient is at most~$(1+|Y|/r_j)^a$ and~$|Y|/r_j>D/4$. The expectation of this bound on that tail is at most~$\rho/2$ by~\eqref{eq:subgaussian} for large~$D$. The part left after splitting off the function vanishes for~$d_{\mathcal D}>2Dr_j$. This proves~\eqref{eq:rec} without any exponential moment assumption on the discrete jumps.

Next use a tent function of~$d_{\mathcal D}/\sqrt s$ equal to one up to~$b/2$ and zero from~$b$ onwards. At~$k_j$ on~$\{d_{\mathcal D}(S_{k_j})\le 2D r_j\}$ there is a target point within~$(2D+1)r_j$. The duration up to~$i$ lies in~$[6r_j^2,8r_j^2]$. By~\eqref{eq:reach} scaled by~$\sqrt s$, the lower continuous value of the tent is at least~$c_b(2^jL)^{-\nu}$. This estimate is pointwise and needs no measurable choice of target. Apply~\eqref{eq:future} to the negative tent and take expectations. We obtain
\begin{equation*}
 \Pr\{d_{\mathcal D}(S_{k_j})\le2Dr_j\}
 \le C_b (2^j L)^\nu\left(\Pr\{d_{\mathcal D}(S_i)<b\sqrt s\}
                       +\ell(4^j M)/\sqrt m\right).
\end{equation*}
Iterate~\eqref{eq:rec} and use the last estimate for~$j<N$. The two series are bounded as asserted since~$\rho 2^\nu<1$ and~$\ell(4^j M)\le C(1+j)\ell(L^2m)$. The remaining term is at most~$\rho^N\le C(Mh)^{\nu/2}$. This proves~\eqref{eq:transfer}. Only the additive errors from~\eqref{eq:future} used~$m_3$.
\end{proof}

\section{The upper bounds}\label{sec:general}

Zhang~\cite[Sections~3.3--3.4]{zhang2026} sums squared local derivatives along two policies. We use a martingale at a common cutoff time to control curvature, then a weak~$L^2$ estimate to pass to spatial maxima. Write~$L_n=\ell(n)$.

\subsection{Curvature along a policy}

Use either a matching policy or one within~$h^2$ of the supremum at every step and history for the discrete continuation value. By~\eqref{eq:matched}, both give~$E\phi(S_n)\ge u(1,0)-D_n$ after absorbing the optimization error~$nh^2=h$ into~$D_n$. Applying~\eqref{eq:future} to the prefix and the continuation gives
\begin{equation}\label{eq:prefix}
 u(1,0)-2D_n\le E u(t_k,S_k)\le u(1,0)+D_n.
\end{equation}

\begin{lemma}\label{lem:energy}
Fix~$B_*>1/\gamma$ and~$P_*>6B_*+10$ depending only on~$\gamma$. Set
\begin{equation}\label{eq:cut}
 M=\lceil L_n^{P_*}\rceil,\qquad t_*=Mh,\qquad N=n-M,\qquad
 \vartheta=L_n^{-B_*}.
\end{equation}
On any deterministic block~$k<l$, for every policy and~$2<d\le3$,
\begin{equation}\label{eq:blockmom}
 E_k|S_l-S_k|^d\le C_d((l-k)h)^{d/2}.
\end{equation}
For large~$n$, under either of the two policies specified above,
\begin{equation}\label{eq:qenergy}
 h\sum_{k=0}^N E q(t_k,S_k)^2\le C.
\end{equation}
\end{lemma}

\begin{proof}
The process~$M_k=E_k v(t_*,S_N)$ is a martingale up to~$N$, bounded by one. For~$k\le N$ consider
\begin{equation*}
 F(r)=u(t_k,S_k+r)+D_n-E_k u(t_*,S_N+r)\qquad(r\in\R).
\end{equation*}
At each history, continue with the same rules on future increments after shifting the state by~$r$, ignoring the shift in those rules. By~\eqref{eq:future} and the semigroup identity~$F\ge0$, with a single conditional kernel working for every~$r$. Also~$EF(0)\le4D_n$ by~\eqref{eq:prefix}. Bounded spatial derivatives allow differentiation through the conditional expectation. A nonnegative function with Lipschitz derivative satisfies~$|F'(0)|^2\le2\Lip(F')F(0)$ by minimizing its quadratic upper bound. Here~$\Lip(F')\le C/\sqrt{t_*}$, so
\begin{equation}\label{eq:trackv}
 E|v(t_k,S_k)-M_k|^2\le C D_n/\sqrt{t_*}.
\end{equation}

Consider the time bands starting at~$T=2^j t_*$ for integers~$j\ge0$ with~$T\le1/2$. Their upper ends are~$2T$ except on the last band, where the upper end is~$1\le4T$. Partition the grid intervals in each band in forward step order into blocks of~$\lfloor\vartheta T/h\rfloor$ steps, merging a shorter last block with its predecessor. Since~$\vartheta t_*/h\to\infty$, the number per band is~$O(\vartheta^{-1})$ and all block durations are comparable to~$\vartheta T$.

For any deterministic block from~$k$ to~$l$ set~$\Delta=(l-k)h$, $Y=S_l-S_k$. We have~$E_kY=0$, $\alpha\Delta\le E_k Y^2\le\beta\Delta$ by centering and the variance bounds. To prove~\eqref{eq:blockmom} note that the remainder after the linear term in~$|x+y|^d$ is at most~$C_d(|x|^{d-2}y^2+|y|^d)$. Apply this with~$x=S_i-S_k$ and~$y=S_{i+1}-S_i$, condition at~$i$ and then at~$k$. The linear term vanishes and the summed errors are at most
\begin{equation*}
 C_d\sum_{i=k}^{l-1}\big[h((i-k)h)^{(d-2)/2}+h^{d/2}\big]\le C'_d\Delta^{d/2}
\end{equation*}
by conditional Jensen.

Return to a block in the band~$[T,4T]$. By~\eqref{eq:reg} and~\eqref{eq:wt}, since~$q=G^{-1}(w)$,
\begin{align*}
 v(t_l,S_l)&=v(t_l,S_k)+q(t_k,S_k)Y+R,\\
 |R|&\le C T^{-1/2}|Y|
  \big((|Y|/\sqrt T)^\gamma+(\Delta/T)^{\gamma/2}\big).
\end{align*}
Taking~$d=2+2\gamma\le3$ gives~$E_kR^2\le C(\Delta/T)\vartheta^\gamma$. The intercept is known at~$k$ and the conditional variance of the linear term is at least~$\alpha\Delta q(t_k,S_k)^2$. Predict~$v(t_l,S_l)$ by~$M_k$ to bound its conditional variance. The same modulus of~$q$ gives~$E|q(t_i,S_i)-q(t_k,S_k)|^2\le C\vartheta^\gamma/T$ for~$k\le i\le l$. Consequently
\begin{equation*}
 h\sum_{i=k}^l E q(t_i,S_i)^2
 \le C E|M_l-M_k|^2+C E|v(t_l,S_l)-M_l|^2+C(\Delta/T)\vartheta^\gamma .
\end{equation*}
By orthogonality the martingale increments contribute at most one before multiplication by~$C$. Summing and using~\eqref{eq:trackv} gives
\begin{equation*}
 C\big(1+L_n\vartheta^{-1}D_n/\sqrt{t_*}+L_n\vartheta^\gamma\big)\le C',
\end{equation*}
since~$2+B_*-P_*/2<0$ and~$1-B_*\gamma<0$.
\end{proof}

\subsection{A spatial maximum at each scale}\label{sec:maximum}

Let~$\mathcal S=\{2^j t_*:j\in\Z,\ j\ge0,\ 2^j t_*\le1\}$. Define for~$s>0$
\begin{equation}\label{eq:maximal}
 A_s(y)=\sqrt s\,\max_{s\le t\le2s}|w(t,y)|,\qquad
 \mathcal M_s(x)=\sup_{y\in\R}\frac{A_s(y)}{(1+|x-y|/\sqrt s)^{\nu/2}} .
\end{equation}
These functions are bounded uniformly by~\eqref{eq:reg}. The supremum is measurable, since one may use rational positions. For any~$x,x'$,
\begin{equation}\label{eq:shift}
 \mathcal M_s(x)\le (1+|x-x'|/\sqrt s)^{\nu/2}\mathcal M_s(x').
\end{equation}

\begin{lemma}\label{lem:maximal}
Under either policy in Lemma~\ref{lem:energy}, set~$a_s=E \mathcal M_s(S_n)$. Then
\begin{equation}\label{eq:ms}
 \sum_{s\in\mathcal S} a_s^2\le C .
\end{equation}
\end{lemma}

\begin{proof}
First fix~$s\ge2t_*$ in~$\mathcal S$. Write~$m=s/h$ and
\begin{equation*}
 B_s(y)=\sqrt s\sup_{\substack{s/2\le t\le2s\\|x-y|\le\sqrt s}}|w(t,x)|.
\end{equation*}
For a small constant~$\epsilon>0$ call~$y$ good if~$A_s(y)>\epsilon B_s(y)$, and let~$\mathcal M_s^g$ denote the supremum over good points, zero for the empty set. At a good point, there is a time interval in~$[s/2,2s]$ of length~$b s$ on which
\begin{equation}\label{eq:persist}
 \sqrt s\,|w(t,x)|\ge A_s(y)/2\qquad(|x-y|\le b\sqrt s)
\end{equation}
for some~$0<b<1/8$ independent of~$s,y$. Indeed apply the local estimates for the linear equation of~$w$ in Appendix~\ref{app:local} on a backward cylinder from a maximizing time. The spatial Lipschitz and time continuity bounds there, in scaled coordinates, are multiples of~$B_s(y)$. Choose~$b$ small depending on~$\epsilon$.

Write~$I_s=\{i:s/2\le t_i\le2s\}$. We claim that, for every~$\lambda>0$,
\begin{equation}\label{eq:weak}
 \lambda^2\Pr\{\mathcal M_s^g(S_n)>\lambda\}\le C_\epsilon H_s,\quad
 H_s=h\sum_{i\in I_s} E q(t_i,S_i)^2+
     (1+|\log s|)\left(\frac{L_n}{\sqrt m}+s^{\nu/2}\right).
\end{equation}
For~$s>1/2$ the claim follows from~$\mathcal M_s^g\le C$. Hence we may take~$s\le1/2$ and consider only~$\lambda^2>s^{\nu/2}$. Partition~$\R$ into half-open cells of length~$\sqrt s$. In each cell with supremum of the good values greater than~$\lambda$, choose a good representative~$y$ attaining more than half that supremum and more than~$\lambda$. There are only countably many such deterministic choices. Group them by the dyadic number~$L\ge1$ for which
\begin{equation*}
 L^{\nu/2}\lambda\le A_s(y)<(2L)^{\nu/2}\lambda.
\end{equation*}
Each represented cell can contribute to the event only if~$S_n$ lies within~$C L\sqrt s$ of its representative. Moreover~$\lambda^2 L^\nu\le C$, so~$L\le C/\sqrt s$ and there are at most~$C(1+|\log s|)$ groups.

Partition~$[s/2,2s]$ into a fixed number of equal intervals of length between~$bs/4$ and~$bs/2$. For each representative choose one such interval contained in the interval from~\eqref{eq:persist}, and subdivide its group accordingly. For a resulting set~$\mathcal D$ of representatives and any grid time~$t_i$ in its chosen interval, Lemma~\ref{lem:transfer} gives
\begin{align*}
 \lambda^2\Pr\{d_{\mathcal D}(S_n)\le C L\sqrt s\}
 &\le C_\epsilon\lambda^2 L^\nu\Pr\{d_{\mathcal D}(S_i)<b\sqrt s\}
       +C_\epsilon\left(\frac{L_n}{\sqrt m}+s^{\nu/2}\right).
\end{align*}
On the event in the first term, $s q(t_i,S_i)^2\ge c\lambda^2 L^\nu$ by~\eqref{eq:persist}. Average over the grid times of that interval, of which there are at least~$c_b s/h$ for large~$n$. The first term is bounded after averaging by
\begin{equation*}
 C_\epsilon h\sum_{i\in I_s}
 E\left[q(t_i,S_i)^2\ind_{\{d_{\mathcal D}(S_i)<b\sqrt s\}}\right].
\end{equation*}
These indicator functions have bounded overlap when summed over all groups, since there is at most one representative per cell. The larger intervals around the terminal position need no such restriction. Summation proves~\eqref{eq:weak}.

Integrating the minimum of one and~$C_\epsilon H_s/\lambda^2$ gives~$E \mathcal M_s^g(S_n)\le C'_\epsilon\sqrt{H_s}$. For the other points~$A_s(y)\le\epsilon B_s(y)$, and the triangle inequality gives
\begin{equation*}
 \mathcal M_s(x)\le \mathcal M_s^g(x)+C_\nu\epsilon\big(\mathcal M_s(x)+\mathcal M_{s/2}(x)\big).
\end{equation*}
The coefficient~$C_\nu$ here is independent of~$\epsilon$. By bounded overlap in time and~\eqref{eq:qenergy}, $\sum H_s\le C$. Indeed~$\sum (1+|\log s|)s^{\nu/2}\le C$ and the sum involving~$1/\sqrt m$ is at most~$C L_n^2/\sqrt M$. Take expectations and the Euclidean norm over~$s\in\mathcal S$, bounding~$a_{t_*}$ by a constant. For~$2 C_\nu\epsilon<1/2$ the last two terms can be absorbed, proving~\eqref{eq:ms}.
\end{proof}

\subsection{A jump larger than the local scale}

Let~$D_s(x)=\mathcal M_s(x)+\mathcal M_{s/2}(x)$, $\bar D_s=E D_s(S_n)$, and put~$\xi=\min\{1,6/\nu\}=2(1-p)$. By~\eqref{eq:ms}, $\sum_{s\in\mathcal S} \bar D_s^2\le C$. For~$s\le t\le2s$ we have
\begin{align}
 \sqrt s\,\sup_{|y-x|\le 2\sqrt s}|q(t,y)|
   +s\sup_{|y-x|\le 2\sqrt s}|z(t,y)|&\le C D_s(x),\label{eq:localcost}\\
 E D_s(S_k)^\theta&\le C \bar D_s^\theta
        \quad(t_k\le 3s,\ 0<\theta\le1).\label{eq:later}
\end{align}
For the first use~$|q|\le2|w|/\alpha$ and apply the local slope estimate of Appendix~\ref{app:local} to~$w$ on cylinders of radius~$\sqrt s/2$. For the second, condition at~$k$. With probability at least~$1/2$, $|S_n-S_k|\le C\sqrt s$ by the conditional variance bound. On this event~\eqref{eq:shift} bounds~$D_s(S_k)$ by~$C D_s(S_n)$. Take expectations, then apply Jensen's inequality.

We record a consequence used below and in Section~\ref{sec:profiles}. For either policy and all real~$1\le u<v$ we have
\begin{equation}\label{eq:band-sum}
 h\sum_{k:\,u\le n-k-1<v} E|z_k|\le C\sqrt{1+\log(v/u)}\,.
\end{equation}
This holds also with~$|z_k|$ replaced by the supremum of~$|z(mh,y)|$ for~$|y-S_k|\le\sqrt{mh}$. First take~$u\ge M$. Each dyadic band~$s\le mh<2s$ costs at most~$C\bar D_s$ by~\eqref{eq:localcost}--\eqref{eq:later}, since~$t_k=mh+h\le3s$ and~$\sum_{s\le mh<2s}1/m\le C$. Apply Cauchy--Schwarz over at most~$C(1+\log(v/u))$ bands. Over the entire horizon we get~$C\sqrt{L_n}$ by adding~$C\ell(M)$ for~$m<M$ from~\eqref{eq:reg}.

To cover arbitrary intervals, condition at the start of the last~$N'=\min\{n,\lceil v\rceil\}$ steps. Put~$T=N'h$. At starting position~$x$ rescale the test to
\begin{equation}\label{eq:restart}
 \phi_{T,x}(y)=T^{-1/2}\phi(x+\sqrt T\,y),\qquad
 P_t\phi_{T,x}(y)=T^{-1/2}P_{Tt}\phi(x+\sqrt T\,y)\,.
\end{equation}
The test remains bounded with Lipschitz seminorm at most one. Its curvature has the original sign and its mixed derivative equals~$Tz$ at the corresponding point. Thus the sum with step~$1/N'$ is unchanged. Matching persists, and a stepwise error~$h^2$ becomes at most~$h^2/\sqrt T=T^{3/2}/(N')^2\le1/(N')^2$. If~$u\ge\lceil\ell(N')^{P_*}\rceil$, apply the first case after scaling. Otherwise, for large~$N'$ we have~$u\le\sqrt{N'}$ and~$v>N'-1$, so the whole-horizon estimate~$C\sqrt{\ell(N')}$ suffices. A bounded number of steps is covered by~\eqref{eq:reg}.

As in Sun~\cite[Section~7.1, (38)--(41)]{sun2026}, divide the remainder by the cubed jump length. To use~\eqref{eq:ms} we integrate in time at both ends of a long jump, as in Zhang~\cite[(3.8)]{zhang2026}.

Fix~$t=mh=t_{k+1}\ge t_*$ and the unique~$s\in\mathcal S$ with~$s\le t<2s$. For~$x=S_k$ write~$\mathcal R_k(b)$ as in Section~\ref{sec:retained}. If~$0<|b|\le\sqrt t$, then
\begin{equation}\label{eq:short}
 t|\mathcal R_k(b)|/|b|^3\le C D_s(x)
\end{equation}
by~\eqref{eq:localcost} and~$q=G^{-1}(w)$. For~$|b|>1$ we have~$t|\mathcal R_k(b)|/|b|^3\le C\sqrt t$ by~\eqref{eq:reg}. In the intermediate range we claim
\begin{equation}\label{eq:long}
 \frac{t|\mathcal R_k(b)|}{|b|^3}
 \le C\sum_{\substack{r\in\mathcal S\\r\ge s}}\frac{s}{r}\,D_r(x)^\xi
 \qquad(\sqrt t<|b|\le1).
\end{equation}

To prove this, set~$T=b^2$. Integrate in time at both ends of the jump to obtain
\begin{align*}
 \mathcal R_k(b)
 &=u(T,x+b)-u(T,x)-bv(T,x)-\tfrac12 b^2 q(t,x)\\
 &\quad +b\int_t^T z(l,x)\,dl
       +\int_t^T\big(w(l,x)-w(l,x+b)\big)\,dl .
\end{align*}
Use~$v_t=z$, which follows by integrating~$u_t=w$ and differentiating in space. For the first three terms together choose~$r$ with~$r\le T<2r$ and use the first part of~\eqref{eq:localcost}. After multiplication by~$t/|b|^3$ the bound is~$C(s/r)D_r(x)$. The curvature term costs~$C D_s(x)$. In the integrals, on each intersecting band~$[r,2r]$ with~$s\le r\le T$, the terms at~$x$ cost at most~$C(s/r)D_r(x)$ since~$|b|\ge\sqrt r$. For the term at~$x+b$ the cost is at most
\begin{equation*}
 C\frac{s}{r}\left(\frac{\sqrt r}{|b|}\right)^3
     \min\left\{1,\left(\frac{|b|}{\sqrt r}\right)^{\nu/2}D_r(x)\right\}
 \le C\frac{s}{r}D_r(x)^\xi .
\end{equation*}
Indeed~$\min(1,A)\le A^\xi$ and~$\nu\xi/2\le3$. The~$D_r$ are uniformly bounded, proving~\eqref{eq:long}. This calculation accounts for the number six in the critical variance ratio.

\begin{proof}[Proof of the upper bounds in Theorems~\ref{thm:pulses} and~\ref{thm:minus}]
For~$mh<t_*$ and the last step, use~\eqref{eq:rough}. Their total error is~$O(\sqrt h\,\ell(M))=O(\sqrt{hL_n})$. At the other steps keep the linear and quadratic terms and use the exact spatial remainder. The time errors sum to~$O(\sqrt h)$ by~\eqref{eq:wt}. The quadratic loss has the required sign for the excess and vanishes for a matching policy.

For both policies, integrate~\eqref{eq:short} against the increment law with~$b=\sqrt h\,y$. By~\eqref{eq:later} and~$m_3<\infty$ the cost is at most
\begin{equation*}
 C\sqrt h\sum_{s\in\mathcal S}\bar D_s\sum_{s\le mh<2s}\frac1m
       \le C'\sqrt{hL_n}
\end{equation*}
by Cauchy--Schwarz. For the shortfall choose one fixed law at each endpoint for a matching policy. For~$|y|>\sqrt m$ use~$|\mathcal R_k(\sqrt h\,y)|\le C\sqrt h\, y^2/\sqrt m$. For either fixed law~$\mu$ we have
\begin{equation*}
 \int y^2\sum_{1\le m<y^2}m^{-1/2}\,\mu(dy)\le2m_3.
\end{equation*}
Summing over the two laws proves~\eqref{eq:universal}. Equivalently, one can apply the finite-generator estimate in Zhang~\cite[Sections~3.4--3.5]{zhang2026} to these two laws. Restricting the family can only decrease the discrete value and leaves the continuous one unchanged.

For the excess use the near maximizing policy, including its error of at most~$h$. Jumps with~$|b|>1$ cost~$C\sqrt h$ in total since~$\sum_{m=1}^n\sqrt{mh}/m\le2$. For~$\sqrt m<|y|\le 1/\sqrt h$, the integral of~$|y|^3$ against any available law is at most~$C\ell(m)^{-\eta}$ by~\eqref{eq:logm}. Equations~\eqref{eq:long} and~\eqref{eq:later} bound the remaining cost by
\begin{align*}
 C\sqrt h\sum_{s\in\mathcal S}\ell(s/h)^{-\eta}
       \sum_{r\in\mathcal S:\,r\ge s}\frac{s}{r}\bar D_r^\xi
 &\le C_\eta\sqrt h\sum_{r\in\mathcal S}\ell(r/h)^{-\eta}\bar D_r^\xi .
\end{align*}
Here~$\ell(r/h)/\ell(s/h)\le1+\log(r/s)$ and the geometric series with this polynomial factor converges. Reduce~$\eta$ in the last bound to~$\eta'=\min\{\eta,(1-\xi)/2\}$. H\"older's inequality gives
\begin{equation*}
 \sum_{r\in\mathcal S}\ell(r/h)^{-\eta'}\bar D_r^\xi
 \le\left(\sum \bar D_r^2\right)^{\xi/2}
       \left(\sum \ell(r/h)^{-2\eta'/(2-\xi)}\right)^{1-\xi/2}
 \le C L_n^{1-\xi/2-\eta'} .
\end{equation*}
The last sum runs over dyadic scales and~$2\eta'/(2-\xi)<1$. This proves~\eqref{eq:uniform-log} since~$1-\xi/2-\eta'=\max\{1/2,1-3/\nu-\eta\}$. The finitely many smaller~$n$ can be included by increasing the constants.
\end{proof}

\subsection{Cancellation of the third moment}\label{sec:cancel}

\begin{proof}[Proof of the upper estimates in Theorem~\ref{thm:zero}]
When~\eqref{eq:zero} holds we can apply the logarithmic weight to the short jumps too. Retaining its full power in the sum over scales will give a harmonic series precisely at~$\eta=p$. We then have to treat the last~$M$ steps more accurately, since the estimate~$O(\sqrt h\,\ell(M))$ would obscure the critical rate.

\emph{The prefix.}
Fix a bounded test with~$\Lip(\phi)\le1$ and a policy within~$h^2$ of the discrete supremum at every step and history for the entire horizon. Define
\begin{equation*}
 U(H)=\sup_{\mu\in\Theta}\int_{|y|>H}|y|^3\big(\log(2+|y|)\big)^\eta\,\mu(dy),
 \qquad u_M=U(M^{1/4})\,.
\end{equation*}
For~$m\ge M$ split the integral at~$H_m=m^{1/4}$. For any available law,
\begin{equation*}
 \left|\int_{|y|\le H_m}y^3\,\mu(dy)\right|
 \le\int_{|y|>H_m}|y|^3\,\mu(dy)
 \le C_\eta u_M\ell(m)^{-\eta}
\end{equation*}
by~\eqref{eq:zero}. Apply~\eqref{eq:super} on the inner part. Since~$mh|z_k|\le C D_s(S_k)$ on~$s\le mh<2s$, the resulting upper bound is
\begin{equation*}
 C\sqrt h\left(u_M m^{-1}\ell(m)^{-\eta}D_s(S_k)
                    +m_3 m^{-1-\gamma/4}\right).
\end{equation*}
The second term uses~$|y|^\gamma\le m^{\gamma/4}$ on the retained range. The first term also bounds the contribution of~$H_m<|y|\le\sqrt m$ by~\eqref{eq:short}.

For~$|y|>\sqrt m$ repeat the estimate of the long jumps with~$u_M$ in place of~$M_\eta$. When~$|y|>1/\sqrt h$, keep~$\ell(M)^{-\eta}$ and sum~$\sqrt{mh}/m$ as before. In the other sums use~$D_s\le C D_s^\xi$ and~\eqref{eq:later} for all~$r\ge s$, since~$t_k\le3r$. Dropping the nonpositive quadratic terms and summing the time errors gives
\begin{equation}\label{eq:prefix-zero}
 \frac1{\sqrt h}\sum_{k=0}^{n-M-1}E\Delta_k
 \le C M^{-\gamma/4}
    +C u_M\left[\ell(M)^{-\eta}+
          \sum_{r\in\mathcal S}\ell(r/h)^{-\eta}\bar D_r^\xi\right].
\end{equation}
The averages~$\bar D_r$ all refer to the original policy, including its continuation.

\emph{The critical sum.}
The conjugate exponents~$2/\xi$ and~$1/p$ give
\begin{align}
 \sum_{r\in\mathcal S}\ell(r/h)^{-\eta}\bar D_r^\xi
 &\le \left(\sum_r\bar D_r^2\right)^{\xi/2}
       \left(\sum_r\ell(r/h)^{-\eta/p}\right)^p
 \le C V(n),\label{eq:critical-sum}\\[-2pt]
 V(n)&=
 \begin{cases}
 B_\eta(n),&\eta\le p,\\
 \ell(M)^{p-\eta},&\eta>p .
 \end{cases}\notag
\end{align}
Indeed~$\ell(r/h)=\ell(M)+j\log2$ and~$r\le1$. Integral comparison gives both the stated bound and the three orders in~\eqref{eq:zero-upper}. Above the critical power we used the tail of the convergent series.

\emph{The remaining steps.}
For this proof only, put
\begin{equation*}
 A(n)=\sqrt n\sup_{\phi\ {\rm bounded},\,\Lip(\phi)\le1} d_n(\phi)\,.
\end{equation*}
Centering at zero and using the second moment bounds gives~$A(n)\le2\sqrt{\beta n}$. Condition at step~$n-M$ and take~$T=Mh$ in~\eqref{eq:restart}. At every state~$x$ the excess of the conditional continuation over~$P_T\phi(x)$ is at most
\begin{equation*}
 Q_h^M\phi(x)-P_T\phi(x)=\sqrt T\,d_M(\phi_{T,x})
                    \le\sqrt h\, A(M)\,.
\end{equation*}
The supremum norm may grow under this rescaling, which explains the choice of test class in~$A(n)$. Adding the optimization error~$nh^2=h$ to~\eqref{eq:prefix-zero} and using~\eqref{eq:critical-sum} yields
\begin{equation}\label{eq:recursion}
 A(n)\le A(M)+C\big(n^{-1/2}+M^{-\gamma/4}+u_M V(n)\big).
\end{equation}
In particular the coefficient of~$A(M)$ is one.

For~$\eta\le p$ we have~$B_\eta(M)/B_\eta(n)\to0$, including at equality. Choose the initial range large enough that the ratio is at most~$1/2$ beyond it. Induction in~\eqref{eq:recursion}, with~$u_M\le M_\eta$, gives~$A(n)\le C B_\eta(n)$. If~$u_M\to0$, divide the same inequality by~$B_\eta(n)$ and apply this bound at~$M$ to get the little-oh assertion.

For~$\eta>p$ choose the initial range so that~$\ell(M)\le(3/4)\ell(n)$ and~$M<n$ beyond it. The added cost in~\eqref{eq:recursion} is at most~$C\ell(M)^{p-\eta}$. Iterate~$n_{i+1}=\lceil\ell(n_i)^{P_*}\rceil$ until the first index in the initial range. In reverse order the bounds on the costs decrease at least geometrically, with ratio~$(3/4)^{\eta-p}$. This gives~$A(n)\le C$.
\end{proof}

\section{A family of symmetric laws and periodic tests}\label{sec:sym}

We offer a symmetric pair of remote atoms at \emph{both} variance endpoints. Compare Zhang~\cite[(4.1)]{zhang2026}, where the choice of jump size is at the lower endpoint.

\subsection{One fixed family}\label{sec:actions}

For~$s\in\{\alpha,\beta\}$ and~$R\ge R_0=\max\{2,2/\alpha\}$ define
\begin{equation}\label{eq:actions}
 p_R=\frac{1}{R^3(\log(2+R))^\eta},\qquad
 a_{s,R}=\sqrt{\frac{s-p_RR^2}{1-p_R}},\qquad
 \mu_{s,R}=(1-p_R)\rho_{a_{s,R}}+p_R\rho_R .
\end{equation}
Use the fixed family
\begin{equation}\label{eq:fixed-family}
 \Theta_\eta^{\mathrm{sym}}=\{\rho_{\sqrt\alpha},\rho_{\sqrt\beta}\}\cup
        \{\mu_{s,R}:s\in\{\alpha,\beta\},\ R_0\le R<\infty\}.
\end{equation}
Since~$p_R R^2\le\alpha/2$, the radii~$a_{s,R}$ are positive and uniformly bounded. The laws have variance~$s$ and converge weakly to~$\rho_{\sqrt s}$ as~$R\to\infty$. Continuity at finite radii gives weak compactness. The distant pair of atoms contributes one to the integral in~\eqref{eq:logm}, proving that bound. The union of the supports is unbounded. In particular the weighted third powers fail to be uniformly integrable. For~$\eta>0$ the unweighted third absolute powers are uniformly integrable. For instance, at~$\alpha=1$, $\beta=100$ and~$\eta=1/16$, Section~\ref{sec:ratio} gives~$\nu>8$, hence~$p>5/8$. Thus~\eqref{eq:zero-lower} implies~$e_n^+/r_n\to\infty$ despite uniform integrability.

There is always an excess of order at least~$\sqrt h$ in this example. For large~$n$ put~$b=\sqrt{\alpha h}$ and take~$\phi(x)=-\dist(x,b\Z)$. Its discrete value is zero by using~$\rho_{\sqrt\alpha}$ at every step. With~$d=cb$ use a piecewise linear majorant of the indicator of the~$d$-neighborhood of~$b\Z$ supported in the~$2d$-neighborhood. By~\eqref{eq:lattice}, for~$c>0$ small the probability of the smaller neighborhood is at most~$1/2$ under every continuous control at time one. Thus~$P_1\phi(0)\le-d/2$. This proves~\eqref{eq:zero-lower} for~$\eta>p$.

\subsection{Distributing the weight over scales}\label{sec:weights}

Suppose henceforth that~$0\le\eta\le p$. Fix~$P>P_*+6$, where~$P_*$ is from~\eqref{eq:cut}. For a sufficiently large integer~$K$ fixed independently of~$n$, write
\begin{equation}\label{eq:depth}
 J=\left\lfloor\frac{\log(\sqrt n/L_n^P)}{\log K}\right\rfloor,\quad
 b_j=K^{-j},\quad d_j^*=1+\log(b_j/\sqrt h),\quad
 w_j^*=(d_j^*)^{-\eta}\quad(1\le j\le J).
\end{equation}
The stars distinguish the deterministic weights from the derivatives along a policy. In both lower bounds the gain on level~$j$ will be proportional to~$w_j^*\pi_j^{1-p}$, where~$\pi_j$ is the fraction assigned to this level. Equality in H\"older's inequality suggests taking
\begin{equation}\label{eq:allocate}
 v_j^*=(w_j^*)^{1/p},\qquad H=\sum_{j=1}^J v_j^*,\qquad
 \pi_j=v_j^*/H,\qquad
 \sum_{j=1}^J w_j^*\pi_j^{1-p}=H^p .
\end{equation}
The exact lower cutoff matters. We have~$\sqrt h\,L_n^P\le b_J<K\sqrt h\,L_n^P$ and
\begin{equation*}
 d_j^*=d_J^*+(J-j)\log K,\qquad d_J^*=P\log L_n+O_K(1).
\end{equation*}
Thus~$H\to\infty$ and~$H^p\asymp B_\eta(n)$ by integral comparison. In particular at~$\eta=p$ the sum is of order~$\log(L_n/\log L_n)\sim\log L_n$. Ending the construction at a fixed power~$b_J\asymp n^{-c}$ with~$0<c<1/2$ would leave this sum bounded. For all sufficiently large~$n$,
\begin{equation}\label{eq:weights}
 \sum_j\pi_j=1,\qquad \min_j\pi_j\ge c_K L_n^{-2},
 \qquad 1\le\pi_{j+1}/\pi_j\le2\quad(j<J).
\end{equation}
Indeed~$\eta/p\le1$, $d_1^*\le L_n$, $H\le J$ and~$d_J^*\to\infty$. For any fixed~$0<c<C$ and~$c b_j/\sqrt h\le R\le C b_j/\sqrt h$, we have~$R\ge R_0$ for large~$n$ and
\begin{equation}\label{eq:radius-weight}
 \log(2+R)\asymp d_j^*,\qquad p_R\asymp h^{3/2} b_j^{-3} w_j^*
\end{equation}
uniformly over the levels. At a selected step use~$\mu_{s,R}$ with a matching variance. Otherwise use a bounded matching pair, and take~$\rho_{\sqrt\alpha}$ on the last step. In Lemma~\ref{lem:exception} retain only the distant pair~$\zeta_k=p_R\rho_R$ at the selected steps. The remaining kernels are symmetric with support in a common bounded interval, so the total error in this reduction is~$O(\sqrt h)$.

\subsection{Oscillations of unequal size}\label{sec:layers}

We give a construction that will also be used for the finite families and the shortfall. Its inputs are a periodic function~$\psi$ of period~$L$ with~$\psi(0)=\psi'(0)=0$ and a bound on~$\|\psi\|_\infty+\|\psi'\|_\infty+\Lip(\psi')$. Put~$U(s,y)=P_s\psi(y)$. Allow~$S_0$ to be any deterministic real number. Both types of policy in Lemma~\ref{lem:energy} satisfy, at every history,
\begin{equation}\label{eq:optimal}
 |E_i\phi(S_n)-u(t_i,S_i)|\le D_n,\qquad
 h\sum_{k=i}^{n-2} E_i(w_k-s_kq_k/2)\le C D_n .
\end{equation}
For a matching policy use~\eqref{eq:matched} and zero loss. For the other policy use~\eqref{eq:future}, a matching comparison from the same state and the total optimization error~$nh^2=h$. The second bound follows by summing~\eqref{eq:rough}.

If~$\phi$ has a Lipschitz derivative, put~$M_k=E_k\phi'(S_n)$. At a fixed history continue with the same rules on future increments after a shift~$r$ of the state, ignoring the shift in the decision rules. By~\eqref{eq:future} and~\eqref{eq:optimal} the function
\begin{equation*}
 u(t_k,S_k+r)+D_n-E_k\phi(S_n+r)
\end{equation*}
is nonnegative for every real~$r$, with value at most~$2D_n$ at zero. Its derivative has Lipschitz seminorm at most~$C/\sqrt{t_k}+\Lip(\phi')$ for~$k<n$. The same conditional kernel works for every shift. A nonnegative differentiable function~$F$ on the line satisfies~$|F'(0)|^2\le 2\Lip(F') F(0)$ as in Lemma~\ref{lem:energy}. It follows that
\begin{equation}\label{eq:track}
 |v(t_k,S_k)-M_k|^2\le C D_n(t_k^{-1/2}+\Lip(\phi')) .
\end{equation}

For this construction take an integer~$K\ge4$, $b_j=K^{-j}$ and~$\lambda_j=1/b_j$. The depth~$J$ may depend on~$n$. Given positive amplitudes~$a_j$, put~$\chi_0(v)=\min\{1,(2-4|v|)^+\}$ and~$\varphi_0=0$. On each cell~$[x_c,x_c+Lb_j)$ with~$x_c\in Lb_j\Z$, set
\begin{equation}\label{eq:layer}
 \varphi_j(x)=\varphi_{j-1}(x)
       +a_j b_j\chi_0(\varphi_{j-1}'(x_c))\,\psi(x/b_j),\qquad \phi=\varphi_J\,.
\end{equation}
At a reference position~$x$ let~$p_x=\varphi_{j-1}'(x)$, $A_x=\chi_0(p_x)$ and~$\vartheta_x=\lambda_jx\bmod L\in[0,L)$. Measure the departure from the previous tangent in units of~$a_jb_j$ by
\begin{equation}\label{eq:scaled}
 U_{j,x}(s,y)=\frac{u(b_j^2s,x+b_jy)-\varphi_{j-1}(x)-b_jp_x y}{a_j b_j}\,.
\end{equation}

\begin{lemma}[Local shape and survival of the oscillations]\label{lem:layers}
Fix~$T\ge4$. Suppose that
\begin{equation}\label{eq:amp-cond}
 \sum_{j=1}^J a_j^2\le\delta^2,\qquad
 1\le a_{j+1}/a_j\le2\ (j<J),\qquad
 D_n/b_J=o\big(\min_j a_j^2\big)
\end{equation}
as~$n\to\infty$ at each fixed~$K$. For sufficiently small~$\delta>0$ and sufficiently large~$K$, $\phi\in\mathcal F$ and
\begin{equation}\label{eq:scaled-close}
 |U_{j,x}(s,y)-A_x U(s,y+\vartheta_x)|
       \le C K^{-1}(1+y^2+s)\qquad(s\ge0).
\end{equation}
The differences of the derivatives~$\partial_y,\partial_{yy},\partial_s,\partial_y\partial_s$ tend to zero as~$K\to\infty$ on each compact subset of~$(0,\infty)\times\R$, uniformly over the positions, levels and depths. Set~$i_j=n-\lfloor T b_j^2/h\rfloor$. Under either policy of Lemma~\ref{lem:energy} and for any starting point, for all sufficiently large~$n$,
\begin{equation}\label{eq:amplitude}
 \Pr\{|\varphi_{j-1}'(S_{i_j})|\le1/4\}\ge1/2\qquad (1\le j\le J).
\end{equation}
The choices of~$\delta,K$ for~\eqref{eq:amplitude} depend only on~$\alpha,\beta,T,L$ and the stated bounds on~$\psi$.
\end{lemma}

\begin{proof}
The added function and its derivative vanish at cell boundaries. Summing geometric series with~$K\ge4$ and~$1\le a_{j+1}/a_j\le2$ gives
\begin{align}
 \Lip(\varphi_j')&\le C a_j/b_j,\qquad
 \|\varphi_j'-\varphi_{j-1}'\|_\infty\le C a_j
                                      &&(1\le j\le J),\label{eq:testbounds}\\
 \|\phi-\varphi_j\|_\infty&\le C a_{j+1} b_{j+1}
                                      &&(0\le j<J).\notag
\end{align}
On a cell with nonzero addition the old slope starts below~$1/2$ in magnitude and varies by at most~$Ca_j/K$. On any other cell the previous bound persists. Choosing~$\delta$ small gives~$\Lip(\phi)\le1$, and the last estimate with~$j=0$ bounds its supremum norm by one.

Subtract the old tangent at~$x$ in~\eqref{eq:scaled}. The error it leaves at time zero is at most~$Cy^2/K$ in scaled units by~\eqref{eq:testbounds}. The coefficient of~$\psi$ in the cell containing~$x+b_j y$ differs from~$A_x$ by at most~$C a_j(|y|+L)/K$, and all finer levels together cost at most~$C/K$. This proves~\eqref{eq:scaled-close} at time zero. Use Brownian scaling, centering of the affine term, nonnegative homogeneity and the variance bound to obtain the estimate at time~$s$.

The following local estimates will be used for each frequency. For any bounded Lipschitz initial test, on a cylinder with time comparable to~$t$ and spatial radius comparable to~$\sqrt t$ about~$x$, an affine subtraction~$\mathfrak l(y)$ gives
\begin{equation}\label{eq:derivlocal}
 \sqrt t\,|v(t,x)-(\mathfrak l)'|+t|q(t,x)|+t^{3/2}|z(t,x)|
 \le C\sup_{\substack{t/2<s<2t\\|y-x|<2\sqrt t}} |u(s,y)-\mathfrak l(y)|.
\end{equation}
The corresponding rescaled derivatives are locally equicontinuous under a uniform bound on the right. Appendix~\ref{app:local} gives a proof. To see uniformity of derivative convergence, take a sequence with~$K\to\infty$ and extract convergent phases and coefficients from~\eqref{eq:scaled-close}. The normalized functions are locally bounded, with derivatives equicontinuous on smaller cylinders by~\eqref{eq:derivlocal}. Integration against smooth compactly supported functions identifies every subsequential derivative limit with the derivative of the limiting profile. This proves the assertion by contradiction.

For fixed~$T$, take~$K$ large enough that~$T b_1^2<1$. The times~$t_{i_j}\asymp T b_j^2$ decrease strictly for large~$n$ since~$h/b_J^2=o(1)$ by~\eqref{eq:amp-cond}. Using the derivative bound at the reference position in~\eqref{eq:scaled}, we get~$|v(t_{i_j},x)-\varphi_{j-1}'(x)|\le C_T a_j$. In~\eqref{eq:track} the right side is bounded by~$C D_n/b_J=o(\min_j a_j^2)$. Thus
\begin{equation}\label{eq:entry}
 |M_{i_j}-\varphi_{j-1}'(S_{i_j})|\le C_T a_j\,.
\end{equation}
In particular~$|M_{i_1}|\le C_T a_1$. For~$j\ge2$, the displacement from~$i_{j-1}$ to~$i_j$ has~$L^2$ norm at most~$\sqrt{\beta T}\,b_{j-1}$. Multiply by~$\Lip(\varphi_{j-1}')$ and use~\eqref{eq:testbounds} for the change of slope between successive levels. By~\eqref{eq:entry},
\begin{equation*}
 \|M_{i_j}-M_{i_{j-1}}\|_2\le C_T a_j,\qquad
 E M_{i_j}^2\le C_T\sum_{i\le j}a_i^2\le C_T\delta^2\,,
\end{equation*}
where the second inequality uses martingale orthogonality. Choose~$\delta$ small in terms of these fixed constants. Chebyshev's inequality and~\eqref{eq:entry} prove~\eqref{eq:amplitude}.
\end{proof}

\subsection{A jump by one period}\label{sec:periodicjump}

Let~$A=\alpha/2$, $B=\beta/2$, $l=\pi\sqrt B$ and~$L=\pi(\sqrt B+\sqrt A)$. On the circle~$\mathbb T=\R/L\Z$ define a piecewise constant function~$a_0$ and a continuous angular coordinate modulo~$2\pi$ by
\begin{equation*}
 (a_0(x),\vartheta(x))=
 \begin{cases}
 (B,x/\sqrt B),&0<x<l,\\
 (A,\pi+(x-l)/\sqrt A),&l<x<L .
 \end{cases}
\end{equation*}
The values of~$a_0$ at the two joining points~$0,l$ may be chosen arbitrarily in~$[A,B]$. Take the continuous periodic extension of
\begin{equation}\label{eq:periodic}
 f_0(x)=-\sqrt{a_0(x)}\sin\vartheta(x)\,.
\end{equation}
Then~$f_0$ is~$C^2$, $f_0'=-\cos\vartheta$ and~$G(f_0'')=-f_0$. Its curvature is positive on the first arc and negative on the second. Up to translation and scaling, $f_0$ is Song's periodic eigenfunction~\cite[Proposition~2.1]{song2014}. Translate a stationary point~$x_0$ to zero and put
\begin{equation*}
 \psi(y)=f_0(y+x_0)-f_0(x_0),\qquad
 U(s,y)=e^{-s}f_0(y+x_0)-f_0(x_0).
\end{equation*}
Then~$U=P_s\psi$. On each of the four open quadrants in the angular coordinate we may choose a closed subinterval~$I\subset(0,L)$ of positive length on which the signs of~$U_{yy}$ and~$U_{sy}$ are prescribed, with both magnitudes bounded below on~$1\le s\le2$. Indeed their signs are those of~$\sin\vartheta(y+x_0)$ and~$\cos\vartheta(y+x_0)$.

\begin{lemma}[Visits with prescribed signs]\label{lem:visits}
Use this~$\psi$ and the hypotheses of Lemma~\ref{lem:layers} with~$T=4$. For~$K$ sufficiently large, the sets
\begin{equation}\label{eq:period-windows}
 \mathcal J_j=\{0\le k\le n-2:1\le t_{k+1}/b_j^2\le2\}
\end{equation}
are disjoint with~$\#\mathcal J_j\asymp b_j^2/h$. For every choice of signs~$\sigma_q,\sigma_z\in\{-1,1\}$ and~$k\in\mathcal J_j$, under either policy of Lemma~\ref{lem:energy} there is an~$\mathcal F_k$-measurable event of probability at least~$c>0$ on which, writing~$t=t_{k+1}$,
\begin{align}
 \sigma_q q_k&\ge c\,a_j/b_j,\qquad
 \sigma_z z_k\ge c\,a_j/b_j^2,\label{eq:quadrants}\\
 |u(t,S_k+Lb_j)+u(t,S_k-Lb_j)-2u(t,S_k)|&\le C a_j b_j/K\,.\label{eq:phase}
\end{align}
The constants~$c,C$ can be chosen in terms of~$\alpha,\beta$ only, for all sufficiently large~$n$ at fixed~$K,\delta$.
\end{lemma}

\begin{proof}
The window assertions follow from~$h/b_J^2=o(1)$. Choose the indicated interval~$I$ for the desired signs. Condition at~$i_j$ and set~$x=S_{i_j}$, $y=(S_k-x)/b_j$. On the event
\begin{equation*}
 |p_x|\le1/4,\qquad y+\vartheta_x\in I
\end{equation*}
we have~$A_x=1$ and~$|y|\le L$. The first condition has probability at least~$1/2$ by~\eqref{eq:amplitude}. For the second use a nonnegative Lipschitz tent of height one supported inside~$I-\vartheta_x$. The scaled duration~$(k-i_j)h/b_j^2$ lies in~$[1,3]$ for large~$n$. By~\eqref{eq:subgaussian} and scaling, every continuous control gives the tent expectation at least a fixed positive constant, uniformly in the phase. Apply~\eqref{eq:future} to its negative in physical coordinates. The error is at most~$C D_n/b_j=o(1)$. The translated intervals in those coordinates are~$Lb_j\lfloor x/(Lb_j)\rfloor+b_j I$, a countable family.

On this event, derivative convergence in Lemma~\ref{lem:layers} gives~\eqref{eq:quadrants}, since the physical derivatives are~$(a_j/b_j)\partial_{yy} U_{j,x}$ and~$(a_j/b_j^2)\partial_y\partial_s U_{j,x}$. Periodicity and~\eqref{eq:scaled-close} at~$y,y+L,y-L$ give~\eqref{eq:phase} after cancellation of the affine part.
\end{proof}

\begin{proof}[Proof of~\eqref{eq:zero-lower} for~$1<\nu\le6$ and~$\eta\le p$]
Here~$p=1/2$. Use~\eqref{eq:depth}--\eqref{eq:weights} and~$a_j=\delta\sqrt{\pi_j}$. The last condition in~\eqref{eq:amp-cond} holds since
\begin{equation*}
 D_n/b_J\le C L_n^{1-P}=o\big(\min_j a_j^2\big).
\end{equation*}
Fix~$\delta$ small and then~$K$ sufficiently large. For each~$k\in\mathcal J_j$ choose the event in Lemma~\ref{lem:visits} with negative curvature and either fixed sign of~$z_k$. It is defined by the current and earlier positions. On it choose~$\mu_{\alpha,R}$ with~$R=Lb_j/\sqrt h$. Elsewhere follow the bounded matching rule of Section~\ref{sec:weights}. Because~$q_k<0$ on the event, the policy is matching throughout and the probability bound applies to it.

At such a step, the two distant atoms return to the same phase. Equations~\eqref{eq:quadrants}--\eqref{eq:phase} give
\begin{align*}
 \int\mathcal R_k(\sqrt h\,y)\,\rho_R(dy)
 &=\tfrac12\big[u(t,S_k+Lb_j)+u(t,S_k-Lb_j)-2u(t,S_k)-L^2b_j^2q_k\big]\\
 &\ge c a_j b_j
\end{align*}
after increasing~$K$ at the outset. The positive term comes from subtracting the negative quadratic contribution. Multiplication by~$p_R$ and~\eqref{eq:radius-weight} give an expected gain at least~$c h^{3/2}b_j^{-2}w_j^*a_j$ per step, including the probability of the event. Applying Lemma~\ref{lem:exception} and summing over the disjoint windows gives
\begin{equation*}
 d_n(\phi)\ge c\sqrt h\sum_j w_j^* a_j-C\sqrt h
       =c\delta\sqrt h\,H^{1/2}-C\sqrt h\,.
\end{equation*}
Now use~$H^{1/2}\asymp B_\eta(n)\to\infty$.
\end{proof}

\section{Simultaneous avoidance at many scales}\label{sec:barriers}

For~$\nu>6$ and~$\eta\le p$, the test in~\eqref{eq:zero-lower} has small positive peaks surrounded by negative values. We compare its continuous value with the value after rewarding a terminal visit. For the lower bound on the original value we need one control for all scales, as in Zhang~\cite[Section~5.2]{zhang2026}. We construct a supersolution for the lower equation with the negative test, allowing the ratio of peak radius to spacing to vary by level.

Consider peaks of radius~$r$ with centers on a grid of spacing~$b$. For~$r^2\le T\le b^2$ units of time remaining and a starting point within~$b$ of such a center, the difference of the two continuous values will be at most~$C r(r/\sqrt T)^\nu$. At a grid time with this remaining duration, a policy matching for the original test earns an extra~$\tau_0 r$ if its terminal position is within~$11r$ of any center at this level. By~\eqref{eq:future}--\eqref{eq:matched} the probability of this event is at most~$C((r/\sqrt T)^\nu+D_n/r)$. Section~\ref{sec:excess} treats paths that approach a center late.

\subsection{One peak}

\begin{lemma}\label{lem:reward}
There are Lipschitz functions~$f,\chi$ with values in~$[-1,1]$ and a constant~$\tau_0>0$ such that
\begin{equation*}
 \begin{gathered}
 \Lip(f)\le1,\qquad f(0)>0,\qquad f=0\quad\text{on }|x|\ge1,\\
 0\le\chi\le1,\qquad \chi=1\quad\text{on }|x|\le11,\qquad
 \chi=0\quad\text{on }|x|\ge12,
 \end{gathered}
\end{equation*}
and
\begin{equation}\label{eq:single}
 P_t(f+\tau_0\chi)(x)\le C t^{-\nu/2}\exp(-c x^2/t)
       \qquad (t\ge1,\ x\in\R).
\end{equation}
\end{lemma}

\begin{proof}
Choose piecewise linear~$0\le A,B\le1$ with~$A(0)=1$, $A$ supported on~$[-1/4,1/4]$, and~$B$ supported on~$\{1/3\le|x|\le1\}$, equal to one near~$\pm1/2$. Take~$f=c_1(\epsilon A-B)$. We can choose~$\epsilon,c_1>0$ so that
\begin{equation*}
 P_1 f\le0\quad\text{on }\R,\qquad P_1 f\le-c_0<0\quad\text{on }[-1,1].
\end{equation*}
Indeed from~$[-1,1]$ every control has a uniformly positive probability of finishing where~$B=1$ at time one by~\eqref{eq:subgaussian}. From~$\pm1/2$ the same holds at all times in~$[0,1]$, by keeping a time-changed Brownian path inside the corresponding neighborhood up to Brownian time~$\beta$. Choose~$\epsilon$ smaller than half both lower bounds, then choose~$c_1$ for the norm bounds. On the half-lines~$|x|\ge1/2$ the initial and boundary values are nonpositive up to time one, so comparison with zero applies.

Let~$\chi$ be linear on the two transition intervals. By the semigroup property and~\eqref{eq:subgaussian},
\begin{equation*}
 P_2 f(x)\le-c e^{-C x^2},\qquad P_2\chi(x)\le C' e^{-c' x^2}.
\end{equation*}
To add a small multiple of~$\chi$ while retaining fast decay, choose~$q_0>\nu/2$ and consider
\begin{equation*}
 V(t,x)=t^{-q_0}\big(e^{-\zeta y^2}-A_1\Psi(y)\big),
        \qquad y=x/\sqrt t .
\end{equation*}
For~$0<\zeta<1/(2\beta)$ the Gaussian term alone, acted on by~$\partial_t-(a/2)\partial_{xx}$, gives
\begin{equation*}
 t^{-q_0-1} e^{-\zeta y^2}
   \big(-q_0+a\zeta+\zeta(1-2a\zeta)y^2\big).
\end{equation*}
This is nonnegative off a fixed compact interval in~$y$, uniformly over~$\alpha\le a\le\beta$. Write the negative term as~$-A_1t^{\nu/2-q_0}\Pi(t,x)$. By~\eqref{eq:kernel} its time derivative minus~$G$ of its curvature is
\begin{equation*}
 A_1(q_0-\nu/2)t^{-q_0-1}\Psi(y).
\end{equation*}
Thus by subadditivity of~$G$, $V_t\ge G(V_{xx})$ for~$A_1$ large.

First choose~$0<t_0<1$ sufficiently small that~$\Psi(x/\sqrt{t_0})\le C''e^{-C x^2}$ with the exponent from the bound on~$P_2 f$. Then choose~$\zeta$ so small that~$\zeta/t_0<c'$, and fix~$A_1$ as above. For a sufficiently small~$c_2>0$ the negative term of~$c_2V(t_0,\cdot)$ dominates~$P_2 f$ from above. Next take~$\tau_0>0$ so small that the positive term dominates~$\tau_0P_2\chi$. Comparison gives
\begin{equation*}
 P_{t+2}(f+\tau_0\chi)(x)\le c_2V(t+t_0,x)\qquad(t\ge0).
\end{equation*}
This implies~\eqref{eq:single} for~$t\ge2$. For~$1\le t\le2$ use compact support and~\eqref{eq:subgaussian}.
\end{proof}

\subsection{Separated sets of centers}\label{sec:centers}

Choose a separation constant~$D$ as specified below, then an integer~$K$ sufficiently large and finally~$0<\delta_0<1/100$ sufficiently small. Use the scales and weights from~\eqref{eq:depth}--\eqref{eq:weights}. Define
\begin{equation}\label{eq:scales}
 \delta_j=\delta_0\pi_j^{1/\nu},\qquad r_j=b_j\delta_j
       \quad(1\le j\le J),\qquad
 \sum_{j=1}^J \delta_j^\nu=\delta_0^\nu\,.
\end{equation}
A level with a larger weight receives a larger relative radius. By~\eqref{eq:weights}, $\delta_j$ is nondecreasing and
\begin{equation}\label{eq:radius-ratios}
 \frac{r_{j+1}}{r_j}\le\frac{2^{1/\nu}}K,\qquad
 \frac{r_{j+1}^{\nu+1}b_{j+1}^{-\nu}}{r_j^{\nu+1}b_j^{-\nu}}
 \le\frac{2^{1+1/\nu}}K,\qquad
 \frac{r_l}{r_j}\le K^{j-l}\quad(l<j).
\end{equation}
Take~$K$ large enough that both successive ratios are at most~$1/2$.

Start with~$C_1=b_1\Z$ and for~$2\le j\le J$ define
\begin{equation}\label{eq:centers}
 C_j=\{c\in b_j\Z:\dist(c,C_l)\ge 8r_l+D(j-l)b_j\ \text{for all }l<j\}.
\end{equation}
Take the functions from Lemma~\ref{lem:reward} and put
\begin{equation}\label{eq:tests}
 F_j(x)=r_j\sum_{c\in C_j}f\left(\frac{x-c}{r_j}\right),\quad
 H_j(x)=\sum_{c\in C_j}\chi\left(\frac{x-c}{r_j}\right),\quad
 \phi=\sum_{j=1}^J F_j .
\end{equation}
The intervals~$[c-r_j,c+r_j]$ are disjoint within and across levels. The summands vanish at the endpoints and have Lipschitz seminorm at most one, so~$\Lip(\phi)\le1$ also across different intervals. Moreover~$\|\phi\|_\infty\le r_1$ and~$\|\sum_{l>j} F_l\|_\infty\le2r_j/K$ by disjointness and~\eqref{eq:radius-ratios}. We have~$0\le H_j\le1$ and~$\Lip(r_j H_j)\le1$. All functions are periodic with period~$b_1$, by~\eqref{eq:centers} and the integrality of~$K$.

\begin{lemma}\label{lem:twovalues}
For all~$j$, $r_j^2\le T\le b_j^2$ and~$\dist(x,C_j)\le b_j$,
\begin{equation}\label{eq:twovalues}
 -C_K r_j^{\nu+1}T^{-\nu/2}
 \le P_T\phi(x)\le P_T(\phi+\tau_0 r_j H_j)(x)
 \le C_K r_j^{\nu+1}T^{-\nu/2}.
\end{equation}
The constants may depend on~$\alpha,\beta,D,K$ but are independent of~$n,J,j,\delta_0$.
\end{lemma}

\begin{proof}
Write~$d_l(x)=\dist(x,C_l)$. We detail the estimates for the lower bound, where the different peaks interact.

\emph{A majorant for one level.}
At a center of radius~$r$ use the following function of time and displacement~$y$. Take a smooth~$0\le g\le1$ equal to one on~$[-1,1]$ and zero off~$[-2,2]$. Let~$N_0$ be a standard normal variable and put
\begin{equation}\label{eq:majorant}
 U_r(t,y)=
 \begin{cases}
 r E g((y+\sqrt{\alpha t}\,N_0)/r),&0\le t<r^2,\\
 C_0 r^{\nu+1}\Pi(t+(A-1)r^2,y),&t\ge r^2.
 \end{cases}
\end{equation}
By the Gaussian estimates choose~$A\ge1$ large and then~$C_0$ large so that the change at~$r^2$ is upwards. These choices are independent of~$r$. Before the change the heat equation holds with variance~$\alpha$. After it the lower equation holds, with minimizing variance~$\alpha$ except possibly on~$|y|\le a_*\sqrt{At}$. On each open time range,
\begin{equation}\label{eq:decay}
 |U_r|+t\big(|\partial_t U_r|+|\partial_{yy}U_r|\big)
 \le C r^{\nu+1}t^{-\nu/2} e^{-c y^2/t}
 \qquad\text{if }t\ge r^2\ \text{or } |y|\ge 4r.
\end{equation}
For~$t\ge r^2$ this follows from~\eqref{eq:gaussian}. For earlier times use the support of~$g,g''$ and the Gaussian tail, differentiating~$g$ twice in space.

For~$t<b_l^2$ let~$V_l(t,x)=\sum_{c\in C_l} U_{r_l}(t,x-c)$. For~$t\ge b_l^2$ replace it by a constant~$C_1' r_l^{\nu+1}b_l^{-\nu}$, large enough to dominate the left limit. This is possible by~\eqref{eq:decay} and the spacing~$b_l$. In these Gaussian sums, when~$t\le b_l^2$,
\begin{equation}\label{eq:latsum}
 \sum_{c\in C_l} e^{-c'|x-c|^2/t}\le C e^{-c'd_l(x)^2/(2t)} .
\end{equation}
This follows by saving half the exponent for the nearest distance and summing the rest over the lattice. The same estimate applies to any subset of the centers.

\emph{Interaction of levels.}
Fix~$D\ge 4(a_*\sqrt A+\sqrt\beta+4)$. Away from the finitely many transition times we claim that~$V=\sum_l V_l$ satisfies
\begin{equation}\label{eq:defect}
 V_t-\underline G(V_{xx})\ge -E(t),\qquad
 E(t)=C_K\sum_{m:\,t<b_m^2}
        r_m^{\nu+1}t^{-1-\nu/2}e^{-c b_m^2/t}.
\end{equation}
To prove this it suffices at each point to find a single variance~$a$ for which~$V_t-(a/2)V_{xx}\ge-E(t)$. Call a level active if~$r_l^2<t<b_l^2$ and a center at that level has negative second derivative in~\eqref{eq:majorant}. If there is none, take~$a=\alpha$. Otherwise take~$a=\beta$, choose an active level~$m$ and a nearest center~$c_m$ there. It has~$|x-c_m|\le a_*\sqrt{At}$ and the desired equation holds for its own term. For all other centers of that level the distances are at least~$b_m/2$, so the errors are covered by the term of~\eqref{eq:defect} at~$m$.

For each coarser level~$l<m$, separation gives
\begin{equation*}
 d_l(x)\ge8r_l+\tfrac12 D(m-l)b_m .
\end{equation*}
Use~$r_l/r_m\le K^{m-l}$ in~\eqref{eq:decay}--\eqref{eq:latsum}. The sum of their absolute errors is bounded by
\begin{equation*}
 C r_m^{\nu+1} t^{-1-\nu/2}
 \sum_{i\ge1} K^{(\nu+1)i}\exp(-c D^2 i^2 b_m^2/t)
 \le C_K r_m^{\nu+1}t^{-1-\nu/2}e^{-c' b_m^2/t},
\end{equation*}
since~$t<b_m^2$. For each finer level~$l>m$ still satisfying~$t<b_l^2$, separation gives~$d_l(x)\ge D(l-m)b_l-a_*\sqrt{At}\ge D b_l/2$. Its own term in~\eqref{eq:defect} suffices. Levels already replaced by constants have zero derivatives. This proves the claim.

At time zero~$V(0,\cdot)\ge-\phi$. Comparison with~$V+\int_0^t E(s)\,ds$ for the lower equation gives
\begin{equation*}
 -P_T\phi(x)\le V(T,x)+\int_0^T E(s)\,ds .
\end{equation*}
Only upward changes occur at the transition times. All differentiated series converge locally uniformly on the intervening open time ranges by Gaussian decay. For~$T\le b_j^2$, both the integral and the evaluation of~$V$ below use the geometric bounds
\begin{equation*}
 \sum_{m\ge j}\left(r_m^{\nu+1}T^{-\nu/2}
                   +r_m^{\nu+1}b_m^{-\nu}\right)
       \le C r_j^{\nu+1}T^{-\nu/2}
\end{equation*}
from~\eqref{eq:radius-ratios}. The terms with~$m\ge j$ in the integral are bounded by the second sum times~$C_K$, by the substitution~$v=b_m^2/t$. For~$m<j$ use
\begin{equation*}
 \int_0^T t^{-1-\nu/2}e^{-c b_m^2/t}\,dt
 \le C b_m^{-\nu}e^{-c' b_m^2/T}
\end{equation*}
by substitution. The extra factor~$\exp(-c' K^{2(j-m)})$ makes this sum satisfy the same bound.

\emph{Evaluation near the chosen center.}
For~$l<j$ we have
\begin{equation}\label{eq:old}
 d_l(x)\ge8r_l+(D(j-l)-1)b_j
       \qquad\text{when } d_j(x)\le b_j.
\end{equation}
Thus~\eqref{eq:decay}--\eqref{eq:latsum} bound the sum over~$l<j$ in~$V(T,x)$ by
\begin{equation*}
 C r_j^{\nu+1} T^{-\nu/2}
       \sum_{i\ge1}K^{(\nu+1)i}e^{-c(Di-1)^2 b_j^2/T}
 \le C_K r_j^{\nu+1}T^{-\nu/2}.
\end{equation*}
For~$l\ge j$, $T\ge r_l^2$. Before the constant replacement the summands are bounded by~$C r_l^{\nu+1}T^{-\nu/2}$ per level, and afterwards by~$C r_l\delta_l^\nu$. Both geometric sums have the required bound. This proves the lower estimate.

For the upper estimate apply subadditivity by levels, adding the reward only at~$j$. For~$T\ge r_l^2$, Lemma~\ref{lem:reward} after scaling and summation gives an upper bound
\begin{equation*}
 C r_l^{\nu+1}T^{-\nu/2} e^{-c d_l(x)^2/T}\quad(T\le b_l^2),
 \qquad C r_l\delta_l^\nu\quad(T>b_l^2).
\end{equation*}
For the later times use contraction from~$b_l^2$. Summation before optimization is legitimate because the absolute sum at each level is bounded by disjoint support. If~$T<r_l^2$ then~$l<j$ and~\eqref{eq:old} holds. No reward is present there. The same first estimate follows from the tail bound in~\eqref{eq:subgaussian} and~\eqref{eq:latsum}. The sums are now bounded exactly as for~$V(T,x)$.
\end{proof}

\section{A jump to a narrow peak}\label{sec:excess}

For~$\nu>6$ and~$0\le\eta\le p$, set~$\phi_n$ equal to~\eqref{eq:tests} and~$u=P_t\phi_n$. We show that a nearby center is usually available despite the exclusions in~\eqref{eq:centers}. Uniformly over~\eqref{eq:depth}, by~\eqref{eq:weights}--\eqref{eq:radius-weight} and~\eqref{eq:scales},
\begin{equation}\label{eq:scale-costs}
 \frac{D_n}{r_j\delta_j^\nu}\le C_{K,\delta_0} L_n^{3+2/\nu-P},
 \quad \frac{t_*}{r_J^2}\le C_{K,\delta_0} L_n^{P_*-2P+4/\nu},
 \quad \frac{J D_n}{b_J}\le C_K L_n^{2-P}.
\end{equation}
Indeed~$b_j\ge \sqrt h\,L_n^P$, $\delta_j^\nu\ge c_K\delta_0^\nu L_n^{-2}$ and~$J\le C_K L_n$. All three powers are negative. Also~$\max_j\delta_j^\nu\le\delta_0^\nu/H\to0$. Constants denoted by~$C_K$ in the estimates below are independent of~$\delta_0$ once~$n$ is sufficiently large for that choice of~$\delta_0$.

\subsection{Availability of the centers}

\begin{lemma}\label{lem:guard}
For every~$j\le J$, any matching policy satisfies
\begin{equation}\label{eq:guard}
 \Pr\{d_j(S_n)\le11r_j\}\le C_K\delta_j^\nu ,
 \qquad d_j(x)=\dist(x,C_j).
\end{equation}
\end{lemma}

\begin{proof}
First consider a deterministic index~$i$ with~$r_j^2\le T=t_i\le b_j^2$. At a history with~$d_j(S_i)\le b_j$, combine~\eqref{eq:matched} for~$\phi_n$ with~\eqref{eq:future} for~$\phi_n+\tau_0 r_j H_j$. Subtract the conditional lower estimate for the first payoff from the upper estimate for the second. By~\eqref{eq:twovalues} we get
\begin{equation}\label{eq:conditional}
 \Pr\{d_j(S_n)\le11r_j\mid\mathcal F_i\}
 \le E_i H_j(S_n)\le C_K(r_j/\sqrt T)^\nu+C D_n/r_j .
\end{equation}

A path starting farther away might approach a center late. Write
\begin{equation*}
 T_l=h\lfloor 2^{-l}b_j^2/h\rfloor,\qquad i_l'=n-T_l/h,\qquad
 R_l=\tfrac12 b_j(1+2^{-l/4}),
\end{equation*}
for~$0\le l\le L$, where~$L$ is the last integer with~$T_L\ge r_j^2$. Thus~$T_l\asymp2^{-l}b_j^2$, $T_L\le 3r_j^2$ and~$2^{-L}\asymp\delta_j^2$. Consider the first~$l$ such that~$d_j(S_{i_l'})\le R_l$. For~$l=0$ use~\eqref{eq:conditional} directly. For~$l\ge1$ this first entry requires a displacement at least
\begin{equation*}
 R_{l-1}-R_l=c b_j2^{-l/4}
\end{equation*}
between~$i_{l-1}'$ and~$i_l'$. Over duration~$t$ the conditional probability of a displacement of magnitude at least~$d>0$ is bounded by
\begin{equation*}
 2\exp(-d^2/(8\beta t))+2D_n/d
\end{equation*}
by~\eqref{eq:future} applied to a function equal to zero up to~$d/2$ and one from~$d$ onwards, and~\eqref{eq:subgaussian}. Thus the first entry at~$l\ge1$ has probability at most~$2\exp(-c'2^{l/2})+C 2^{l/4}D_n/b_j$.

Multiply each such probability by~\eqref{eq:conditional} at that index. The main terms sum to at most
\begin{equation*}
 C_K\delta_j^\nu\left(1+\sum_{l\ge1}2^{l\nu/2}e^{-c'2^{l/2}}\right).
\end{equation*}
The errors from the displacement probabilities cost at most~$C\sum_{l\le L}2^{l/4}D_n/b_j\le C'D_n/r_j$, using the trivial conditional bound of one for this part. The additive conditional error costs at most~$C D_n/r_j$ since the first entries are disjoint. With no entry by~$L$, reaching the terminal set requires a displacement of at least~$b_j/4$ in time at most~$3r_j^2$, of probability at most~$2e^{-c/\delta_j^2}+C D_n/b_j$. These errors are~$o(\delta_j^\nu)$ uniformly by~\eqref{eq:scale-costs} and~$\max_j\delta_j\to0$.
\end{proof}

For each level set~$i_j=n-\lfloor b_j^2/h\rfloor$ and define
\begin{equation*}
 A_j=\left\{d_l(S_{i_j})>8r_l+2D(j-l)b_j\ \text{for every }l<j\right\}.
\end{equation*}

\begin{lemma}\label{lem:available}
For sufficiently large fixed~$K$, then sufficiently small fixed~$\delta_0$, every matching policy has~$\Pr(A_j)\ge1/2$ for all~$j$ and large~$n$.
\end{lemma}

\begin{proof}
For~$l<j$ write~$m=j-l$. If~$D m b_j\le r_l$ the excluded radius is at most~$10r_l$. Starting there, the conditional probability at~$i_j$ of finishing within~$11r_l$ of~$C_l$ is at least~$1-\beta b_j^2/r_l^2\ge1/2$ by the variance bound and our choice of~$D$. By~\eqref{eq:guard} these exclusions cost at most~$2C_K\sum_{l<j}\delta_l^\nu\le 2C_K\delta_0^\nu$ in total.

If~$D m b_j>r_l$, the excluded radius is at most~$d=10D m b_j$. Take~$K$ large enough that~$d\le b_l$ and~$(i_j-i_l)h\ge b_l^2/2$ for every such pair. Cover the excluded set by the~$d$-neighborhood of~$b_l\Z$. Use a function of distance to the lattice equal to one up to~$d$ and zero from~$2d$ onwards, linear in between. By~\eqref{eq:lattice} and~\eqref{eq:future} from~$i_l$ to~$i_j$ the probability is at most
\begin{equation*}
 C(10D m K^{-m})^\omega+D_n/d,\qquad \omega=\alpha/\beta .
\end{equation*}
The sum of the first terms can be made smaller than~$1/8$ by the choice of~$K$. The sum of the second terms is at most~$C J D_n/b_J=o(1)$. Choose~$\delta_0$ so that the first class of exclusions costs less than~$1/4$. This proves the assertion.
\end{proof}

\subsection{Collecting the gain}

In the initial choice of~$K$ require also~$2/K\le f(0)/16$. Fix~$0<\tau<1/4$ with~$\sqrt{2\beta\tau}\le f(0)/16$. For~$c\in C_j$ set
\begin{equation*}
 I_j=\{0\le k\le n-2:\tau r_j^2\le t_{k+1}\le 2\tau r_j^2\},
 \qquad L_{j,c}=[c+b_j/5,c+b_j/4].
\end{equation*}
By~\eqref{eq:radius-ratios} and~\eqref{eq:scale-costs} the index sets are disjoint and~$\# I_j\asymp r_j^2/h$ uniformly. For~$k\in I_j$,
\begin{equation*}
 b_j^2/2\le(k-i_j)h=t_{i_j}-t_{k+1}-h\le b_j^2 .
\end{equation*}

\begin{lemma}\label{lem:paired}
For~$k\in I_j$, under any matching policy,
\begin{equation}\label{eq:visits}
 \Pr\left\{S_k\in\bigcup_{c\in C_j} L_{j,c}\right\}\ge c_1>0 .
\end{equation}
For~$x\in L_{j,c}$, $t=t_{k+1}$ and~$b=x-c$,
\begin{equation}\label{eq:pair}
 u(t,x-b)+u(t,x+b)-2u(t,x)\ge c_2r_j
\end{equation}
with~$c_1,c_2$ independent of~$n,j,k$.
\end{lemma}

\begin{proof}
On~$A_j$ a nearest point~$c$ of~$b_j\Z$ to~$S_{i_j}$ lies in~$C_j$ by~\eqref{eq:centers}. Break ties by taking the smaller point. Use a piecewise linear function in~$[0,1]$ supported on~$L_{j,c}$, equal to one on the middle half, with Lipschitz seminorm at most~$80/b_j$. The time bounds and the second estimate of~\eqref{eq:subgaussian} after scaling give a fixed positive lower bound on the continuous expectation under every control. Apply~\eqref{eq:future} to its negative. The error is at most~$80D_n/b_j=o(1)$ and the center takes countably many values. Lemma~\ref{lem:available} proves~\eqref{eq:visits}.

At~$x-b=c$ the test equals~$r_j f(0)$. At~$x,x+b$ all levels through~$j$ vanish by separation from older centers and distance at least~$b_j/5$ from~$b_j\Z$. Thus the test has magnitude at most~$2r_j/K$ at both points. Since~$\|u(t)-\phi_n\|_\infty\le\sqrt{\beta t}$, the choices of~$K,\tau$ give~\eqref{eq:pair}.
\end{proof}

\begin{proof}[Proof of~\eqref{eq:zero-lower} for~$\nu>6$ and~$\eta\le p$]
Take~$s=\beta$ if~$q_k\ge0$ and~$s=\alpha$ otherwise. At a step~$k\in I_j$ with~$S_k=x\in L_{j,c}$ choose~$\mu_{s,R}$ from~\eqref{eq:actions} with~$R=(x-c)/\sqrt h$. Elsewhere follow the bounded matching rule of Section~\ref{sec:weights}. The choices are Borel, since the intervals are disjoint within a level, the windows are disjoint and the maps defining the laws are continuous in~$R$. The radius lies between~$b_j/(5\sqrt h)$ and~$b_j/(4\sqrt h)$.

In Lemma~\ref{lem:exception}, the retained part at a selected step is~$\zeta_k=p_R\rho_R$. The linear terms cancel between the two atoms. Write~$b=x-c$. By~\eqref{eq:pair} and both sides of~\eqref{eq:radius-weight},
\begin{equation*}
 \int\mathcal R_k(\sqrt h\,y)\,\zeta_k(dy)
 \ge \tfrac12 p_R(c_2 r_j-b^2|q_k|)
 \ge h^{3/2} w_j^*
       \left(\frac{c r_j}{b_j^3}-\frac{C|q_k|}{b_j}\right).
\end{equation*}
The weight here depends on the level, including for the curvature cost.

By~\eqref{eq:qenergy}, $h\sum_j\sum_{k\in I_j} E q_k^2\le C$. Indeed~$t_{k+1}\ge t_*$ in all windows by~\eqref{eq:scale-costs}. Shifting from~$q(t_k,S_k)$ to~$q_k$ costs a bounded sum of squares with weight~$h$, since~\eqref{eq:wt} bounds the difference by~$C h^{-1/2}m^{-1-\gamma/2}$. Cauchy--Schwarz therefore gives
\begin{equation*}
 h\sum_j\frac{w_j^*}{b_j}\sum_{k\in I_j} E|q_k|
 \le C\left(\sum_j (w_j^*)^2\frac{h\# I_j}{b_j^2}\right)^{1/2}
 \le C'\left(\sum_j (w_j^*)^2\delta_j^2\right)^{1/2}.
\end{equation*}
The positive terms contribute on the events in~\eqref{eq:visits}. Since~$\# I_j\asymp r_j^2/h$, summing yields
\begin{equation}\label{eq:gain}
 \frac{d_n(\phi_n)}{\sqrt h}
 \ge c\sum_j w_j^*\delta_j^3
       -C\left(\sum_j (w_j^*)^2\delta_j^2\right)^{1/2}-C .
\end{equation}
Here~$1-p=3/\nu$, so the gain sum is exactly~$\delta_0^3 H^p$ by~\eqref{eq:allocate}. Since~$v_j^*\le1$ and~$2p+2/\nu\ge1$,
\begin{equation*}
 \left(\sum_j(w_j^*)^2\delta_j^2\right)^{1/2}
 =\delta_0 H^{-1/\nu}\left(\sum_j(v_j^*)^{2p+2/\nu}\right)^{1/2}
 \le \delta_0 H^{1/2-1/\nu}=o(H^p).
\end{equation*}
The strict inequality of the exponents follows from~$p-(1/2-1/\nu)=1/2-2/\nu>0$. This completes the lower bound since~$H^p\asymp B_\eta(n)$.
\end{proof}

Together with Section~\ref{sec:sym} this proves Theorem~\ref{thm:zero}. Whenever~$p-\eta\ge1/2$ the same fixed family also gives~\eqref{eq:power-lb}. The remaining lower bounds in Theorem~\ref{thm:pulses} will follow from a family on five points in Section~\ref{sec:five}.

\section{Truncation at the diffusion scale}\label{sec:expansion}

To compare finite and infinite families we group the spatial Taylor remainders by jump size. For any nonempty~$\mathcal A\subseteq\Theta$ let
\begin{equation}\label{eq:shell}
 b_i(\mathcal A)=\sup_{\mu\in\mathcal A}
   \int_{2^i\le |y|<2^{i+1}}|y|^3\,\mu(dy),\qquad
 B_{\mathcal A}=\sum_{i\in\Z} b_i(\mathcal A)\,.
\end{equation}
Here~$b_i(\mathcal A)$ denotes a moment, distinct from the lengths~$b_j$ in the preceding construction. For a finite family, $B_{\mathcal A}\le|\mathcal A|m_3$. For~$\mathcal A=\Theta_\eta^{\mathrm{sym}}$ the choice~$R=2^i$ gives~$b_i(\mathcal A)\ge c(1+i)^{-\eta}$ for large~$i$, so~$B_{\mathcal A}=\infty$ when~$\eta\le1$.

\subsection{The change of slope at zero curvature}\label{sec:cross}

In Lemma~\ref{lem:exception} a fixed bound on the support of the central part gave a telescoping estimate. To treat laws of unbounded support, we need control of the region where the curvature may change sign on a step of size~$R\sqrt h$, uniformly in~$R$.

\begin{lemma}\label{lem:crossing}
For every~$R\ge1$, every policy and every bounded test with~$\Lip(\phi)\le1$,
\begin{equation}\label{eq:cross}
 h\sum_{\substack{0\le k\le n-2\\m=n-k-1\ge R^2/4}}
 E\!\left[|z_k|\ind_{\{|w_k|\le R\sqrt h\,|z_k|\}}\right]
 \le C_{\alpha,\beta,m_3}\,.
\end{equation}
Over the full range~$0\le k\le n-2$ the bound becomes~$C_{\alpha,\beta,m_3}\ell(R)$.
\end{lemma}

\begin{proof}
Set~$l=\lceil L_0 R^2\rceil$. For~$m\ge2l$ the increment~$Y=S_{k+l}-S_k$ satisfies
\begin{equation*}
 E_k|Y|\ge (E_kY^2)^2/E_k|Y|^3\ge c\sqrt{lh}\ge3R\sqrt h
\end{equation*}
by~\eqref{eq:blockmom} and the lower variance bound, taking~$L_0$ sufficiently large. By centering, Jensen's inequality and the reverse triangle inequality,
\begin{equation*}
 E_k|w_k+z_kY|-|w_k|\ge R\sqrt h\,|z_k|\ind_{\{|w_k|\le R\sqrt h\,|z_k|\}}\,.
\end{equation*}
Write~$W_i=w(t_i,S_i)$. Expand in space at time~$mh$, then change times to~$t_{k+l}\ge mh/2$ at~$S_{k+l}$ and to~$t_k$ at~$S_k$. By~\eqref{eq:wr}--\eqref{eq:wt} and~$E_k|Y|^{1+\gamma}\le(\beta l h)^{(1+\gamma)/2}$, the left side is at most
\begin{equation*}
 E_k|W_{k+l}|-|W_k|+C h^{-1/2}l^{(1+\gamma)/2}m^{-1-\gamma/2}.
\end{equation*}
Sum expectations and multiply by~$\sqrt h/R$. At most~$l$ positive end terms remain, each bounded before weighting by~$C/\sqrt{lh}$. Together with the errors they cost at most
\begin{equation*}
 C\frac{\sqrt l}R+C\frac{l^{(1+\gamma)/2}}R
             \sum_{m\ge2l}m^{-1-\gamma/2}\le C'\,.
\end{equation*}
For~$\max\{1,R^2/4\}\le m<2l$ use~$h|z_k|\le C/m$ and a harmonic sum of bounded logarithmic length. The remaining range~$1\le m<R^2/4$ costs at most~$C\ell(R)$.
\end{proof}

\subsection{A signed expansion}\label{sec:truncate}

Put~$J_n=\lfloor\log_4 n\rfloor$ and
\begin{equation}\label{eq:truncated}
 V_n(\mathcal A)=\sum_{i=0}^{J_n} b_i(\mathcal A),\qquad
 \kappa_{3,m}(\mu)=\int_{|y|\le\sqrt m}y^3\,\mu(dy)\quad(m\ge1).
\end{equation}
An atom at the cutoff is retained.

\begin{proposition}\label{prop:signed}
For any policy with actions in~$\mathcal A$ before the last step, and any bounded test with~$\Lip(\phi)\le1$, we have
\begin{equation}\label{eq:signed}
 \begin{aligned}
 \Delta_k&=h(s_kq_k/2-w_k)+\frac{h^{3/2}}6 d_0(w_k)z_k\kappa_{3,m}(\mu_k)+\epsilon_k
           &&(0\le k\le n-2),\\
 \sum_{k=0}^{n-2}E|\epsilon_k|&\le C\sqrt h\big(1+m_3+V_n(\mathcal A)\big),
       && C=C(\alpha,\beta,m_3).
 \end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Use the integral for~$\mathcal R_k$ from Lemma~\ref{lem:exception}. On~$|y|\le\sqrt m$ substitute the affine approximation for~$w$, keeping the term~$-B_0D(w_k,\theta\sqrt h\,y z_k)$ until the end. The linear term in this approximation gives the displayed cubic term. All truncated integrals are measurable by Borel kernel integration.

The smooth spatial error on~$|y|\le\sqrt m$ is at most~$C\sqrt h\,|y|^{3+\gamma}m^{-1-\gamma/2}$. For~$|y|>\sqrt m$ use~$|\mathcal R_k(\sqrt h\,y)|\le C\sqrt h\,y^2/\sqrt m$ by~\eqref{eq:reg}. Thus both errors are bounded by~$C\sqrt h\,|y|^3\mathcal K_m(|y|)$, where
\begin{equation*}
 \mathcal K_m(r)=\frac1m\min\left\{(r/\sqrt m)^\gamma,\sqrt m/r\right\}
 \quad (r>0),\qquad \mathcal K_m(0)=0\,.
\end{equation*}
Splitting at~$m=r^2$ gives
\begin{equation*}
 \sum_{m\ge1}\mathcal K_m(r)
 =r^{-1}\sum_{1\le m\le r^2}m^{-1/2}
       +r^\gamma\sum_{m>r^2}m^{-1-\gamma/2}\le C_\gamma\qquad(r>0).
\end{equation*}
On shell~$i$, $\mathcal K_m(r)\le2^\gamma\mathcal K_m(2^i)$. Taking the supremum over laws separately on this shell and then summing in~$m$ costs at most~$C\sqrt h\,b_i(\mathcal A)$. Sum through shell~$J_n$, using~$\sum_{i<0}b_i(\mathcal A)\le8/7$. The larger radii together cost at most~$C\sqrt h\,m_3$ since~$r\ge2^{J_n+1}>\sqrt n$ and~$\sum_{m\le n}m^{-1/2}\le2\sqrt n$.

For the term involving~$D$, use~$0\le D(w,r)\le2|r|\ind_{\{|w|\le|r|\}}$. With~$R_i=\max\{1,2^{i+1}\}$, a retained jump in shell~$i$ requires~$m\ge R_i^2/4$ and~$i\le J_n$. Its shell contributes in conditional mean at most
\begin{equation*}
 C h^{3/2}b_i(\mathcal A)|z_k|
  \ind_{\{|w_k|\le R_i\sqrt h\,|z_k|\}}\ind_{\{m\ge R_i^2/4\}}\,.
\end{equation*}
Apply~\eqref{eq:cross} before summing the shells. This gives~\eqref{eq:signed} after adding the summable time errors just after~\eqref{eq:rough}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:sym}]
Select a law and its reflection at each endpoint. For this subfamily~$\mathcal A$ we have~$B_{\mathcal A}\le4m_3$. Match the variance at each step before the last, choosing~$\beta$ at zero curvature. Within the chosen endpoint use the sign giving
\begin{equation}\label{eq:choose-truncated}
 z_k\kappa_{3,m}(\mu_k)\ge0\,.
\end{equation}
Reflection reverses every symmetrically truncated third moment. The choices are Borel since the time grid is deterministic and only four actions are needed. The quadratic term vanishes, and the cubic term is nonnegative. Telescoping~\eqref{eq:signed} and including the last step of~\eqref{eq:rough} proves~\eqref{eq:sym-minus} for the full family, which allows this policy.

When all laws are symmetric the cubic term vanishes for every policy. For the excess the quadratic term is nonpositive, hence~$e_n^+\le C\sqrt h(1+m_3+V_n(\Theta))$. This is~$O_\Theta(\sqrt h)$ whenever~$B_\Theta<\infty$, in particular for a finite family. The last assertion follows from~\eqref{eq:fixed-family} and Theorem~\ref{thm:zero}.
\end{proof}

More generally, applying~\eqref{eq:signed} to a nearly maximizing policy and bounding the cubic term by~\eqref{eq:band-sum} gives
\begin{equation}\label{eq:finite-upper}
 e_n^+(\Theta)\le C_{\alpha,\beta,m_3}\sqrt h\big(\sqrt{L_n}+V_n(\Theta)\big).
\end{equation}
Thus both errors are~$O(r_n)$ if~$\sum_{i=0}^J b_i(\Theta)=O(\sqrt{1+J})$. In particular this holds for summable shells. The order of the supremum and summation in~\eqref{eq:shell} matters, since a different law can be available at each distance.

\section{Finite families and endpoint moments}\label{sec:endpoints}

Away from zero curvature, an interior variance incurs a quadratic loss that can absorb a cubic gain. This is why Theorem~\ref{thm:C} only restricts the endpoint laws.

\subsection{The price of an interior variance}\label{sec:absorption}

For~$\mu\in\Theta$ put~$g(\mu)=\min\{s(\mu)-\alpha,\beta-s(\mu)\}$. If~$w_k\ge0$, then~$s_kq_k/2-w_k=-(\beta-s_k)|w_k|/\beta$. If~$w_k<0$, it is~$-(s_k-\alpha)|w_k|/\alpha$. Thus for every policy and every fixed~$L\ge0$,
\begin{equation}\label{eq:absorb}
 \sum_{k=0}^{n-2} E\left[\left(h(s_kq_k/2-w_k)
        +\frac{L}{3\alpha}h^{3/2}|z_k|g(\mu_k)\right)^+\right]
 \le C_L\sqrt h\,.
\end{equation}
Indeed the quadratic contribution is at most~$-hg(\mu_k)|w_k|/\beta$. The positive part vanishes unless~$|w_k|\le R\sqrt h\,|z_k|$ for~$R=\max\{1,\beta L/(3\alpha)\}$. There use~$g\le\beta$ and the full-range assertion of Lemma~\ref{lem:crossing}.

\subsection{The logarithmic moment at the endpoints}\label{sec:logarithmic}

\begin{proof}[Upper estimates for Theorem~\ref{thm:C}]
Let~$\Theta$ be finite and assume only that every endpoint law has zero third moment, in addition to~\eqref{eq:standing}. Denote the set of those laws by~$\mathcal A$. For the excess use a policy within~$h^2$ of the optimum at each step and history. For the shortfall use a matching policy with actions in~$\mathcal A$. Both have~$O_\Theta(\sqrt h)$ total error in~\eqref{eq:signed}, including the last step. For an interior law, $|\kappa_{3,m}(\mu)|\le Lg(\mu)$ with~$L=\max_{g(\mu)>0}m_3/g(\mu)$, taking zero for an empty maximum. Since~$d_0/6\le1/(3\alpha)$, equation~\eqref{eq:absorb} handles these actions for the excess. The corresponding terms are absent for the shortfall.

For any~$\mu\in\mathcal A$, $|\kappa_{3,m}(\mu)|\le\int_{|y|>\sqrt m}|y|^3\,\mu(dy)$. The strict inequality in this integral matters at atoms. For each fixed~$y$, the contributing indices satisfy~$1\le m<\min(n,y^2)$. From~\eqref{eq:band-sum}, for both policies,
\begin{equation}\label{eq:terminal}
 h\sum_{k:\,1\le m<y^2} E|z_k|
 \le C\min\big\{\sqrt{L_n},\sqrt{\log(2+|y|)}\big\}.
\end{equation}
Apply Tonelli's theorem for each of the finitely many endpoint laws and add the optimization error at most~$h$. This gives
\begin{equation}\label{eq:tonelli}
 e_n^\pm\le C_\Theta\sqrt h+
 C\sqrt h\sum_{\mu\in\mathcal A}\int |y|^3
   \min\big\{\sqrt{L_n},\sqrt{\log(2+|y|)}\big\}\,\mu(dy).
\end{equation}
Under~\eqref{eq:half} this proves the first assertion. If each endpoint law is symmetric, its truncated third moments vanish exactly. One can then omit the integrals in~\eqref{eq:tonelli}, regardless of the interior laws.
\end{proof}

For a finite family satisfying~\eqref{eq:zero}, the estimate in~\eqref{eq:tonelli} also follows from Zhang~\cite[Section~3.5]{zhang2026}. Apply Minkowski's inequality to his square sum of tails. A jump of size~$|y|$ occurs in at most~$C\min\{L_n,\log(2+|y|)\}$ such tails. Here~\eqref{eq:absorb} allows arbitrary third moments at interior variances.

The shortfall argument uses only one zero-third-moment law at each endpoint. Such a selection is available under~\eqref{eq:zero} even for an infinite family. For these two laws~$B_{\mathcal A}\le2m_3$ and we may take~$L=0$, so the first constant in~\eqref{eq:tonelli} depends only on~$\alpha,\beta,m_3$. Under~\eqref{eq:logm} the minimum in~\eqref{eq:tonelli} is bounded by~$C_\eta L_n^{(1/2-\eta)^+}(\log(2+|y|))^\eta$. Hence
\begin{equation}\label{eq:zero-minus}
 e_n^-\le C_{\alpha,\beta,\eta,M_\eta}\sqrt h\, L_n^{(1/2-\eta)^+}\,.
\end{equation}
In particular~$B_\eta(n)/\sqrt n$ is also the sharp general order of the absolute error under~\eqref{eq:zero} and~\eqref{eq:logm}. Indeed~$p\ge1/2$, and the lower bound already holds for symmetric laws. When~$\eta\le p$ the shortfall is even~$o(B_\eta(n)/\sqrt n)$ for each fixed family. In~\eqref{eq:tonelli} divide the minimum by~$B_\eta(n)\to\infty$ and apply dominated convergence to the two fixed laws using the same logarithmic majorant. Thus the little-oh conclusion of Theorem~\ref{thm:zero} under weighted uniform integrability holds for the absolute error as well.

\subsection{A test for each sign and endpoint}\label{sec:visits}

Use~\eqref{eq:layer} with the translated~$f_0$ of Section~\ref{sec:periodicjump}, $T=4$ and
\begin{equation}\label{eq:finite-depth}
 J=\left\lfloor\frac{\log n}{8\log K}\right\rfloor,\qquad
 a_j=a=\delta/\sqrt J,\qquad \lambda_j=K^j .
\end{equation}
Take~$\delta$ small and~$K$ large as in Lemmas~\ref{lem:layers} and~\ref{lem:visits}, using only~$\alpha,\beta$. We have~$D_n\lambda_J/a^2\to0$. For either variance endpoint~$s_*$ and either sign~$\sigma$, put~$\sigma_q=1$ for~$s_*=\beta$ and~$\sigma_q=-1$ for~$s_*=\alpha$. Every matching policy for this test satisfies
\begin{equation}\label{eq:sign-sum}
 h\sum_j\sum_{k\in\mathcal J_j}
 E\big[|z_k|\ind_{\{\sigma_q q_k>0,\,\sigma z_k>0\}}\big]
       \ge c_{\alpha,\beta} aJ\ge c'_{\alpha,\beta}\sqrt{\log n}\,.
\end{equation}
Indeed~\eqref{eq:quadrants} contributes at least~$ca\lambda_j^2$ in expectation on each of~$\asymp 1/(h\lambda_j^2)$ steps. These disjoint windows satisfy~$m\ge n/\lambda_J^2\ge n^{3/4}$.

We also use a lattice test, as in Zhang~\cite[Section~1.2]{zhang2026}. If every unscaled law is supported on~$b\Z$ for a fixed~$b>0$, take~$\phi(x)=\dist(x,b\sqrt h\,\Z)$. For large~$n$ it is admissible and its discrete value vanishes. The Gaussian law of variance~$\beta$ has density bounded below on~$[-1,1]$. There are at least~$1/(b\sqrt h)$ full periods there for large~$n$, and the integral over each period is~$b^2h/4$. Thus~$e_n^-\ge c\sqrt h$. The negative test gives~$e_n^+\ge c\sqrt h$ as in Section~\ref{sec:actions} using~\eqref{eq:lattice}.

\subsection{Three laws with zero third moments}\label{sec:example}

\begin{proof}[Completion of Theorem~\ref{thm:C}]
Fix~$0<\rho<1/2$. We construct a law with zero third moment whose symmetrically truncated third moments decay as a negative power of a logarithm. For an integer~$R\ge2$, let
\begin{equation}\label{eq:components}
 \mathfrak u_R=\frac{\delta_R}{R(R+1)}+\frac{\delta_{-1}}{R+1}
                 +\left(1-\frac1R\right)\delta_0,\qquad
 \mathfrak v_R=\frac1R\mathfrak u_R+\left(1-\frac1R\right)\check{\mathfrak u}_2\,.
\end{equation}
The moments of orders one to three are~$0,1,R-1$ for~$\mathfrak u_R$ and~$0,1,0$ for~$\mathfrak v_R$. The third absolute moment is~\mbox{$(R^2+1)/(R+1)\le R$} for~$\mathfrak u_R$ and at most~$1+5/3$ for~$\mathfrak v_R$. With the normalizing constant~\mbox{$Z_\rho=\sum_{j\ge1}j^{-1-\rho}$}, set
\begin{equation*}
 X\sim Z_\rho^{-1}\sum_{j\ge1}j^{-1-\rho}\mathfrak v_{2^j},\qquad
 b_\beta=\sqrt\beta,\qquad \mu_\rho=\operatorname{Law}(b_\beta X)\,.
\end{equation*}
Complete the family by reflection and a symmetric law at the lower variance,
\begin{equation}\label{eq:heavy}
 \mathcal A_\rho=\left\{(1-\alpha/\beta)\delta_0+(\alpha/\beta)\rho_{b_\beta},\;
                        \mu_\rho,\;\check\mu_\rho\right\}\,.
\end{equation}
The variances are~$\alpha,\beta,\beta$. All third moments vanish, and the union of the supports is countably infinite and contained in~$b_\beta\Z$.

For~$m\ge4\beta$ the discarded tail of~$\mu_\rho$ is entirely positive. Since the full signed moment vanishes,
\begin{equation}\label{eq:heavytail}
 -\kappa_{3,m}(\mu_\rho)
 =\frac{\beta^{3/2}}{Z_\rho}\sum_{2^j>\sqrt{m/\beta}}
       j^{-1-\rho}\frac{2^j}{2^j+1}
 \asymp (1+\log m)^{-\rho}\qquad(m\to\infty)\,.
\end{equation}
Indeed, the atom at~$R$ contributes~$R/(R+1)$ to the third moment of~$\mathfrak v_R$. The remaining atoms have magnitude at most two. The tail of~$\sum j^{-1-\rho}$ beyond~$j=J$ is comparable to~$J^{-\rho}$. For the logarithmic moments of each of the two unbounded laws, the same atoms give a series comparable to~$\sum j^{\eta-1-\rho}$. Hence~$M_\eta$ is finite for~$0\le\eta<\rho$ and infinite for~$\eta\ge\rho$.

Apply~\eqref{eq:tonelli} to this family. The bounded atoms cost~$O(\sqrt h)$, and the remaining terms after division by~$\sqrt h$ are at most a constant times
\begin{equation*}
 \sum_{j\ge1} j^{-1-\rho}\min\{\sqrt j,\sqrt{L_n}\}
       \le C_\rho L_n^{1/2-\rho}
\end{equation*}
by splitting at~$L_n$. This proves the upper bound on the excess.

For the lower bound use~\eqref{eq:finite-depth}. Match the variance and choose the reflection at~$\beta$ according to~\eqref{eq:choose-truncated}. The law at~$\alpha$ is symmetric. Every cubic term in~\eqref{eq:signed} is nonnegative. On the windows where~$q_k>0$ and~$z_k>0$, the chosen moment has magnitude at least~$c L_n^{-\rho}$ by~\eqref{eq:heavytail}. Equation~\eqref{eq:sign-sum} gives
\begin{equation*}
 d_n(\varphi_J)\ge c\sqrt h\,L_n^{1/2-\rho}-C\sqrt h\,.
\end{equation*}
The shortfall upper bound follows from Corollary~\ref{cor:sym}, since the family is closed under reflection. The support is contained in~$\sqrt\beta\,\Z$, so the lattice test gives its lower bound. This proves~\eqref{eq:intermediate}.
\end{proof}

\subsection{When an endpoint has a nonzero third moment}\label{sec:character}

The three-law example has~$e_n^+=o(r_n)$. Under summability of the shell moments, the following criterion decides whether the scale~$r_n$ itself occurs when~\eqref{eq:E} holds. Let~$\kappa_*=\max\{|k|:k\in K_\alpha\cup K_\beta\}$ whenever~$B_\Theta<\infty$. This maximum exists because the shell condition makes the third absolute powers uniformly integrable and hence~$\kappa_3$ continuous on~$\Theta$.

\begin{proposition}[Endpoint third moments]\label{thm:endpoint}
Under~\eqref{eq:E} we have~$e_n^-=o(r_n)$. If also~$B_\Theta<\infty$, then
\begin{equation}\label{eq:character}
 c_{\alpha,\beta}\kappa_*\le\liminf_{n\to\infty}\frac{e_n^+}{r_n}
   \le\limsup_{n\to\infty}\frac{e_n^+}{r_n}
   \le C_{\alpha,\beta,m_3}\kappa_*\,.
\end{equation}
The upper bound on the limsup only requires~$B_\Theta<\infty$ in addition to~\eqref{eq:standing}.
\end{proposition}

\begin{proof}
Let~$\mathcal A$ be a fixed subfamily with~$B_{\mathcal A}<\infty$. For either policy of Lemma~\ref{lem:energy} using~$\mathcal A$ before the last step, we may replace the truncated third moment by the full moment in~\eqref{eq:signed} at a total cost~$o(r_n)$. Indeed the cost for~$m<M'$ is at most~$C\sqrt h\,m_3\ell(M')$ by~\eqref{eq:reg}. For~$m\ge M'$ use~\eqref{eq:band-sum} to bound it by
\begin{equation*}
 C\sqrt{h L_n}\sup_{\mu\in\mathcal A}\int_{|y|>\sqrt{M'}}|y|^3\,\mu(dy).
\end{equation*}
Divide by~$r_n$, let~$n\to\infty$ and then~$M'\to\infty$. Both this estimate and the error bound in~\eqref{eq:signed} are uniform in the test.

For the limsup take~$\mathcal A=\Theta$ and a nearly maximizing policy. Given~$\varepsilon>0$, there exists~$L_\varepsilon$ such that
\begin{equation*}
 |\kappa_3(\mu)|\le\kappa_*+\varepsilon+L_\varepsilon g(\mu)\qquad(\mu\in\Theta).
\end{equation*}
Indeed the compact set where~$|\kappa_3|\ge\kappa_*+\varepsilon$ is disjoint from the endpoint laws. Unless empty, it has a strictly positive minimum of~$g$. Apply~\eqref{eq:absorb} to the term with~$L_\varepsilon$ and the quadratic loss. Bound the remaining cubic term by~$C(\kappa_*+\varepsilon)\sqrt{h L_n}$ using~\eqref{eq:band-sum}. The optimization error is at most~$h$. Divide by~$r_n$, take the limsup and then let~$\varepsilon\downarrow0$.

Under~\eqref{eq:E}, choose one law with nonnegative and one with nonpositive third moment at each endpoint, allowing coincidence. Use a matching policy choosing~$z_k\kappa_3(\mu_k)\ge0$. The selected family is finite, irrespective of the other laws. Thus the quadratic loss is zero, the full cubic contribution is nonnegative and~$e_n^-=o(r_n)$.

If~$B_\Theta<\infty$ and~$\kappa_*>0$, include a law attaining~$\kappa_*$ in magnitude and give it priority whenever the matching endpoint and sign allow it. Use~\eqref{eq:sign-sum} with this endpoint and the sign of that law's third moment. Since~$d_0(w_k)\ge2/\beta$, the full cubic term contributes at least~$c_{\alpha,\beta}\kappa_*r_n$. This proves the lower bound. For~$\kappa_*=0$ it follows from nonnegativity.
\end{proof}

\subsection{Three and five points}\label{sec:five}

Fix~$D\ge\beta$. The average under~$(1-s/D)\delta_0+(s/D)\rho_{\sqrt D}$ is affine in~$s$, so maximizing over~$s=\alpha,\beta$ suffices for~$s\in[\alpha,\beta]$. With time step~$h$ and spacing~$\sqrt{Dh}$ this gives the backward trinomial recursion of Pei, Peng, Yue and Zheng~\cite[(12), Lemma~3.3 and Theorem~3.1]{pei2026}. They prove convergence and give an error bound for smooth solutions. At this fixed mesh ratio, Corollary~\ref{cor:sym} and the lattice tests in Section~\ref{sec:visits} give~$e_n^+\asymp e_n^-\asymp n^{-1/2}$ on~$\mathcal F$.

If a controller can choose a law or its reflection, the two actions have identical distributions of the absolute increment. Replacing this choice by a fixed average preserves that distribution but can change the rate. For any~$0<\alpha<\beta$ set~$b=\sqrt{\beta/2}$ and define
\begin{equation}\label{eq:five-laws}
 \nu_\alpha=\left(1-\frac{\alpha}{2\beta}\right)\delta_0+
                   \frac{\alpha}{2\beta}\rho_{2b},\qquad
 \nu_+=\tfrac13\delta_{2b}+\tfrac23\delta_{-b},\qquad
 \nu_-=\check\nu_+\,.
\end{equation}
The two fixed families
\begin{equation}\label{eq:five-families}
 \Theta_*=\{\nu_\alpha,\nu_+,\nu_-\},\qquad
 \Theta_{\rm av}=\{\nu_\alpha,(\nu_++\nu_-)/2\}
\end{equation}
have the same support union~$\{0,\pm b,\pm2b\}$ and the same variance endpoints~$\alpha,\beta$.

\begin{corollary}[Directional asymmetry on five points]\label{cor:five}
For every~$0<\alpha<\beta$ the families in~\eqref{eq:five-families} satisfy
\begin{equation}\label{eq:five-rates}
 \begin{aligned}
 e_n^+(\Theta_*)&\asymp r_n,& e_n^-(\Theta_*)&\asymp n^{-1/2}\,,\\
 e_n^+(\Theta_{\rm av})&\asymp n^{-1/2},&
 e_n^-(\Theta_{\rm av})&\asymp n^{-1/2}\,.
 \end{aligned}
\end{equation}
There exist constants~$c,C>0$ and an integer~$n_0\ge2$, depending only on~$\alpha,\beta$, such that every~$n\ge n_0$ admits a test~$\phi_n\in\mathcal F$ satisfying
\begin{equation}\label{eq:positive-lower}
 \CopyMath{c r\_n \textleq\space d\_n(\txtphi\_n; \txtTheta\_*) \textleq\space e\_n\txtPow+(\txtTheta\_*) \textleq\space \txtSup\space |d\_n(\txtphi; \txtTheta\_*)| \textleq\space C r\_n.}{%
 c\,r_n\le d_n(\phi_n;\Theta_*)\le e_n^+(\Theta_*)\le
 \sup_{\phi\in\mathcal F}|d_n(\phi;\Theta_*)|\le C\,r_n\,.}
\end{equation}
\end{corollary}

The ratio of shortfall to excess for~$\Theta_*$ has order~$(\log n)^{-1/2}$. Both the laws and their supports are fixed before~$n$ is chosen. Only the test in~\eqref{eq:positive-lower} varies with~$n$.

\begin{proof}
The three laws are centered, with variances~$\alpha,\beta,\beta$ and third moments~$0,2b^3,-2b^3$. For~$\Theta_*$ use Proposition~\ref{thm:endpoint} with~$\kappa_*=2b^3$ and the tests~\eqref{eq:finite-depth} used in its proof. The law~$\nu_+$ is used when~$q_k>0$ and~$z_k>0$. This gives the positive lower bound for all sufficiently large~$n$. Corollary~\ref{cor:sym} gives the upper bound on the shortfall and both upper bounds after averaging. The lattice tests of Section~\ref{sec:visits} give the remaining lower bounds. The definitions now imply~\eqref{eq:positive-lower}.
\end{proof}

Here~$\nu_+$ is the law of~$2bY_{1/2}$ in Sun~\cite[(14) and (19)]{sun2026}. Zhang~\cite[Sections~4.1--4.3]{zhang2026} uses a reflected pair at the lower endpoint. Our five-point example uses the upper endpoint and compares selection with averaging on the same support. Since~$\Theta_*$ has moments of all orders, this proves~\eqref{eq:power-lb} for~$\Lambda(\eta)=1/2$ and completes Theorem~\ref{thm:pulses}.

\section{Comparing the signs of the mixed derivative}\label{sec:fast}

The second example in~\eqref{eq:short-rates} relies on a comparison of the two signs of~$z=u_{tx}$ along the same martingale. We assume only~\eqref{eq:standing}.

\begin{proposition}\label{prop:balance}
For any policy, regardless of matching, put
\begin{equation*}
 A_\pm=h\sum_{k=0}^{n-2}E\,z^\pm(t_{k+1},S_k),
 \qquad z^\pm=\max\{\pm z,0\}.
\end{equation*}
For every bounded test of Lipschitz seminorm at most one,
\begin{equation}\label{eq:balance}
 A_-\le C_0 A_++C_1,\qquad A_+\le C_0 A_-+C_1,
 \qquad C_0=C_0(\alpha,\beta),\quad C_1=C_1(\alpha,\beta,m_3).
\end{equation}
\end{proposition}

We first smooth at scale~$\sqrt t$ about a terminal position. A spatial derivative identity compares the signs there. Local regularity and interval probabilities transfer the result to the path.

\subsection{A local estimate and an integrated identity}

For~$t>0$ define
\begin{equation*}
 B(t,x)=t^{-3/2}\int_{t/2}^t\int_{|y-x|\le2\sqrt t}|z(s,y)|\,dy\,ds .
\end{equation*}
The oscillation argument of Section~\ref{sec:regularity} gives the local estimate
\begin{equation}\label{eq:local-z}
 |z(t,x)|+
 \sup_{0<|y-x|\le\sqrt t}
   \frac{|z(t,x)-z(t,y)|}{(|x-y|/\sqrt t)^\gamma}
 \le C B(t,x).
\end{equation}
For completeness, rescale to~$(t,x)=(1,0)$. Write~$D_r=[1-r/4,1]\times[-r,r]$ and~$M_r=\sup_{D_r}|z|$ for~$1\le r\le2$. On backward cylinders inside~$D_s$ the parabolic H\"older estimate holds with the local supremum~$M_s$ in place of the global bound. This follows by first using the oscillation contraction for the smooth approximations and passing to the limit on the fixed rectangles. For~$1\le r<s\le2$ every point of~$D_r$ admits a backward cylinder of radius~$(s-r)/4$ in~$D_s$. On a concentric cylinder of a sufficiently small fixed fraction of that radius, the oscillation is at most~$M_s/16$. Averaging gives
\begin{equation*}
 M_r\le C(s-r)^{-3}\int_{D_2}|z| + M_s/16.
\end{equation*}
Iteration from~$r=3/2$ to~$2$ with the increments halved at every step bounds~$M_{3/2}$ by the integral, since~$2^3/16<1$. Applying the local H\"older estimate on~$D_1$ proves~\eqref{eq:local-z}.

Take~$p_0=a+1$ with~$a$ from Lemma~\ref{lem:transfer} and write
\begin{equation*}
 W(y)=(1+|y|)^{-p_0},\qquad W_t(y)=t^{-1/2}W(y/\sqrt t).
\end{equation*}
For any integrable kernel~$K$ use the same scaling~$K_t$. Put~$K(y)=c_{p_0}(1+y^2)^{-(p_0+2)/2}$ with integral one and~$L(y)=c_{p_0}(1+y^2)^{-p_0/2}/(2p_0)$. Then~$L'(y)=-yK(y)/2$, whence~$\partial_t K_t=\partial_{yy}L_t$. For~$x_0\in\R$ let~$V(t,x_0)=(K_t*v(t,\cdot))(x_0)$. Differentiating gives
\begin{equation}\label{eq:moving}
 \partial_t V(t,x_0)=
 \int_{\R}\big(K_t(x_0-x)+L_t(x_0-x)d_0(w(t,x))\big)z(t,x)\,dx .
\end{equation}
Indeed~$v_t=z$ by integration in time and differentiation in space, and~$v_{xx}=q_x=d_0(w)z$ almost everywhere in space. On the zero set of~$w$ the spatial derivative vanishes almost everywhere. Both integrations by parts are justified by~\eqref{eq:reg} and the decay of the kernels.

The coefficient multiplying~$z$ is between positive multiples of~$W_t(x_0-x)$. Since~$|V|\le1$, integration on~$[h,1]$ at~$x_0=S_n$ followed by expectation shows that
\begin{equation}\label{eq:smooth-sign}
 F_\pm=\int_h^1 E\int_\R W_t(S_n-x)z^\pm(t,x)\,dx\,dt,\qquad
 F_-\le C(1+F_+),\quad F_+\le C(1+F_-).
\end{equation}
All integrals at this stage are finite by~\eqref{eq:reg}. We will write~$F=F_++F_-$.

Two consequences of~\eqref{eq:local-z} are useful. First,
\begin{equation}\label{eq:integrate-B}
 h\sum_{m=1}^{n-1} E\int_\R W_{mh}(S_n-x)B(mh,x)\,dx
       \le C(1+F).
\end{equation}
Indeed~$W_t(x_0-x)\le C W_s(x_0-y)$ when~$t/2\le s\le t$ and~$|x-y|\le2\sqrt t$. Integrating over~$x$ contributes the length~$4\sqrt t$. The sum of~$h/t$ over~$t=mh\in[s,2s]$ is bounded. The additional interval~$[h/2,h]$ costs a constant by~\eqref{eq:reg}. Second,
\begin{equation}\label{eq:observe}
 A_++A_-\le C(1+F).
\end{equation}
In fact, for~$t=t_{k+1}\ge h$, conditionally at~$k$ there is probability at least~$1/2$ of~$|S_n-S_k|\le C\sqrt t$ by the conditional variance bound~$\beta(t+h)$. On this event~$W_s(S_n-y)\ge c/\sqrt t$ for~$t/2\le s\le t$ and~$|y-S_k|\le2\sqrt t$. Hence~\eqref{eq:local-z} bounds~$|z(t,S_k)|$ by
\begin{equation*}
 \frac Ct E_k\int_{t/2}^t\int_\R W_s(S_n-y)|z(s,y)|\,dy\,ds .
\end{equation*}
Summing as above gives~\eqref{eq:observe}.

\subsection{The comparison of signs}

\begin{proof}[Proof of Proposition~\ref{prop:balance}]
For any~$\epsilon>0$ we will prove
\begin{equation}\label{eq:compare}
 F_+\le C_\epsilon(1+A_+)+C\epsilon(1+F).
\end{equation}
By~\eqref{eq:smooth-sign}, a fixed sufficiently small~$\epsilon$ allows the last term to be absorbed in the bound for~$F$. Then~\eqref{eq:observe} gives the first inequality of~\eqref{eq:balance}. Interchanging the signs throughout the same argument gives the other one. The multiplicative constants in the local estimates and in~\eqref{eq:smooth-sign}--\eqref{eq:observe} depend only on~$\alpha,\beta$, since the chosen~$p_0$ does. The constant multiplying the probability in~\eqref{eq:transfer} also depends only on~$\alpha,\beta$ and the target radius parameter. Thus the absorption and the final coefficient~$C_0$ use only~$\alpha,\beta$. The dependence on~$m_3$ enters the additive term through the errors in~\eqref{eq:transfer}.

The parabolic H\"older estimate for~$z$ in Section~\ref{sec:regularity} gives
\begin{equation*}
 |z(s,x)-z(t,x)|\le Ct^{-1}(h/t)^{\gamma/2},\qquad t=mh,\quad t\le s\le t+h.
\end{equation*}
Since~$W_s\le C W_t$ on this interval and~$\sum_{m\ge1}m^{-1-\gamma/2}<\infty$, we have
\begin{equation*}
 F_+\le C+C h\sum_{m=1}^{n-1} E\int_\R W_{mh}(S_n-x)z^+(mh,x)\,dx .
\end{equation*}
When~$z^+(t,x)\le\epsilon B(t,x)$ use~\eqref{eq:integrate-B}. At every remaining point, by~\eqref{eq:local-z} we have
\begin{equation*}
 z^+(t,y)\ge z^+(t,x)/2\quad\text{if}\quad |y-x|\le b_0\sqrt t,
\end{equation*}
where~$b_0>0$ depends only on~$\epsilon$ and the fixed constants. For~$\lambda>0$ take
\begin{equation*}
 \mathcal D_\lambda=\{x:z^+(t,x)>\epsilon B(t,x),\ t z^+(t,x)>\lambda\}.
\end{equation*}
Since~$p_0=a+1$, integration of the weight outside an interval gives
\begin{equation*}
 \int_{\mathcal D_\lambda} W_t(y-x)\,dx
 \le C(1+d_{\mathcal D_\lambda}(y)/\sqrt t)^{-a}.
\end{equation*}
At~$k=n-m-1$ we have~$t_k=t+h\le2t$. Apply~\eqref{eq:transfer} with~$L=1$, $s=t$ and~$b=b_0$. The event~$d_{\mathcal D_\lambda}(S_k)<b_0\sqrt t$ implies~$t z^+(t,S_k)>\lambda/2$. Therefore
\begin{equation*}
 E\int_{\mathcal D_\lambda} W_t(S_n-x)\,dx
 \le C_\epsilon\big(\Pr\{t z^+(t,S_k)>\lambda/2\}
             +\ell(m)/\sqrt m+t^{\nu/2}\big).
\end{equation*}
Integrate in~$\lambda$ from zero to the uniform upper bound on~$t z^+$ and divide by~$t$. By the layer cake formula the first term costs at most~$2C_\epsilon E z^+(t,S_k)$ and the summed errors cost a constant since
\begin{equation*}
 \sum_{m=1}^{n-1}\frac1m
      \left(\frac{\ell(m)}{\sqrt m}+(mh)^{\nu/2}\right)\le C .
\end{equation*}
This proves~\eqref{eq:compare}.
\end{proof}

\section{A periodic test for a fixed moment ratio}\label{sec:period}

In~$\Theta_0$ from~\eqref{eq:nested}, the third moment is proportional to variance. At nonzero curvature a matching policy thus gives a cubic term proportional to~$z=v_t$. We seek a periodic test for which the expected integral of~$z$ is negative under curvature matching. With constant diffusivity a periodic derivative averages to zero. Our construction uses~$\alpha<\beta$.

\subsection{A perturbation on a circle}

Return to~$A=\alpha/2$, $B=\beta/2$ and the circle, angles and eigenfunction of Section~\ref{sec:periodicjump}. Put~$g(x)=\cos(3\vartheta(x))$. The function~$g$ is~$C^{1,1}$ with~$g'=0$ at the joins and~$a_0g''=-9g$ inside both arcs. For~$0<\epsilon<1$ put
\begin{equation*}
 U_\epsilon(t,\cdot)=P_t(f_0+\epsilon g),\qquad
 V_\epsilon=\partial_xU_\epsilon,\qquad Z_\epsilon=\partial_x\partial_t U_\epsilon,\qquad
 R_\epsilon=Z_\epsilon+V_\epsilon .
\end{equation*}

\begin{lemma}\label{lem:variation}
There are constants~$c,C>0$ independent of~$\epsilon$ such that
\begin{equation}\label{eq:varbound}
 \|R_\epsilon(t)\|_\infty\le C\epsilon\,t^{-1/2}e^{-ct}
        \quad(t>0),\qquad
 \|V_\epsilon(t)\|_\infty\le Ce^{-ct}\quad(t\ge1).
\end{equation}
On compact subsets of~$(0,\infty)\times(\mathbb T\setminus\{0,l\})$,
\begin{equation}\label{eq:varlim}
 \epsilon^{-1}R_\epsilon(t,x)\longrightarrow -8e^{-9t}g'(x)
 \qquad\text{as }\epsilon\downarrow0.
\end{equation}
\end{lemma}

\begin{proof}
For a periodic solution~$F_t=a(t,x)F_{xx}$ with~$A\le a\le B$ we use Song's linear estimate~\cite[Lemma~2.1]{song2026}. Subtracting a constant gives
\begin{equation}\label{eq:linear}
 \Lip(F(t+s,\cdot))\le C s^{-1/2}\osc F(t,\cdot)\qquad (s>0).
\end{equation}
The estimate applies to bounded classical solutions continuous up to the starting time, including differences of two $G$-heat solutions by using the secant slope of~$G$. The oscillation is nonincreasing by comparison with constants. Choosing a fixed~$s$ with~$CL/\sqrt s\le1/2$ halves the oscillation. Iteration and one further application of~\eqref{eq:linear} over the last half of the time interval give a spatial Lipschitz bound of~$Ct^{-1/2}e^{-ct}\osc F(0,\cdot)$. Applying this to~$U_\epsilon$ gives the bound for~$V_\epsilon$.

Write~$f=f_0+\epsilon g$. We have~$|G(f'')+f|\le C\epsilon$ on each arc. Comparison with~$e^{-t}f\pm C\epsilon(1-e^{-t})$ gives
\begin{equation*}
 \|U_\epsilon(t)-e^{-t}f\|_\infty\le C\epsilon(1-e^{-t}).
\end{equation*}
At a first contact from below with a strict upper comparison function the classical solution has second derivative bounded above by either one-sided second derivative of the comparison function. Indeed the first derivatives agree at the contact, and Taylor expansion applies on both sides. Either one-sided inequality rules out contact at a join as well. Add~$\delta(1+t)$ for strictness and let~$\delta\downarrow0$. The same argument works for subsolutions by reversing the contact inequalities. By positive homogeneity, the function
\begin{equation*}
 \frac{U_\epsilon(t+h,\cdot)-e^{-h}U_\epsilon(t,\cdot)}h
\end{equation*}
solves a linear equation of the stated form, with initial supremum norm at most~$C\epsilon$. Its spatial Lipschitz bound passes to the limit as~$h\downarrow0$ and proves the first part of~\eqref{eq:varbound}.

To obtain the first variation, set~$U^*=e^{-t}f_0+\epsilon e^{-9t}g$. On each arc~$\partial_t U^*=a_0 U^*_{xx}$, so
\begin{equation*}
 0\le G(U^*_{xx})-\partial_t U^*
 \le C\epsilon\ind_{\{\dist(x,\{0,l\})\le C'\epsilon\}} .
\end{equation*}
Indeed a change of the maximizing branch requires~$|f_0''|\le\epsilon e^{-8t}|g''|$, and~$f_0''$ has one-sided simple zeros. Let~$0\le\chi_\epsilon\le1$ be a smooth periodic cutoff equal to one on the indicated neighborhoods and supported on neighborhoods of twice their radii. Write~$c_\epsilon$ for its spatial average. Choose a periodic solution of
\begin{equation*}
 H_\epsilon''=c_\epsilon-\chi_\epsilon,\qquad \min H_\epsilon=0.
\end{equation*}
Since~$\int_{\mathbb T}|H_\epsilon''|\le 2Lc_\epsilon$, integration gives~$\|H_\epsilon\|_\infty=O(\epsilon)$. By subadditivity and~$G(c_\epsilon-\chi_\epsilon)\le Bc_\epsilon-A\chi_\epsilon$, the function
\begin{equation*}
 U^*+C''\epsilon(H_\epsilon+Bc_\epsilon t)
\end{equation*}
is a supersolution for sufficiently large fixed~$C''$. Comparing on both sides gives
\begin{equation}\label{eq:perturb}
 0\le U_\epsilon-U^*\le C\epsilon^2(1+t).
\end{equation}

On compact subsets away from the joins in positive time, the curvatures of~$U_\epsilon$ converge uniformly to~$e^{-t}f_0''$ by~\eqref{eq:reg} and centered second differences. Thus~$U_\epsilon-U^*$ solves the constant-coefficient heat equation in a neighborhood of each such compact set for all sufficiently small~$\epsilon$. Interior differentiation of the heat equation gives the same~$O(\epsilon^2)$ estimate there for~$\partial_x$ and~$\partial_x\partial_t$ of the difference. To see this, localize the heat solution with a smooth cutoff, write the heat kernel formula and move the first spatial derivative of the solution onto the kernel and the cutoff by integration by parts. Derivatives of the cutoff are supported away from the smaller compact set. Differentiating~$U^*$ now gives~\eqref{eq:varlim}.
\end{proof}

\subsection{The mean seen by matching policies}

Write~$I_\epsilon=(\epsilon^4,\epsilon^{-4})$. Consider positive measures~$\Lambda$ on~$I_\epsilon\times\mathbb T\times[A,B]$ with time marginal~$dt$, satisfying
\begin{align}
 \int (\partial_t F-a F_{xx})\,d\Lambda&=0
           &&(F\in C_c^\infty(I_\epsilon\times\mathbb T)),\label{eq:adjoint}\\
 a\,\partial_{xx}U_\epsilon&=\partial_t U_\epsilon
           &&\text{for }\Lambda\text{-almost every }(t,x,a).\label{eq:chosen}
\end{align}
Equation~\eqref{eq:adjoint} uses remaining time. The variable~$a$ is half the variance. No condition is imposed on the distribution at the upper end of the interval.

\begin{lemma}\label{lem:average}
Uniformly over these measures as~$\epsilon\downarrow0$,
\begin{equation}\label{eq:net}
 \frac1\epsilon\int R_\epsilon(t,x)\,d\Lambda
 \longrightarrow
 -\frac{8}{9Z}\left(\frac2A-\frac2B\right)<0,\qquad
 Z=\int_{\mathbb T}\frac{dx}{a_0(x)} .
\end{equation}
The same limit holds with~$Z_\epsilon$ in place of~$R_\epsilon$.
\end{lemma}

\begin{proof}
Take any sequence~$\epsilon\downarrow0$ and corresponding measures. By compactness on bounded closed time intervals inside~$(0,\infty)$ and a diagonal extraction, take a locally weak limit~$\Lambda_\infty$. It has time marginal~$dt$ and solves~\eqref{eq:adjoint} on the entire positive time axis. We check that it spends no time at the two joining points. In fact, if~$b\ge0$ is any smooth periodic function with mean~$\bar b$, choose~$H''=b-\bar b$ periodically, with~$\|H\|_\infty\le C\int b$. Given a compact time interval~$I$ inside~$(0,\infty)$ take~$\chi\ge0$ smooth with compact support in~$(0,\infty)$ and equal to one on~$I$. Testing with~$\chi(t)H(x)$ gives
\begin{equation*}
 A\int_{I\times\mathbb T\times[A,B]} b(x)\,d\Lambda_\infty
 \le \int \chi'(t)H(x)\,d\Lambda_\infty+
           \bar b\int \chi(t)a\,d\Lambda_\infty
 \le C_I\int_{\mathbb T} b(x)\,dx .
\end{equation*}
The same estimate holds before the limit once the support of~$\chi$ lies in~$I_\epsilon$. Uniform convergence of curvature off the joins and~\eqref{eq:chosen} therefore force~$a=a_0(x)$ almost everywhere in the limit.

We identify the spatial marginal of~$\Lambda_\infty$ at almost every time. For~$j\ge1$ use either of the periodic functions
\begin{equation*}
 H(x)=\cos(j\vartheta(x)),\qquad
 H(x)=\sqrt{a_0(x)}\,\sin(j\vartheta(x)).
\end{equation*}
They have continuous first derivatives across the joins and bounded one-sided second derivatives, with~$a_0 H''=-j^2 H$ off the joins. They are admissible spatial tests by mollifying, using the uniform second derivative bound for the mollifications and the absence of mass at the joins. If~$m_H(t)$ denotes their mean under the conditional law at time~$t$, equation~\eqref{eq:adjoint} yields~$m_H'=j^2 m_H$ in distributions. Since~$m_H$ is bounded on~$(0,\infty)$, it vanishes. A common set of full measure works for all these tests.

Together with constants, the tests span a dense subspace of the continuous functions on the circle. Indeed, at angles~$\theta$ and~$2\pi-\theta$ for~$0\le\theta\le\pi$, an arbitrary continuous function has two values that can be written
\begin{equation*}
 C(\theta)+\sqrt B\,S(\theta),\qquad
 C(\theta)-\sqrt A\,S(\theta).
\end{equation*}
Solving gives continuous~$C,S$ with~$S(0)=S(\pi)=0$. Even and odd extension and uniform trigonometric approximation give the required cosine and sine sums. The probability measure~$dx/(Z a_0(x))$ has zero mean on every displayed nonconstant test by integration on the two arcs. This proves the identification.

By~\eqref{eq:varbound} the contributions to~\eqref{eq:net} near zero and infinity are uniformly small when restricted to sufficiently short initial and sufficiently late terminal time ranges. On compact time intervals the spatial estimate above allows us to discard arbitrarily small neighborhoods of the joins. We can now use~\eqref{eq:varlim} and weak convergence. The limit is
\begin{equation*}
 -8\int_0^\infty e^{-9t}\,dt\,\frac1Z
      \int_{\mathbb T}\frac{g'(x)}{a_0(x)}\,dx.
\end{equation*}
Since~$g(0)=g(L)=1$ and~$g(l)=-1$, the last integral equals~$-2/B+2/A$. The value is the same on every convergent subsequence, proving the uniform assertion for~$R_\epsilon$.

To remove~$V_\epsilon$, take a real shift~$\rho$ and set
\begin{equation*}
 W_\rho(t,x)=U_\epsilon(t,x+\rho)-U_\epsilon(t,x).
\end{equation*}
Equation~\eqref{eq:chosen} and the definition of~$G$ give~$\partial_t W_\rho-a\partial_{xx}W_\rho\ge0$ almost everywhere for~$\Lambda$. For a nonnegative smooth time cutoff~$\chi$ compactly supported in~$I_\epsilon$, the test~$\chi W_\rho$ is admissible in~\eqref{eq:adjoint} by approximation in~$C^{1,2}$. Thus~$\int\chi' W_\rho\,d\Lambda\le0$. Divide by~$\rho$ and take limits from both sides to get~$\int\chi' V_\epsilon\,d\Lambda=0$. This equality extends to arbitrary smooth compactly supported~$\chi$ by linearity. Hence the conditional mean of~$V_\epsilon$ is constant in time almost everywhere. By~\eqref{eq:varbound} near~$\epsilon^{-4}$ its magnitude is at most~$C\exp(-c\epsilon^{-4}/2)$, and its integral is~$o(\epsilon)$ uniformly. Since~$Z_\epsilon=R_\epsilon-V_\epsilon$, the claim follows.
\end{proof}

Fix a small~$\epsilon$ for the moment. Translate~$f_0+\epsilon g$ so that a stationary point lies at zero, then subtract its value at zero. Denote the result by~$\psi$ and use the same translated coordinates for~$U_\epsilon,V_\epsilon,Z_\epsilon,R_\epsilon$, subtracting the constant only from~$U_\epsilon$. Thus~$\psi(0)=\psi'(0)=0$, and~$\|\psi\|_\infty,\|\psi'\|_\infty,\Lip(\psi')$ have bounds independent of~$\epsilon$. Equations~\eqref{eq:varbound} and~\eqref{eq:net} are unchanged by this normalization, with the measures translated accordingly.

\section{A test with negative mean on many scales}\label{sec:slow}

To accumulate the negative mean from Lemma~\ref{lem:average} we damp each new oscillation where the preceding slope is large. Conditional terminal slopes control how much of each oscillation survives.

\begin{proposition}\label{prop:template}
Assume~\eqref{eq:standing}. There are~$c,C>0$ depending only on~$\alpha,\beta$ with the following property. For each sufficiently small~$\epsilon>0$ one can fix~$\delta>0$ small and then an integer~$K$ large so that, for all sufficiently large~$n$ and every integer
\begin{equation}\label{eq:frequencies}
 1\le J\le\frac{\log n}{8\log K},\qquad
 \lambda_j=K^j\quad(1\le j\le J),\qquad a=\delta/\sqrt J,
\end{equation}
there is a test~$\varphi_J\in\mathcal F$ satisfying the following estimates. Put~$r=\epsilon^4$, $T=\epsilon^{-4}$ and define
\begin{equation}\label{eq:windows}
 \mathcal I_j=\{k:r\le\lambda_j^2 t_{k+1},\ \lambda_j^2 t_k\le T\},\qquad
 \mathcal I=\bigcup_{j=1}^J\mathcal I_j ,
\end{equation}
where~$0\le k\le n-2$. For any starting point and any policy matching for~$\varphi_J$ or within~$h^2$ of the discrete supremum at every step and history,
\begin{align}
 h\sum_{k\in\mathcal I} E z_k&\le-c\epsilon aJ,\label{eq:template-signed}\\
 h\sum_{\substack{0\le k\le n-2\\ k\notin\mathcal I}}
       \|z(t_{k+1},\cdot)\|_\infty&\le C\epsilon^2 aJ,\qquad
 h\sum_{m=1}^{n-1}\|z(mh,\cdot)\|_\infty\le C aJ .\label{eq:template-rest}
\end{align}
Also~$\|z(t,\cdot)\|_\infty\le Ca/(\lambda_1t^{3/2})$ for~$t\ge1$. The test and constants can be chosen the same for the reflected family of increment laws.
\end{proposition}

\subsection{The perturbed test}\label{sec:reduction}

Take the normalized perturbation~$\psi$ from the end of Section~\ref{sec:period}. Apply~\eqref{eq:layer} with~$b_j=1/\lambda_j$ and equal amplitudes~$a_j=a$ from~\eqref{eq:frequencies}. Fix~$T=\epsilon^{-4}$ and take~$\delta$ sufficiently small as in Lemma~\ref{lem:layers}. The condition~\eqref{eq:amp-cond} is uniform in the permitted~$J$, since~$\lambda_J\le n^{1/8}$ and
\begin{equation*}
 D_n\lambda_J/a^2\le C_\delta n^{-3/8}(1+\log n)^2\to0\,.
\end{equation*}
Consequently the conclusions of that lemma hold with~$U=U_\epsilon$, including the estimate~\eqref{eq:amplitude} at the entrance times. We use the notation~$p_x,A_x,\vartheta_x$ of Section~\ref{sec:layers}. Here the local diffusivity will be denoted by~$D$.

Use the tangent to~$\varphi_j$ at~$x$ in~\eqref{eq:derivlocal}. Integrate its quadratic error under each control and use~\eqref{eq:testbounds}. Omitting the first term at~$j=0$ and the second at~$j=J$ gives
\begin{equation}\label{eq:between}
 |z(t,x)|\le Ca\big(\lambda_j/\sqrt t+1/(\lambda_{j+1} t^{3/2})\big)
      \qquad(0\le j\le J).
\end{equation}

The mixed derivative of~$U_{j,x}$ in~\eqref{eq:scaled} is~$z/(a\lambda_j^2)$ at the transformed point. By~\eqref{eq:between} at index~$j-1$ it is bounded uniformly for all~$y$ and~$r/2\le s\le 2T$, with a constant allowed to depend on~$\epsilon$.

\subsection{A window of negative mean}\label{sec:window}

Take~$K^2>4T/r$. For~$1\le j\le J$ put
\begin{equation*}
 i_j=n-\left\lfloor\frac{T}{h\lambda_j^2}\right\rfloor,\qquad
 l_j=n-\left\lceil\frac{r}{h\lambda_j^2}\right\rceil,\qquad
 \mathcal I_j=\{i_j,\ldots,l_j-1\}.
\end{equation*}
For large~$n$ these windows are nonempty and disjoint, since the rescaled mesh~$h\lambda_j^2\le n^{-3/4}$ tends uniformly to zero. The last step is outside all of them.

\begin{lemma}\label{lem:window}
There is~$c_*=c_*(\alpha,\beta)>0$ with the following property. Choose~$\epsilon$ sufficiently small, then fix an admissible~$\delta>0$. For all sufficiently large~$K$ and then all sufficiently large~$n$, under either policy of Proposition~\ref{prop:template}, for every~$J$ in~\eqref{eq:frequencies}, $1\le j\le J$ and history with~$S_{i_j}=x$,
\begin{equation}\label{eq:window}
 \frac1a E_{i_j}\sum_{k\in\mathcal I_j} h z_k
             \le -c_*\epsilon A_x+\epsilon^2.
\end{equation}
\end{lemma}

\begin{proof}
Fix~$\epsilon,\delta$. If the claim fails for arbitrarily large~$K$ with arbitrarily large~$n$ for each such~$K$, take a sequence of offending levels and histories with~$K,n\to\infty$. We keep the level index~$j$ in the notation. Write~$\Delta=h\lambda_j^2$, $s_k'=\lambda_j^2 t_k$, $y_k=\lambda_j(S_k-x)$ and~$D_k=s_k/2$, where~$s_k$ is the unscaled conditional variance. Pass to a subsequence on which~$A_x\to A'\in[0,1]$. Form the conditional occupation measure
\begin{equation}\label{eq:occ}
 \Lambda_n=\Delta \sum_{k\in\mathcal I_j}
   \operatorname{Law}_{i_j}\big(s_{k+1}',\ (\vartheta_x+y_k)\bmod L,\ D_k\big).
\end{equation}
Here the law is taken under the fixed continuation at that history. These measures on a compact set have bounded mass, and their time marginals tend to Lebesgue measure on~$[r,T]$. Let~$\Lambda$ be a weak subsequential limit, ignoring the endpoints which have zero limiting mass.

For any smooth periodic test~$F$ with compact time support in~$(r,T)$, take the consecutive differences of~$F(s_k',\vartheta_x+y_k)$. The time difference has leading term~$-\Delta\partial_s F$ and the spatial increment is centered with conditional variance~$2D_k\Delta$. Taylor expansion at~$(s_{k+1}',\vartheta_x+y_k)$ and summation give
\begin{equation*}
 \int(\partial_sF-D F_{yy})\,d\Lambda_n=O_{F,T,m_3}(\sqrt\Delta).
\end{equation*}
Indeed the conditional absolute third moments of the rescaled increments are at most~$m_3\Delta^{3/2}$ and the telescoped endpoint terms vanish. Thus~\eqref{eq:adjoint} holds.

Next, the loss in~\eqref{eq:optimal} is nonnegative term by term. In scaled units it gives
\begin{equation}\label{eq:loss}
 0\le \Delta\sum_{k\in\mathcal I_j}
 E_{i_j}\big[(\partial_s U_{j,x}-D_k\partial_{yy}U_{j,x})(s_{k+1}',y_k)\big]
 \le C\lambda_j D_n/a=o(1).
\end{equation}
The derivative formulas follow directly from~\eqref{eq:scaled}. Conditioned at~$i_j$, $E_{i_j}|y_k|^2\le\beta T$ uniformly on the window. On~$|y_k|\le M$ the integrands converge uniformly to the corresponding expressions for~$A_x U_\epsilon(s,\vartheta_x+y)$, in the sense of~\eqref{eq:scaled-close}. Outside this set the latter expressions are bounded for fixed~$\epsilon$, and the integrand on the left of~\eqref{eq:loss} is nonnegative. Letting~$M\to\infty$ gives
\begin{equation*}
 A'\int(\partial_s U_\epsilon-D\partial_{yy}U_\epsilon)\,d\Lambda=0.
\end{equation*}
Thus if~$A'>0$, the measure also satisfies~\eqref{eq:chosen}. For the mixed derivative, the uniform bound for all~$y$ following~\eqref{eq:between} controls both tails. We get
\begin{equation}\label{eq:zlimit}
 \lim\frac1a E_{i_j}\sum_{k\in\mathcal I_j}h z_k
       = A'\int Z_\epsilon\,d\Lambda .
\end{equation}

For small~$\epsilon$, Lemma~\ref{lem:average} therefore bounds the right side of~\eqref{eq:zlimit} by~$-2c_*\epsilon A'$ whenever~$A'>0$. For~$A'=0$ that limit is zero. In either case the fixed slack~$\epsilon^2$ contradicts the alleged failures of~\eqref{eq:window}.
\end{proof}

\subsection{Summation over the windows}

\begin{proof}[Proof of Proposition~\ref{prop:template}]
First estimate the steps outside the windows. Between~$\mathcal I_j$ and~$\mathcal I_{j+1}$ the times~$t=t_{k+1}$ lie in
\begin{equation*}
 \frac{T}{2\lambda_{j+1}^2}\le t\le \frac{2r}{\lambda_j^2}.
\end{equation*}
Summing~\eqref{eq:between} with weight~$h$ gives at most~$Ca(\sqrt r+1/\sqrt T)$ on each intervening interval. For~$b'\ge h$ the estimates used here are
\begin{equation*}
 h\sum_{0<mh\le b'}(mh)^{-1/2}\le2\sqrt{b'},\qquad
 h\sum_{mh\ge b'}(mh)^{-3/2}\le C/\sqrt{b'}.
\end{equation*}
The portions before the first window and after the last satisfy the same bound by the two endpoint conventions of~\eqref{eq:between}. Thus
\begin{equation*}
 h\sum_{\substack{0\le k\le n-2\\ k\notin\bigcup_j\mathcal I_j}} \|z(t_{k+1},\cdot)\|_\infty
       \le C a(J+1)\epsilon^2
\end{equation*}
with~$C$ independent of~$\epsilon$.

For the full absolute sum, use~\eqref{eq:between} on each interval from~$\lambda_{j+1}^{-2}$ to~$\lambda_j^{-2}$ and on the two end intervals. The same power sums give at most~$Ca$ per interval. For~$t\ge1$ use~\eqref{eq:between} at index zero. This proves all deterministic bounds in the proposition.

Now choose~$\epsilon$ small enough for Lemma~\ref{lem:window} and~$\epsilon\le c_*/4$. Fix~$\delta$ as in~\eqref{eq:amplitude}, then~$K$ large enough for all window estimates, and finally take~$n$ sufficiently large. These choices are uniform in~$J$ by Section~\ref{sec:reduction}. By~\eqref{eq:amplitude} the coefficient~$A_{S_{i_j}}$ has mean at least~$1/2$. Thus~\eqref{eq:window} gives
\begin{equation*}
 h\sum_{k\in\mathcal I} E z_k\le -c_*\epsilon aJ/4 .
\end{equation*}
The proof uses only the variance bounds, the conditional third absolute moment bound and~\eqref{eq:optimal}. Reflection preserves these bounds and hence the parameter choices.
\end{proof}

\section{Endpoint moments and attainable shortfalls}\label{sec:criteria}

\subsection{Two sufficient conditions}

For the examples in Theorem~\ref{thm:minus} we use the normalized moments
\begin{equation*}
 \mathfrak m(\mu)=\frac{\int y^3\,\mu(dy)}{3s(\mu)},\qquad
 \mathcal K_s=\{\mathfrak m(\mu):\mu\in\Theta,\ s(\mu)=s\}.
\end{equation*}
In the next statement one can first reflect all the laws. This preserves both errors, by reflecting the tests and using symmetry of the continuous control problem.

\begin{proposition}\label{prop:criteria}
There is~$0<\tau<1/2$ depending only on~$\alpha,\beta$ for which the following hold under~\eqref{eq:standing}.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item If for some~$\lambda>0$ each~$\mathcal K_s$, $s=\alpha,\beta$, contains a value at least~$\lambda$ and a value at most~$\tau\lambda$, then~$e_n^-=O_\Theta(n^{-1/2})$.
 \item Suppose the third absolute powers are uniformly integrable over~$\Theta$. If for some~$\lambda>0$
 \begin{equation}\label{eq:narrow}
 \mathcal K_\alpha\cup\mathcal K_\beta
       \subseteq[(1-\tau)\lambda,(1+\tau)\lambda],
 \end{equation}
 then~$e_n^-\asymp_\Theta r_n$ and~$e_n^+\ge c_\Theta r_n$ for all sufficiently large~$n$.
\end{enumerate}
\end{proposition}

For example, (ii) applies whenever the ratio of third moment to variance is the same nonzero number for every endpoint law and the family is finite. In (i) the laws of smaller third moment can still have strictly positive third moments. The conditions leave other configurations of the endpoint sets undecided.

\begin{proof}[Proof of Proposition~\ref{prop:criteria}]
Set~$c_k=s_k d_0(w_k)/2$. Since~$q=G^{-1}(w)=d_0(w)w$, we have at all steps before the last
\begin{equation}\label{eq:branch}
 s_k q_k/2-w_k=(c_k-1)w_k=-|c_k-1|\,|w_k|.
\end{equation}
If the complete cubic term is used in~\eqref{eq:exception}, it is~$h^{3/2}c_k \mathfrak m(\mu_k)z_k$. We will bound the error from using that term in two ways.

\emph{A choice between two ratios.}
In (i) use a matching policy with the four selected laws, taking the larger available ratio for~$z_k\ge0$ and the smaller for~$z_k<0$. For this finite selection and any~$\epsilon>0$, the total error in the expansion with complete cubic terms is at most
\begin{equation}\label{eq:finite-remainder}
 \sqrt h\big(C_\epsilon+\epsilon(A_++A_-)\big)
\end{equation}
with~$A_\pm$ as in Proposition~\ref{prop:balance}. Indeed, use~\eqref{eq:signed} with the four selected laws. For all sufficiently large~$m$ the difference of each truncated moment from its full value is at most~$3\alpha\epsilon$. The finitely many smaller~$m$ cost~$O_\epsilon(\sqrt h)$ by~\eqref{eq:reg}. This proves~\eqref{eq:finite-remainder}.

As~$\alpha/\beta\le c_k\le\beta/\alpha$, we obtain
\begin{equation*}
 d_n(\phi)\ge\sqrt h\left[
 (\lambda\alpha/\beta-\epsilon)A_+
 -(\lambda\tau\beta/\alpha+\epsilon)A_- -C_\epsilon\right].
\end{equation*}
By~\eqref{eq:balance} it suffices to take~$\tau\le\alpha^2/(2\beta^2(1+C_0))$ and then~$\epsilon$ sufficiently small in terms of~$\alpha,\beta,\lambda$. This proves (i).

\emph{Ratios near a common nonzero value.}
In (ii) take the test of Proposition~\ref{prop:template} with~$J=\lfloor(\log n)/(8\log K)\rfloor$ and a policy within~$h^2$ of the discrete supremum at every step. Choose~$\epsilon$ small in terms of~$\alpha,\beta$ so that the first estimate of~\eqref{eq:template-rest} is at most half the magnitude guaranteed by~\eqref{eq:template-signed}. Then
\begin{equation}\label{eq:template}
 h\sum_{k=0}^{n-2}E z_k\le-c_0 aJ,\qquad
 h\sum_{m=1}^{n-1}\|z(mh,\cdot)\|_\infty\le C_0' aJ
\end{equation}
with~$c_0,C_0'>0$ depending only on~$\alpha,\beta$.

For this test Lemma~\ref{lem:exception} holds with complete cubic terms and total error~$o(\sqrt h\,aJ)$. Indeed at any displacement~$b$,
\begin{equation*}
 |\mathcal R_k(b)|\le C|b|^3\|z(mh,\cdot)\|_\infty .
\end{equation*}
Use the lemma with truncation at~$H$, and~\eqref{eq:template} on the tail including the omitted cubic term. The error divided by~$\sqrt h\,aJ$ is bounded by
\begin{equation*}
 C_H/(aJ)+C\sup_{\mu\in\Theta}\int_{|y|>H}|y|^3\,\mu(dy).
\end{equation*}
First let~$n\to\infty$ and then~$H\to\infty$.

By compactness and uniform integrability~$\mathfrak m(\mu)$ is continuous on~$\Theta$. For some~$\rho>0$, whenever~$|c_k-1|\le\rho$ and~$w_k\ne0$ we have~$|c_k \mathfrak m(\mu_k)-\lambda|\le 2\tau\lambda$. Indeed~$c_k$ is the variance divided by the matching endpoint in this case. If~$|c_k-1|>\rho$, the negative quadratic term~$-h|c_k-1||w_k|$ absorbs the discrepancy of the cubic coefficient outside~$\{|w_k|\le R\sqrt h\,|z_k|\}$ for a sufficiently large fixed~$R$, since all coefficients are bounded. This last event also includes~$w_k=0$. There the discrepancy contributes at most~$O_R(\sqrt h)$ in total by the full-range bound in Lemma~\ref{lem:crossing}. Including the optimization error of at most~$h$, we conclude that
\begin{equation*}
 d_n(\varphi_J)\le\lambda\sqrt h\,aJ(-c_0+2\tau C_0')+o(\sqrt h\,aJ).
\end{equation*}
For~$\tau\le c_0/(4C_0')$ this gives the lower bound on the shortfall since~$aJ\asymp\sqrt{\log n}$. The upper bound is~\eqref{eq:universal}.

For the excess use~$\widetilde\phi(x)=\varphi_J(-x)$ and a matching policy. Then~$\widetilde z(t,x)=-z(t,-x)$, and~$-S_k$ follows a matching policy for~$\varphi_J$ in the reflected family. Apply the last assertion of Proposition~\ref{prop:template}. The signed sum in~\eqref{eq:template} is then bounded below by~$c_0aJ$, the absolute bound persists and the quadratic loss vanishes. At nonzero curvature~$c_k=1$, and at zero use~\eqref{eq:cross} with~$R=1$. This yields the stated lower bound for the excess.
\end{proof}

\begin{proof}[Proof of the examples in Theorem~\ref{thm:minus}]
Take~$b=\sqrt\beta$. For~$s\in\{\alpha,\beta\}$ put
\begin{equation}\label{eq:four}
 \CopyMath{omega\_s = (1-s/b\txtPow 2)delta\_0 + (s/b\txtPow 2)rho\_b, pi\_s = (1-s/(2b\txtPow 2))delta\_0 + (s/(2b\txtPow 2))(delta\_(2b)/3 + 2delta\_(-b)/3), mu(s,theta) = (1-theta)omega\_s + theta pi\_s, 0 < theta < 1.}{%
 \begin{aligned}
 \omega_s&=(1-s/b^2)\delta_0+(s/b^2)\rho_b,\\
 \pi_s&=(1-s/(2b^2))\delta_0+
          \frac{s}{2b^2}\left(\tfrac13\delta_{2b}+\tfrac23\delta_{-b}\right),\\
 \mu_{s,\theta}&=(1-\theta)\omega_s+\theta\pi_s\qquad(0<\theta<1).
 \end{aligned}}
\end{equation}
These are centered with variance~$s$, and~$\mu_{s,\theta}$ has third moment~$\theta sb$. Its support is~$\{-b,0,b,2b\}$. Fix~$0<\theta\le\tau/2$ and put
\begin{equation}\label{eq:nested}
 \CopyMath{\txtTheta\_0 = \{mu(s,theta) for s=alpha,beta\}, \txtTheta\_1 = \txtTheta\_0 union \{mu(s,1/2) for s=alpha,beta\}.}{%
 \Theta_0=\{\mu_{s,\theta}:s=\alpha,\beta\},\qquad
 \Theta_1=\Theta_0\cup\{\mu_{s,1/2}:s=\alpha,\beta\}.}
\end{equation}
Both families fail~\eqref{eq:E}. The two laws of~$\Theta_0$ have~$\mathfrak m(\mu)=\theta b/3$ and each has finite support. Proposition~\ref{prop:criteria}(ii) gives the lower bounds of order~$r_n$ for both errors. For~$\Theta_1$ the additional ratio is~$b/6$ at each endpoint. Part (i) with~$\lambda=b/6$ gives~$e_n^-(\Theta_1)\le C/\sqrt n$. Enlarging the family can only increase the discrete value while preserving the continuous one. Thus the excess lower bound persists. Both upper estimates of order~$r_n$ follow from Section~\ref{sec:general}, using~$\eta=1/2$ for the excess.

Both families lie on the lattice~$b\Z$. The distance test of Section~\ref{sec:visits} gives the reverse shortfall bound of order~$\sqrt h$ for~$\Theta_1$. This proves~\eqref{eq:short-rates}.
\end{proof}

\subsection{Two laws with vanishing third moments}\label{sec:two}

\begin{proposition}\label{prop:two}
Under~\eqref{eq:zero} and~\eqref{eq:logm} with~$0\le\eta<1/2$, each fixed family satisfies
\[
 \CopyMath{e\_n\txtPow- = o(L\_n\txtPow(1/2-eta)/sqrt(n)).}{%
 e_n^-=o\big(n^{-1/2} L_n^{1/2-\eta}\big).}
\]
No smaller logarithmic exponent works in general. For each~$0<\alpha<\beta$ and~$\eta<\rho<1/2$, a fixed pair of laws with these endpoints satisfies both conditions and
\begin{equation}\label{eq:two}
 \CopyMath{e\_n\txtPow+ and e\_n\txtPow- both have order L\_n\txtPow(1/2-rho)/sqrt(n).}{%
 e_n^+\asymp e_n^-\asymp n^{-1/2}L_n^{1/2-\rho}.}
\end{equation}
\end{proposition}

\begin{proof}
In the shortfall bound~\eqref{eq:tonelli} use two fixed endpoint laws. Divide the minimum by~$L_n^{1/2-\eta}$. The quotient tends to zero pointwise and is bounded by~$(\log(2+|y|))^\eta$ by interpolation. Dominated convergence proves the first claim.

Take~$\mu_\rho$ from Section~\ref{sec:example} and use
\[
 \widehat\mu_s=(1-s/\beta)\delta_0+(s/\beta)\check\mu_\rho,\qquad s=\alpha,\beta.
\]
The moments and the upper bounds follow from the calculation after~\eqref{eq:heavytail} and~\eqref{eq:tonelli}. Both laws have the same truncated ratio
\[
 \chi_m=\frac{\kappa_{3,m}(\widehat\mu_s)}{3s}
     =-\frac{\kappa_{3,m}(\mu_\rho)}{3\beta}
     \sim c_{\rho,\beta}(\log m)^{-\rho},\qquad c_{\rho,\beta}>0,
\]
since~$\sum_{j>u}j^{-1-\rho}\sim u^{-\rho}/\rho$ and~$2^j/(2^j+1)\to1$ in~\eqref{eq:heavytail}.

Take the test in Proposition~\ref{prop:template} with the choices leading to~\eqref{eq:template}, now with~$J=\lfloor\omega\log n/(8\log K)\rfloor$ for fixed small~$0<\omega<1$. Both estimates in~\eqref{eq:template} hold with unchanged constants by~\eqref{eq:template-signed}--\eqref{eq:template-rest}. Taking~$(1-\omega)^{-\rho}-1<c_0/(4C_0')$ gives, for large~$n$,
\[
 \sup_{n^{1-\omega}\le m\le n}|\chi_m/\chi_n-1|\le c_0/(4C_0').
\]
For the remaining indices, \eqref{eq:between} at~$j=J$ gives
\[
 h\sum_{1\le m<n^{1-\omega}}\|z(mh,\cdot)\|_\infty
 \le Ca\lambda_J n^{-\omega/2}\le Ca n^{-3\omega/8}=o(\chi_n aJ).
\]
Thus~$h\sum_k \chi_m Ez_k\le-c_0 \chi_n aJ/2$ for either policy in Proposition~\ref{prop:template}, with~$m=n-k-1$ and~$0\le k\le n-2$. Here we used boundedness of~$\chi_m$.

For a policy within~$h^2$ of optimality at each step, the cubic term in~\eqref{eq:signed} is~$h^{3/2}c_k\chi_m z_k$. By~\eqref{eq:branch} replacing~$c_k$ by one costs at most the quadratic loss off~$\{|w_k|\le R\sqrt h\,|z_k|\}$ for~$R=1+\sup_m|\chi_m|$. On this set the total cost is~$O(\sqrt h)$ by Lemma~\ref{lem:crossing}. Since the pair is finite, the remainder in~\eqref{eq:signed} is also~$O(\sqrt h)$ after summation. Including the optimization error~$h$ gives
\[
 d_n(\varphi_J)\le -c\sqrt h\,\chi_n aJ+O(\sqrt h).
\]
For~$\widetilde\phi(x)=\varphi_J(-x)$ use a matching policy. Keep the weights~$\chi_m$ fixed and apply the negative estimate to~$-S_k$ under the reflected pair, as allowed by Proposition~\ref{prop:template}. Since~$\widetilde z(t,x)=-z(t,-x)$, the resulting sum for~$\widetilde\phi$ is positive with the same lower bound in magnitude. The quadratic loss vanishes, $c_k=1$ off zero curvature, and the crossing bound covers zero curvature. Since~$\chi_n aJ\asymp L_n^{1/2-\rho}\to\infty$, both lower bounds follow.
\end{proof}

\section{Prescribing the shortfall rate}\label{sec:profiles}

To prove Theorem~\ref{thm:profiles}, we add two remote atoms with opposite cubic contributions. Between their scales only the nearer one contributes appreciably to the cubic approximation. The lengths of the remaining intervals on a logarithmic scale determine the shortfall.

\subsection{Laws with the same first three moments}

Fix~$b=\sqrt\beta$ and~$0<\theta<1/2$. At both~$s=\alpha,\beta$ use~$\mu_{s,\theta}$ in~\eqref{eq:four} as the base law. Put~$\lambda=\theta b/3$. Let
\begin{equation*}
 R_i=b\,2^i,\qquad N_i=R_i^2,\qquad
 M>(2b)^3\beta/\alpha,\qquad \widehat M>M+(2b)^3 .
\end{equation*}
For integers~$j\ge i\ge i_0$, a sign~$\sigma\in\{-1,1\}$ and~$0<L\le \widehat M$, add the two masses
\begin{equation}\label{eq:paired-tail}
 \frac L{R_i^3}\ \text{at }\sigma R_i,\qquad
 \frac L{R_j^3}\ \text{at }-\sigma R_j .
\end{equation}
Change the masses at~$-b,0,b,2b$ to keep the moments of orders~$0,1,2,3$ unchanged. This is possible for all large fixed~$i_0$. Indeed the four columns~$(1,x,x^2,x^3)^{\mathsf T}$ at the four original points are linearly independent. The added moment of order three is zero and those of orders zero through two are~$O(\widehat M/R_i)$, so the required changes are uniformly~$O_b(\widehat M/R_i)$. Every original mass is strictly positive for both variances. Increase~$i_0$ so that~$R_{i_0}>\max\{1,2b\}$ and all corrected masses stay positive. Denote the corrected law by~$\mu(s,i,j,\sigma,L)$. Its four central atoms still have combined third moment~$3\lambda s$.

All families below contain both base laws and the symmetric additions~$\mu(s,i,i,1,U_i)$ for~$i\ge i_0$ at both variances, where~$U_{i_0}=\widehat M$ and~$U_i=M2^{-i}$ for~$i>i_0$. Call this common collection~$\mathcal B$. The additional laws will be~$\mu(s,i,j,\sigma,M)$ with~$j>i$, both signs and both variances, for selected pairs~$(i,j)$ with only finitely many per first index. All these families have the same support union
\begin{equation*}
 \{-b,0,b,2b\}\cup\{\pm R_i:i\ge i_0\}.
\end{equation*}
The value of~$m_3$ is fixed by~$\mathcal B$, since each further law has third absolute moment at most~$(2b)^3+2M<2\widehat M$. Every sequence of distinct laws has a subsequence converging weakly to a base law, by the estimate on mass changes. This proves weak compactness. The endpoint third moments are exactly those in the theorem. The additional laws used below have unbounded first index and carry absolute third moment~$2M$ outside the four central atoms.

\subsection{Times at which a pair is available}

Call an integer~$m\ge1$ covered by a selected pair~$(i,j)$ if~$N_i\le m<N_j$. We first show how to use such a pair in a matching policy for a test in~$\mathcal F$. At a step~$k$ with~$m=n-k-1$ take the matching endpoint~$s$ and the law~$\mu(s,i,j,\sigma,M)$ with~$\sigma z_k\ge0$. The expected spatial remainder then satisfies
\begin{equation}\label{eq:covered}
 \int\mathcal R_k(\sqrt h\,y)\,\mu_k(dy)
 \ge -C\sqrt h\left(
        \frac{1+R_i^\gamma}{m^{1+\gamma/2}}
                        +\frac{1}{R_j\sqrt m}\right).
\end{equation}
To verify this, use the integral for~$\mathcal R_k$ in Lemma~\ref{lem:exception}. By~\eqref{eq:wr}, with~$v$ denoting a displacement and~$0\le u\le1$, we have
\begin{align*}
 q(mh,S_k+u v)-q_k
 &=G^{-1}(w_k+u v z_k)-G^{-1}(w_k)\\
 &\quad +O\big((mh)^{-1-\gamma/2}|v|^{1+\gamma}\big).
\end{align*}
The slopes of~$G^{-1}$ lie in~$[2/\beta,2/\alpha]$. At the nearer added atom~$v z_k\ge0$, so after multiplying by its mass and integrating with weight~$v^2(1-u)$ the leading contribution is at least~$M h^{3/2}|z_k|/(3\beta)$. The central atoms cost at most~$(2b)^3 h^{3/2}|z_k|/(3\alpha)$ in this term, which is covered by the gain. The errors from these five atoms give the first bound on the right of~\eqref{eq:covered}. At the farther atom use~$|\mathcal R_k(v)|\le C v^2/\sqrt{mh}$. This gives the last bound.

For one selected pair the right side of~\eqref{eq:covered} costs at most~$C\sqrt h$ in absolute value summed over its entire range, since
\begin{equation*}
 (1+R_i^\gamma)\sum_{m\ge N_i} m^{-1-\gamma/2}
       + R_j^{-1}\sum_{1\le m<N_j}m^{-1/2}\le C .
\end{equation*}
The integrated time errors still sum to~$O(\sqrt h)$ over all steps.

\emph{Bounded~$F$.}
In this case select every pair~$(i,4i)$ for~$i\ge i_0$. For all sufficiently large~$m$ use
\begin{equation*}
 i=\left\lfloor\tfrac12\log_2(\sqrt m/b)\right\rfloor.
\end{equation*}
Then~$R_i\asymp_b m^{1/4}$ and~$R_{4i}\asymp_b m$. The right side of~\eqref{eq:covered} now costs at most~$C\sqrt h\,(m^{-1-\gamma/4}+m^{-3/2})$, which is summable. Use a base law on the finitely many remaining steps. Thus~$e_n^-\le C\sqrt h$. Every law is supported on~$b\Z$, so the distance test in Section~\ref{sec:visits} gives~$e_n^-\ge c\sqrt h$. This proves~\eqref{eq:profiles} for bounded~$F$.

\subsection{Choosing the uncovered intervals}

Now suppose~$F$ is unbounded. Increase~$C_F$ if necessary so that it works in both hypotheses of the theorem. Fix an integer~$B>\max\{2,C_F^2\}$. For every sufficiently large integer~$l$ put
\begin{equation}\label{eq:uncovered}
 p_l=\min\{i\in\mathbb N:F(i)\ge B^l\},\qquad
 L_l=\lfloor c B^{2l}\rfloor,\qquad p_l'=p_l+L_l ,
\end{equation}
where~$0<c<1/(4C_F^2)$. We have~$p_l\ge B^{2l}/C_F^2$ and~$B^l\le F(p_l)< C_F B^l$, by comparing with~$p_l-1$ and using doubling. Thus~$L_l\le p_l/4$ and~$p_{l+1}>2p_l$ since~$F(2p_l)<B^{l+1}$. Start at a fixed~$l_0$ so large that these statements hold and~$p_l\ge i_0$, $L_l\ge1$ for all~$l\ge l_0$.

Select exactly the pairs~$(p_l',p_{l+1})$ for~$l\ge l_0$. Apart from a finite initial range the uncovered integers~$m$ are those in
\begin{equation}\label{eq:missing}
 N_{p_l}\le m<N_{p_l'}\qquad (l\ge l_0).
\end{equation}
Let~$d=d(n)$ be given for large~$n$ by~$N_{p_d}\le n<N_{p_{d+1}}$. Then
\begin{equation}\label{eq:chosen-profile}
 F(1+\log n)\asymp_F B^d .
\end{equation}
Indeed~$1+\log N_i=1+\log(b^2)+i\log4$ is comparable to~$i$ for large~$i$, and doubling compares the values at any fixed multiple of the argument. We use the preceding complete interval~$l=d-1$ for the lower estimate.

\subsection{Upper bound on the shortfall}

On covered times use~\eqref{eq:covered}, at a total cost~$O_F(\sqrt h(1+d))$. At other times choose matching base laws. On each uncovered interval~\eqref{eq:missing} we claim
\begin{equation}\label{eq:subsum}
 h\sum_{k:\,N_{p_l}\le n-k-1<N_{p_l'}} E|z_k|\le C\sqrt{1+L_l}.
\end{equation}
Indeed apply~\eqref{eq:band-sum} with the ratio~$N_{p_l'}/N_{p_l}=4^{L_l}$. The estimate applies even when the interval reaches the last few steps. This uniformity matters since~$F$ can grow more slowly than~$\log(1+\log n)$.

On each step using a base law,~\eqref{eq:wr} and bounded support bound the absolute spatial remainder by~$C h^{3/2}|z_k|+C\sqrt h\,m^{-1-\gamma/2}$. The last step costs~$O(\sqrt h)$. Thus
\begin{equation*}
 e_n^-\le C_F\sqrt h\left(1+d+\sum_{l=l_0}^d\sqrt{1+L_l}\right)
       \le C'_F\sqrt h\,B^d .
\end{equation*}

\subsection{A test inside a single uncovered interval}

Take~$l=d-1$ and write~$P=N_{p_l}$, $Q=N_{p_l'}$. Then~$Q<n$. Set~$N=\lfloor Q/2\rfloor$, $h'=1/N$. First work on a new horizon of~$N$ steps with step size~$h'$. We will show that for one test~$\varphi_J\in\mathcal F$,
\begin{equation}\label{eq:uniform-start}
 Q_{h'}^N\varphi_J(x)-P_1\varphi_J(x)\le -c\sqrt{h' J}\quad(x\in\R),
 \qquad J\asymp_F L_l .
\end{equation}
Here~$Q_{h'}$ still uses the full family~$\Theta_F$.

At a step with~$P\le m=N-k-1<Q$ the full law has a useful upper expansion. Use~$q_k,w_k,z_k$ for the derivatives in this rescaled problem. Define~$c_k=s_k d_0(w_k)/2$. For any admissible policy,
\begin{align}
 \int\mathcal R_k(\sqrt{h'}\,y)\,\mu_k(dy)
 &\le (h')^{3/2}\lambda c_k z_k
    +C\sqrt{h'}\left(
     \frac{1+P^{\gamma/2}}{m^{1+\gamma/2}}
           +\frac{1}{\sqrt{Qm}}\right).\label{eq:uncovered-local}
\end{align}
To prove this, note that for every selected pair both radii are at most~$\sqrt P$ or both are at least~$\sqrt Q$. For the latter pairs use~$|\mathcal R_k(v)|\le C v^2/\sqrt{mh'}$ on their two added atoms, giving the term involving~$Q$. In all other terms, including the central atoms of every law, use
\begin{equation*}
 G^{-1}(w+r)-G^{-1}(w)\le d_0(w)r .
\end{equation*}
This follows by concavity, also at~$w=0$. With~\eqref{eq:wr} this gives the cubic term as an upper bound up to the error~$C\sqrt{h'}\,|y|^{3+\gamma}m^{-1-\gamma/2}$. The combined third moment retained is always~$3\lambda s_k$ since atoms are omitted only in cancelling pairs. The retained absolute moment of order~$3+\gamma$ is at most~$C(1+P^{\gamma/2})$. For the symmetric additions in~$\mathcal B$ use~$\sup_i U_i R_i^\gamma<\infty$. This proves~\eqref{eq:uncovered-local}. Its error terms sum to~$O(\sqrt{h'})$ throughout the interval.

Use the test of Proposition~\ref{prop:template} with
\begin{equation}\label{eq:short-depth}
 J=\left\lfloor\frac{L_l\log4}{8\log K}\right\rfloor,
       \qquad \lambda_j=K^j,\qquad a=\delta/\sqrt J.
\end{equation}
Here~$J\to\infty$ and~$\lambda_J\le N^{1/8}$ for large~$l$. The windows~$\mathcal I_j$ in~\eqref{eq:windows}, formed with~$N,h'$, are contained in~$P\le m<Q$. Indeed~$\lambda_J^2\le4^{L_l/4}$ and~$Q=P4^{L_l}$, so~$r N/\lambda_J^2\ge rP 4^{3L_l/4}/3\ge P$ for large~$l$, where~$r=\epsilon^4$.

Choose the policy within~$(h')^2$ of the discrete supremum at every step and history. Proposition~\ref{prop:template} applies to the shortened sequence of frequencies by~\eqref{eq:short-depth}, uniformly in the starting position. It only requires~\eqref{eq:standing}.

On the windows combine~\eqref{eq:uncovered-local} with the nonpositive quadratic term~$-h'|c_k-1|\,|w_k|$. By~\eqref{eq:branch}, the change from~$\lambda c_k z_k$ to~$\lambda z_k$ is absorbed whenever~$|w_k|\ge\lambda\sqrt{h'}\,|z_k|$. The remaining cost is~$O(\sqrt{h'})$ by Lemma~\ref{lem:crossing} with~$R=\max\{1,\lambda\}$. Outside the windows use the absolute remainder bound~$C m_3(h')^{3/2}\|z(mh',\cdot)\|_\infty$ for the whole law. Include the time, last-step and optimization errors. By~\eqref{eq:template-signed}--\eqref{eq:template-rest} we get, uniformly in~$x$,
\begin{equation*}
 Q_{h'}^N\varphi_J(x)-P_1\varphi_J(x)
 \le \sqrt{h'}\,aJ\big(-\lambda c_2\epsilon+C m_3\epsilon^2\big)+C'\sqrt{h'} .
\end{equation*}
Choose~$\epsilon$ sufficiently small, then~$\delta$ small and~$K$ large as in Section~\ref{sec:slow}. This proves~\eqref{eq:uniform-start} for large~$n$ since~$aJ=\delta\sqrt J$.

\emph{Returning to~$n$ steps.}
Put~$T=Nh\le1$ and~$\phi_n(y)=\sqrt T\,\varphi_J(y/\sqrt T)$. This belongs to~$\mathcal F$. Scaling~\eqref{eq:uniform-start} gives
\begin{equation*}
 Q_h^N\phi_n(x)\le P_T\phi_n(x)-c\sqrt{hJ}\qquad(x\in\R).
\end{equation*}
It remains to bound the excess on the first~$n-N$ steps with continuation~$P_T\phi_n$. By scaling and the last derivative bound in Proposition~\ref{prop:template}, for~$t\ge T$,
\begin{equation*}
 \|\partial_x\partial_t P_t\phi_n\|_\infty
   \le \frac{Ca}{\lambda_1 T}(t/T)^{-3/2}.
\end{equation*}
The sum with weight~$h$ on~$t=mh\ge T$ is at most~$3Ca/\lambda_1$ because
\begin{equation*}
 \frac hT\sum_{m\ge N}(mh/T)^{-3/2}
    =\frac1N\sum_{m\ge N}(m/N)^{-3/2}
    \le\frac1N+\int_1^\infty x^{-3/2}\,dx\le3 .
\end{equation*}
Thus the spatial remainder summed over the prefix costs at most~$C\sqrt h$, by the absolute bound just used outside the windows. The quadratic term is nonpositive and~\eqref{eq:wt} gives total time error~$O(\sqrt h)$. Hence
\begin{equation*}
 Q_h^n\phi_n(0)-P_1\phi_n(0)
       \le C\sqrt h-c\sqrt{hJ}\le -c'\sqrt h\,B^d
\end{equation*}
for large~$n$, using~$\sqrt J\asymp_F B^{d-1}$ and fixed~$B$. Together with~\eqref{eq:chosen-profile} and the upper estimate this proves Theorem~\ref{thm:profiles}.

\section{Detecting a failure of bracketing}\label{sec:fixed}

The third moment of the terminal sum detects strict shortfall at every fixed~$n$. To obtain a rate with a single test we also control how much third moment can escape to infinity.

\subsection{Strict positivity at every finite horizon}

\begin{proof}[Proof of strict positivity in Theorem~\ref{thm:minus}]
Suppose~\eqref{eq:E} fails at~$s_*\in\{\alpha,\beta\}$. After reflection, every law at this endpoint has strictly positive third moment. No uniform lower bound on these moments is assumed.

Let~$\mathcal C$ consist of all mixtures of laws in~$\Theta$. It is compact and convex in the weak topology. Indeed the probability measures on the compact metric space~$\Theta$ form a compact set, and taking a mixture is continuous by testing on bounded continuous functions. By the uniform third absolute moment bound we can integrate the first three moments through the mixture. In particular a mixture of variance~$s_*$ uses only laws of that variance almost surely and hence still has strictly positive third moment.

For fixed~$n$, consider all probability measures on the increment space~$\R^n$ whose conditional laws at each step belong to~$\mathcal C$ almost surely. This set is convex and weakly compact. The second moment bound gives tightness. For closedness, membership is equivalent to
\begin{equation*}
 E\left[g(Y_1,\dots,Y_k)
 \left(f(Y_{k+1})-\sup_{\mu\in\mathcal C}\int f\,d\mu\right)\right]\le0
\end{equation*}
for~$0\le k<n$, bounded continuous~$g\ge0$ and~$f\in C_0(\R)$, the continuous functions vanishing at infinity. Indeed these inequalities pass to weak limits. For a regular conditional distribution on this Euclidean space they imply the conditional inequalities almost surely, first for a countable dense subset of~$C_0(\R)$, then for all~$f$ by uniform approximation. Separation from the compact convex set~$\mathcal C$ by these functions gives membership. Here nonnegative continuous~$g$ suffice by regularity of finite Borel measures.

The resulting terminal laws of~$S_n$ form a compact convex set. Its upper expectation on~$\mathcal F$ equals~$Q_h^n$ at zero, by backward induction and the policies in Section~\ref{sec:tools}. If~$e_n^-=0$, the set must contain the Gaussian law of variance~$s_*$ and mean zero. Otherwise a separating function in~$C_0(\R)$, approximated uniformly by bounded Lipschitz functions and rescaled into~$\mathcal F$, contradicts the option of constant volatility~$\sqrt{s_*}$.

But~$E S_n^2=h\sum_{k=0}^{n-1} E s_k=s_*$ forces~$s_k=s_*$ almost surely at every step. Conditional expansion of the cube now gives
\begin{equation*}
 E S_n^3=3h s_*\sum_{k=0}^{n-1}E S_k+
             h^{3/2}\sum_{k=0}^{n-1} E Y_{k+1}^3>0 ,
\end{equation*}
since the first sum vanishes. This rules out the Gaussian.
\end{proof}

\subsection{Tests with a common derivative modulus}

Let~$\omega:[0,1]\to[0,\infty)$ be nondecreasing with~$\omega(0)=0$, $\omega(r)\ge r$ and~$\int_0^1\omega(r)\,dr/r<\infty$. Define
\begin{equation*}
 \mathcal F_\omega=\{\phi\in\mathcal F\cap C^1:
     |\phi'(x)-\phi'(y)|\le\omega(|x-y|)\ \text{for }|x-y|\le1\}.
\end{equation*}
This includes the choices~$\omega(r)=r^\rho$ for~$0<\rho\le1$. Write~$e_{n,\omega}^\pm$ for the errors restricted to~$\mathcal F_\omega$. We also consider the tests~$P_\sigma\phi$ with~$\phi\in\mathcal F$ and fixed time~$\sigma>0$.

\begin{proposition}\label{prop:dini}
Assume~\eqref{eq:standing}. Then~$e_{n,\omega}^\pm=O_\omega(n^{-1/2})$. If~\eqref{eq:E} holds, then~$e_{n,\omega}^-=o(n^{-1/2})$. Under uniform integrability of the third absolute powers,
\begin{equation}\label{eq:dini}
 e_{n,\omega}^-=o(n^{-1/2})\quad\Longleftrightarrow\quad\eqref{eq:E}.
\end{equation}
When~\eqref{eq:E} fails under this extra assumption, a single periodic test in~$\mathcal F_\omega$ gives~$-d_n\ge c_\Theta/\sqrt n$ for all large~$n$. The same assertions hold for the tests~$P_\sigma\phi$, with constants allowed to depend on~$\sigma$. Without uniform integrability the family for~$F\equiv1$ in Theorem~\ref{thm:profiles} violates the forward implication in both versions.
\end{proposition}

\begin{proof}
\emph{Short remaining times.}
For~$0<t\le1$, subtract the tangent~$p$ to~$\phi$ at~$x$. Dividing a segment into pieces of length at most~$\sqrt t$ gives
\begin{equation*}
 |\phi(x+y)-p(x+y)|\le |y|(1+|y|/\sqrt t)\,\omega(\sqrt t).
\end{equation*}
Centering and the second moment bound therefore give~$|u(s,x+y)-p(x+y)|\le C\sqrt t\,\omega(\sqrt t)$ for~$s\le2t$, $|y|\le2\sqrt t$. By~\eqref{eq:derivlocal},
\begin{equation*}
 \sqrt t\,\|q(t)\|_\infty+t\|z(t)\|_\infty\le C\omega(\sqrt t).
\end{equation*}
For~$0\le a\le t$ the semigroup comparison for~$w$ in Section~\ref{sec:regularity} bounds its time difference by~$C\sqrt a\,\|z(t)\|_\infty$. Also~$\Lip(q(t))\le (2/\alpha)\|z(t)\|_\infty$. Thus for~$t=mh=t_{k+1}>0$,
\begin{equation}\label{eq:dinistep}
 |\Delta_k-h(s_kq_k/2-w_k)|
 \le C\sqrt h\,\omega(\sqrt{mh})/m .
\end{equation}
The last step costs~$C\sqrt h\,\omega(\sqrt h)$ by the tangent estimate. The sum in~\eqref{eq:dinistep} divided by~$C\sqrt h$ over~$1\le m\le M\le n-1$ is at most
\begin{equation*}
 2\int_h^{(M+1)h}\omega(\sqrt t)\,\frac{dt}{t}\,.
\end{equation*}
It is bounded for the full range, and tends to zero if~$(M+1)h\to0$. The quadratic term is nonpositive and vanishes under matching. This proves the two general bounds.

\emph{Positive remaining times.}
Fix~$0<d<1$. On~$mh\ge d$, for policies taking laws from a subfamily with uniformly integrable third absolute powers,
\begin{equation}\label{eq:diniexp}
 \sum_{k:\,mh\ge d}E\Delta_k
 =\sum_{k:\,mh\ge d}E\left[h(s_k q_k/2-w_k)
       +\frac{h^{3/2}}6 d_0(w_k)z_k\int y^3\,\mu_k(dy)\right]+o_d(\sqrt h).
\end{equation}
The error is uniform in the tests and in such policies for a fixed subfamily. To see the improvement over Lemma~\ref{lem:exception}, truncate at~$H$. The spatial and time errors in its proof now sum to~$O_{d,H}(h^{(1+\gamma)/2})$ by~\eqref{eq:wr}--\eqref{eq:wt}. The absolute-value correction costs~$O_{d,H}(h+h^{(1+\gamma)/2})$ since the telescoping endpoint is bounded by~$C_d$. The tails, including the cubic terms added back, cost at most~$C_d\sqrt h$ times the supremum of~$\int_{|y|>H}|y|^3\,\mu(dy)$ over the subfamily. Let~$n$ and then~$H$ tend to infinity.

Under~\eqref{eq:E} choose laws with a nonpositive and a nonnegative third moment at each endpoint. At~$q_k=0$ take the upper endpoint. At all other points take the matching endpoint. Within that endpoint take the law with nonnegative third moment if~$z_k\ge0$ and the law with nonpositive third moment otherwise. The quadratic term vanishes and the cubic term is nonnegative. This finite selection satisfies the condition for~\eqref{eq:diniexp}. For the remaining steps use~\eqref{eq:dinistep} and the last step estimate. Taking first the upper limit in~$n$ and then letting~$d\downarrow0$ proves~$e_{n,\omega}^-=o(\sqrt h)$.

\emph{A fixed test when bracketing fails.}
Assume uniform integrability over~$\Theta$ and, after reflection, positive third moments at~$s_*$. By compactness and continuity there are~$\kappa,\rho>0$ such that~$\int y^3\,\mu(dy)\ge\kappa$ whenever~$|s(\mu)-s_*|\le\rho$. Use~$f_0$ from~\eqref{eq:periodic}. Choose~$x_*$ with~$\vartheta(x_*)=3\pi/4$ for~$s_*=\beta$ and~$5\pi/4$ for~$s_*=\alpha$. For a large fixed~$D$ put
\begin{equation*}
 \psi(x)=c f_0(x_*+x/D),\qquad
 P_t\psi(x)=e^{-t/D^2}\psi(x).
\end{equation*}
Take~$c>0$ fixed small enough that~$\psi\in\mathcal F_\omega$ for all~$D\ge1$, using~$\omega(r)\ge r$. Writing~$y=x_*+x/D$ on the chosen arc, we have
\begin{equation*}
 q(t,x)=\frac{c e^{-t/D^2}}{D^2\sqrt{a_0(y)}}\sin\vartheta(y),
 \qquad z(t,x)=\frac{c e^{-t/D^2}}{D^3}\cos\vartheta(y).
\end{equation*}
On~$|x|\le bD$ for some fixed~$b>0$ and~$0\le t\le1$, the matching variance is~$s_*$, $|q|\ge c_1 D^{-2}$ and~$z\le-c_1 D^{-3}$. Globally~$|z|\le C D^{-3}$.

For this test~\eqref{eq:diniexp} holds over all steps, including the last, with derivatives evaluated also at time zero. Indeed~$\psi=P_1(e^{1/D^2}\psi)$, so the proof applies with all remaining times increased by one. On~$|S_k|\le bD$ the bracket on the right of~\eqref{eq:diniexp} is at most~$-c_2 h^{3/2}D^{-3}$ for large~$n$. For~$|s_k-s_*|\le\rho$ use the sign of the cubic term. Otherwise the quadratic loss is at least~$h\rho c_1 D^{-2}/2$ and dominates the cubic term. Everywhere the bracket is bounded above by~$C h^{3/2}D^{-3}$. As~$\Pr(|S_k|>bD)\le\beta/(bD)^2$, we can fix~$D$ so large that the expectation of each bracket is at most~$-c_2h^{3/2}D^{-3}/2$. Summation and the supremum over policies give the fixed-test assertion and complete the lower bounds in Theorem~\ref{thm:minus}.

\emph{Smoothing and the role of uniform integrability.}
By~\eqref{eq:reg}, dividing~$P_\sigma\phi$ by a fixed constant depending on~$\sigma,\alpha,\beta$ puts it in~$\mathcal F_\omega$. Conversely~$P_\sigma\psi=e^{-\sigma/D^2}\psi$ for the test just constructed. This proves the assertions for positive smoothing times.

Finally take the family of Section~\ref{sec:profiles} with~$F\equiv1$. It fails~\eqref{eq:E} at both endpoints. At every sufficiently large~$m$ use the matching choice~$(i,4i)$ there. On~$mh\ge d$ the negative part of the spatial error, summed and divided by~$\sqrt h$, is at most
\begin{equation*}
 C\sum_{m\ge d/h}\left(m^{-1-\gamma/4}+m^{-3/2}\right)=o_d(1)
\end{equation*}
by~\eqref{eq:covered}. The time errors on this range are~$o_d(\sqrt h)$ by~\eqref{eq:wt}. Use~\eqref{eq:dinistep} on the short range with matching laws and let~$d\downarrow0$ as before. Thus~$e_{n,\omega}^-=o(n^{-1/2})$ and the same holds after smoothing, even though the unrestricted shortfall is of order~$n^{-1/2}$.
\end{proof}

\appendix
\section{Interior bounds and compactness}\label{app:local}

Here we give the estimates for~$w$ used in Section~\ref{sec:general} and justify~\eqref{eq:derivlocal} and the convergence of the mixed derivatives after~\eqref{eq:scaled-close}. The constants must depend on the values inside a cylinder even when the comparison affine function is unbounded on the line. For this reason we localize the reflection argument of~\cite[Appendix~A]{song2026}.

\begin{lemma}[Local slope estimate]\label{lem:local}
Suppose~$F$ is a bounded smooth solution of~$F_t=cF_{xx}$ in a neighborhood of~$[t-r^2,t]\times\overline I$, where~$I$ is a bounded open interval, $r>0$, and~$c$ is smooth with~$\alpha/2\le c\le\beta/2$. For~$x,y\in I$ both at distance at least~$r$ from~$\partial I$,
\begin{equation}\label{eq:reflection}
 |F(t,x)-F(t,y)|\le C(\alpha,\beta)\,\frac{|x-y|}{r}
             \sup_{[t-r^2,t]\times\overline I}|F|\,.
\end{equation}
\end{lemma}

\begin{proof}
Assume~$x<y$ and put~$d=y-x$. Extend the coefficient smoothly in space with the same bounds, using a cutoff and a constant outside a larger interval. With~$\sigma(s,z)=\sqrt{2c(t-s,z)}$ start two diffusions at~$X_0=x$, $Y_0=y$ and use opposite Brownian increments,
\begin{equation*}
 dX_s=\sigma(s,X_s)\,dB_s,\qquad dY_s=-\sigma(s,Y_s)\,dB_s\,.
\end{equation*}
On the extended space these equations can be run to time~$r^2$ without stopping at the lateral boundary. The difference~$Y_s-X_s$ equals~$d$ plus a continuous martingale whose quadratic variation rate~$(\sigma(s,Y_s)+\sigma(s,X_s))^2$ lies between~$4\alpha$ and~$4\beta$.

Let~$\rho$ be the first meeting time of the extended processes. For~$0<s\le r^2$, the time change and the Brownian reflection principle give
\begin{equation*}
 \Pr(\rho>s)
 \le \Pr\left(\min_{0\le v\le4\alpha s}\widetilde B_v>-d\right)
 \le C\min\{1,d/\sqrt s\}\,.
\end{equation*}
Integrating yields~$E(\rho\wedge r^2)\le Cdr$. If~$\rho_{\partial}$ is the first exit of either process from~$I$, Doob's $L^2$ inequality and the It\^o isometry give
\begin{equation*}
 \Pr(\rho_{\partial}\le\rho\wedge r^2)
 \le \frac{8\beta}{r^2}E(\rho\wedge r^2)\le Cd/r\,,
\end{equation*}
because at least one stopped displacement must reach~$r$. Up to~$\rho\wedge\rho_{\partial}\wedge r^2$, the two processes~$F(t-s,X_s)$ and~$F(t-s,Y_s)$ are bounded martingales by It\^o's formula. Their terminal values agree if meeting comes first. The other events have total probability at most~$Cd/r$ and cost at most twice the indicated supremum. This proves~\eqref{eq:reflection}.
\end{proof}

\begin{lemma}\label{lem:localw}
For~$w=u_t$ and~$t>r^2>0$, put~$D=\sup|w|$ on~$[t-r^2,t]\times[x-r,x+r]$. Then~$r|z(t,x)|\le CD$ and
\begin{equation*}
 |w(t-d,y)-w(t,x)|\le C D (|x-y|+\sqrt d)/r
      \qquad(0\le d\le r^2/4,\ |x-y|\le r/4).
\end{equation*}
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:localw} and the local derivative bounds]
It is enough to work on fixed nested rectangles of positive time after translation and parabolic scaling. For the smooth approximations from Section~\ref{sec:regularity}, let~$U$ be a solution after affine subtraction and a positive rescaling of its values. Its equation has the form~$U_s=F(U_{yy})$ with~$F(0)=0$, $\alpha/2\le F'\le\beta/2$. In fact under~\eqref{eq:scaled} the new nonlinearity is~$F(q)=G_\eta(a_j\lambda_j q)/(a_j\lambda_j)$ for smoothing parameter~$\eta$. The functions
\begin{equation*}
 U,\qquad V=U_y,\qquad W=U_s
\end{equation*}
solve linear equations as in Lemma~\ref{lem:local} with respective coefficients
\begin{equation*}
 \int_0^1 F'(\lambda U_{yy})\,d\lambda,\qquad F'(U_{yy}),\qquad F'(U_{yy}).
\end{equation*}
The coefficients are smooth and the constants in that lemma use only the ellipticity bounds. Apply it on successively smaller rectangles, using a fixed radius at each stage. The first two applications to~$U,V$ give bounds on~$V,U_{yy}$. Then~$|W|\le(\beta/2)|U_{yy}|$, so the third application to~$W$ bounds~$Z=W_y$. All these bounds are multiples of the supremum of~$|U|$ on the original rectangle. The third estimate by itself bounds~$Z$ by a multiple of the local supremum of~$|W|$.

The divergence equation for~$Z$ gives a local parabolic H\"older bound by the oscillation argument of Section~\ref{sec:regularity}. Also~$W$ is Lipschitz in space and has a uniform local time modulus. To see the latter, start the diffusion with the coefficient for~$W$ in reversed time, as in Lemma~\ref{lem:local}, stopping at the side of an intermediate rectangle or after an elapsed time~$d$. For starting points in a smaller rectangle the probability of side exit is~$O(d)$ by Doob's inequality at fixed distance from the boundary. On paths without exit the spatial displacement has expected absolute value on that event at most~$\sqrt{\beta d}$ by the stopped second moment bound. Comparing the two times with the stopped representation gives a bound~$C(\sqrt d+d)$ times the local supremum of~$|W|$. The inverse~$F^{-1}$ is~$2/\alpha$-Lipschitz, so~$U_{yy}$ inherits these moduli. Finally~$V_s=Z$ gives a time modulus for~$V$.

For each fixed scaling the smooth solutions converge locally uniformly in value by the comparison estimate in~\cite[(2.17)]{song2026}. The affine subtraction is kept fixed. Uniform local bounds and equicontinuity identify the limiting derivatives by integration against smooth test functions. The bounds therefore hold for the limiting equation with constants independent of the scaling. Scaling the estimates for~$W$ alone gives Lemma~\ref{lem:localw}. Returning from~$(s,y)\mapsto(ts,x+\sqrt t\,y)$ gives the three factors in~\eqref{eq:derivlocal}. This argument first takes the smooth limit at fixed scale. Subsequent compactness uses only the resulting uniform local estimates.
\end{proof}

\clearpage
\bibliographystyle{plain}
\phantomsection
\addcontentsline{toc}{section}{References}
\bibliography{references}
\end{document}